\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{mathrsfs}
\usepackage[a4paper,textwidth=151mm,textheight=230mm,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Infinitesimal rigidity of non-round Einstein metrics on spheres in dimensions at least ten},pdfauthor={Xiangzhi Cao}}
\allowdisplaybreaks[2]
\newcommand{\stephead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\eps}{\varepsilon}
\newcommand{\sph}{\mathbb S}
\newcommand{\nn}[1]{\left\lVert #1\right\rVert}
\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\OO}{O}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\diag}{diag}

\newcommand{\Real}{\operatorname{Re}}

\title[Infinitesimal rigidity of Einstein spheres]{Infinitesimal rigidity of non-round Einstein metrics\\
on spheres in dimensions at least ten}
\author{Xiangzhi Cao}
\thanks{Xiangzhi Cao, Nanjing Xiaozhuang University. Email \href{mailto:aaa7756kijlp@163.com}{\texttt{aaa7756kijlp@163.com}}.}
\date{January 1, 2027}
\begin{document}
\begin{abstract}
For every $q\ge2$ we certify a transverse solution in the
monotone family of Einstein metrics on $\sph^{q+8}$ constructed
by Liu, Tan, Yan and Zhang. At the selected metric we prove
that every smooth infinitesimal Einstein deformation at fixed
Einstein constant is a Lie derivative. We first use the matching
derivative and scalar constraints to treat the modes fixed by
the left quaternionic group. A Casimir estimate reduces the other
modes to nineteen quaternionic labels, independently of the dimension.
For positive round degree we retain part of the energy of the
mixed components. In degree zero two labels admit a negative
trace-free Hessian direction. A weighted inequality on the
multiplicity space shows that this direction exhausts the
nonpositive index in each case. The proof uses rational enclosures
for the matching, scalar inequalities and angular matrices.
Independently,
every metric in the monotone class has a negative horizontal
radial plane before the ratio of the vertical and horizontal
radii falls to $\sqrt{3/10}$.
\end{abstract}
\maketitle

\section{Transverse solutions and radial curvature}

Liu, Tan, Yan and Zhang \cite[Theorem~1.3]{LiuEtAl} proved the
existence of non-round positive Einstein metrics on $\sph^{q+8}$
for every integer $q\ge2$. Their winding argument
\cite[\S9]{LiuEtAl} leaves open the rank of the matching
derivative at a solution. We study the matching problem, the curvature and infinitesimal
deformations in this class. Can the two ends be joined at a transverse solution in
every dimension? Which symmetries can a nonzero infinitesimal
deformation break? How early along a normal geodesic must a
horizontal radial plane acquire negative curvature?

\subsection*{The action and the monotone class}
Write the standard join $\sph^7*\sph^q$ in
$\HH^2\oplus\R^{q+1}$ as
$(\sin\theta\,u,\cos\theta\,v)$ with $0\le\theta\le\pi/2$,
$u\in\sph^7$ and $v\in\sph^q$. The group
\[
 G_q=\big((\Sp(2)\times\Sp(1))/\{(I,1),(-I,-1)\}\big)
       \times\OO(q+1)
\]
acts by $(P,h,Q)(u,v)=(Puh^{-1},Qv)$. This is the fixed action
throughout. Let $g_H,g_V$ be the horizontal and vertical parts
of the unit round metric for the Hopf projection
$u\mapsto u\HH\in\HH\mathbb P^1$. The vertical space is
$u\operatorname{Im}\HH$. Denote the unit round metric of $\sph^q$
by $g_q$. In arclength $t$ we write
\begin{equation}\label{hopfmetric}
 g=dt^2+a(t)^2g_H+b(t)^2g_V+c(t)^2g_q,\qquad 0<t<T .
\end{equation}
The seven-sphere collapses at zero and the $q$-sphere at $T$.
We write the horizontal radius first, so $a,b$ correspond to
$b,a$ in \cite[(1.3)]{LiuEtAl}. We multiply the metric there by
$q+7$ and rescale arclength to impose $\Ric_g=g$.

Let $\mathcal M_q$ consist of the smooth Einstein metrics
\eqref{hopfmetric} with this normalization and the monotonicity
and endpoint conditions of \cite[Theorem~1.3]{LiuEtAl},
\begin{equation}\label{monotoneclass}
 a'>0,\quad b'>0,\quad c'<0,\quad (b/a)'<0
 \quad(0<t<T),\qquad b(T)/a(T)<1/\sqrt5 .
\end{equation}
The ratio $b/a$ starts at one. Write $K_H=-a''/a$ and
$K_V=-b''/b$ for the sectional curvatures of the planes spanned
by the radial direction and a horizontal or vertical direction
of the Hopf fibration. Their values at zero denote one-sided limits.

\begin{theorem}[Transverse solutions]\label{main}
For each integer $q\ge2$ the five-parameter matching map
\eqref{shoot} has a real zero $p_q$ with $D_p\Phi(p_q)$ invertible.
The corresponding metric $g$ lies in $\mathcal M_q$ and satisfies
the following assertions.
\begin{enumerate}
\item If a smooth $G_q$-invariant symmetric two-tensor $h$
satisfies $D\Ric_g[h]=h$, there is a smooth invariant vector
field $V$ with $h=\mathcal L_Vg$. In particular, any such
divergence-free $h$ vanishes.
\item In the $C^\infty$ topology, $g$ is locally isolated among
all $G_q$-invariant solutions of $\Ric_{\tilde g}=\tilde g$
modulo equivariant diffeomorphisms.
\item The limiting radial curvatures satisfy
$K_H(0)<-10$ and $K_V(0)>14$.
\end{enumerate}
The first two statements also hold for the identity component
of $G_q$.
\end{theorem}

The estimate for the derivative is quantitative.
In the coordinates of \eqref{eq:box}, with the left multiplication
by $P$ specified in Section~\ref{large}, the inverse of
$P D_p\Phi(p_q)D_*$ has maximum row-sum norm less than $121/117$
at the matching point $p_q$.
The bound concerns this finite-dimensional map. The selected metric
may coincide with a solution supplied by \cite[Theorem~1.3]{LiuEtAl}.

\begin{theorem}[Curvature of all monotone solutions]\label{curv}
Let $q\ge2$ and $g\in\mathcal M_q$. The sectional curvature
$K_q=(1-c'^2)/c^2$ of planes tangent to the round $\sph^q$ factor
satisfies
\begin{equation}\label{upper}
 K_q(t)<\frac1{q+4}\qquad(0\le t<T).
\end{equation}
There is a regular level $t$ with
\begin{equation}\label{location}
 b(t)/a(t)>\sqrt{3/10},\qquad K_H(t)<0.
\end{equation}
\end{theorem}

For trajectories remaining in the shooting rectangle,
\cite[Proposition~9.6]{LiuEtAl} proves the existence of a negative
horizontal radial plane when $q\ge6$. Theorem~\ref{curv} includes
$q=2,3,4,5$ and locates the plane in a specified part of every
monotone trajectory. Its proof is independent of the computation
in Theorem~\ref{main}. In particular it applies without a
nondegeneracy hypothesis.

\subsection*{Deformations without imposed symmetry}
The transverse intersection controls only the trivial
representation of the prescribed group. Averaging a deformation
can annihilate it, so a separate argument is needed for the
other representations. Write $\mathcal K_g$ for the trace-free,
divergence-free representatives of the infinitesimal Einstein
deformations at fixed Einstein constant, as in
Section~\ref{sect:broken}. A scalar mode on $\sph^q$ includes
gradient and Hessian components as in \eqref{eq:scalarform}.

\begin{theorem}[Rigidity under the left action]\label{thm:left}
For every $q\ge2$ the metric selected in Theorem~\ref{main}
satisfies
\[
                       \mathcal K_g^{\Sp(2)}=0 .
\]
In other words, if a smooth symmetric two-tensor $h$ is invariant
under the left action on $\HH^2$ and $D\Ric_g[h]=h$, then
$h=\mathcal L_Vg$ for a smooth $\Sp(2)$-invariant vector field
$V$. There is no condition on the dependence of $h$ on the
round factor, nor is right quaternionic invariance assumed.
\end{theorem}

In particular all infinitesimal changes of the round symmetry
alone are inessential. The proof uses two different features of
the scalar equations. In degree one, fixing the volume of the
seven-sphere gives a scalar equation with a first order
multiplier. In higher degrees a second scalar variable contributes
a nonnegative quadratic form. In degree two we use part of that
form to control a term which persists as $q$ tends to infinity.

\begin{theorem}[Restrictions on the other representations]\label{thm:broken}
For any $g\in\mathcal M_q$, every $\Sp(2)$-invariant element of
$\mathcal K_g$ is invariant under the right $\Sp(1)$, and all
elements of $\mathcal K_g$ have only scalar harmonics on $\sph^q$.
For the selected metric, let $(m,n_1;d)$ be the highest weights
of a nonzero component under the left and right quaternionic
groups, in the convention of Section~\ref{sect:nontriv}, and
let $j$ be its round degree. Then
\[
 \begin{gathered}
 m\ge n_1\ge0,\quad m>0,\quad
 d\ge0,\quad d-(m-n_1)\in\{-2,0,2\},\\
 (m,n_1;d)\notin\{(1,1;2),(2,0;0),(m,0;m+2)\},\\
 \chi_{(m,n_1)}<10000,\qquad
 j(j+q-1)\le631(q+7)+59,\qquad j\le630 .
 \end{gathered}
\]
Here $\chi$ denotes the left Casimir eigenvalue for the inner
product $-\operatorname{Re}\operatorname{tr}(XY)$ on
$\mathfrak{sp}(2)$.
\end{theorem}

We can now state the rigidity result without a symmetry condition.

\begin{theorem}[Infinitesimal rigidity]\label{thm:full}
For each $n=q+8\ge10$ let $g$ be the metric at the matching
point $p_q$ of Theorem~\ref{main}, normalized by $\Ric_g=g$.
Then $\mathcal K_g=0$. Equivalently, for every smooth symmetric
two-tensor $h$ on $\sph^n$,
\[
 D\Ric_g[h]=h
 \quad\Longleftrightarrow\quad
 h=\mathcal L_Vg\quad\text{for some smooth vector field }V .
\]
\end{theorem}

The quantifier over perturbations includes all angular variables.
The metric is selected separately in each dimension. We do not
assert uniqueness or rigidity of all zeros in $\mathcal M_q$.
If variation of the Einstein constant is allowed, differentiating
$\Ric_g=\lambda g$ at $\lambda=1$ replaces $h$ on the right of the
linearized equation by $h+\dot\lambda g$. Since $D\Ric_g[g]=0$,
the only additional direction is constant rescaling.

Two features of the proof are useful in passing from
Theorem~\ref{thm:broken} to Theorem~\ref{thm:full}.
First, the trace of the round block is fixed by the trace of the
base block, so that a round derivative square controls part of
the latter even in the presence of mixed entries. Second, a
pointwise positivity argument on all trace-free tensors would
fail in degree zero. For the two exceptional labels we bound
the dimension of any nonpositive subspace and exhibit a strictly
negative eigentensor in the same multiplicity space.

\subsection*{The matching problem}
The theory of the singular initial value problem explains why
the metric and shape operator of a singular orbit can leave
higher-order data free \cite{EW,VZ}. For the model here the two
left parameters come from the cubic coefficients in
\cite[Proposition~7.3]{LiuEtAl}. At the other end we prescribe
two data on the regular level of mean curvature $H=-8$ and impose
smooth closure at the pole. One travel time completes the list
of five variables. This choice lets us estimate the right end
uniformly as the dimension of the collapsing sphere tends to infinity.

Siffert \cite[Theorem~2.12 and Corollary~2.16]{Siffert}
gives a finite-dimensional reduction and the local isolation
criterion for a transverse matching point of expected dimension
zero. In our coordinates we must verify that nearby invariant
solutions are represented by the five data and that the matching
derivative is invertible at an actual zero. We must also account
for linearized solutions which may not arise from curves of
Einstein metrics. For the role of essential infinitesimal
deformations in unrestricted Einstein rigidity see
Koiso \cite[Proposition~2.5]{Koiso}.

Earlier computer-assisted work on spheres includes
\cite{NW,BH,Wang}. In particular, Buttsworth and Hodgkinson
\cite[Proposition~5]{BH} use a two-parameter matching argument
for a doubly warped metric on $\sph^{12}$. Here we enclose a
holomorphic error on five complex discs. Cauchy's estimate then
controls the derivative at the exact solution. We handle the
integers $2\le q\le31$ separately and cover $0<1/q\le1/32$
by 64 intervals.

Section~\ref{comparison} proves Theorem~\ref{curv}.
Sections~\ref{analysis} and~\ref{cape} set up the reduced equations
and the boundary estimates. Section~\ref{large} certifies the
matching points and their derivative bounds. Section~\ref{isolation}
passes from the matching map to invariant tensors on the sphere.
Sections~\ref{sect:broken} and~\ref{sect:freq} give the initial
symmetry and frequency restrictions. Sections~\ref{sect:dipole}
and~\ref{sect:higher} treat the scalar modes fixed by the left
action, proving Theorem~\ref{thm:left}. Section~\ref{sect:nontriv}
completes the proof of Theorem~\ref{thm:broken}. Section~\ref{sect:remaining}
proves Theorem~\ref{thm:full} by estimating the residual systems.
Section~\ref{replay} gives details of the rational verification.

\subsection*{Methodology and use of AI}
The proof uses ordinary differential equations for the two ends,
a contraction on a complex polydisc, and energy estimates
for the linearized Einstein equation. ChatGPT assisted with
developing the arguments, locating references, reconstructing
trial data, writing the verification programs and drafting the
manuscript. The original Python and C implementation was run on
all 94 cases, including the curvature tests and the scalar multiplier
estimates of Sections~\ref{sect:dipole} and~\ref{sect:higher}, and the
matrix inequalities in Section~\ref{sect:remaining}. The accompanying
Python version implements the same integer operations. The finite tests verify
bounds used in the proof. The geometric reduction and the
analytic arguments are given in the text.
The mathematical arguments and implementation require independent
review.

\section{A curvature bound and the location of a negative plane}\label{comparison}

We prove Theorem~\ref{curv} by modifying the comparison argument
of \cite[Lemma~8.2 and Proposition~9.6]{LiuEtAl}. The improvement
in the upper bound for the curvature of the round factor changes
the estimate for its contraction. A cubic comparison function
then suffices even for $q=2$.

\subsection{An upper bound from smooth closure}
Put $\lambda=q+7$ and use $\bar g=g/\lambda$, with
$\Ric_{\bar g}=\lambda\bar g$. In this section $s=t/\sqrt\lambda$,
$S=T/\sqrt\lambda$, and
\[
 (\bar a,\bar b,\bar c)(s)=
 \lambda^{-1/2}(a,b,c)(\sqrt\lambda\,s).
\]
We retain the horizontal radius $\bar a$ first. Primes now denote
$s$-derivatives. Following \cite[(8.1)--(8.5)]{LiuEtAl}, set
\[
 v=\tfrac17(\log(\bar a^4\bar b^3))',\qquad
 z=-(\log(\bar b/\bar a))',\qquad x=-\bar c'/\bar c,
\]
\[
 e=\bar c^{-2}-x^2-1=\lambda K_q(t)-1,\qquad
 P=qe+7(xv-1).
\]
On the regular interval $x,v,z>0$, and
$\bar b'/\bar b=v-4z/7>0$, so $z<7v/4$.

The region of \cite[(8.1)]{LiuEtAl} uses the upper edge
$e=4/q$. For context, the lower bound $e\ge0$ also follows from
\cite[Proposition~5.4 and Remark~5.5]{HPW}. Indeed, the compact
eight-dimensional base of the warped product with fibre $\sph^q$
has boundary at $s=S$, warping function $\bar c$ and scalar
curvature $56+q(q-1)e$, by tracing the base equation and using
the fibre equation. The cited scalar curvature bound is $56$.
Only the upper bound will be needed below.

The equations \cite[(8.3)--(8.5)]{LiuEtAl} give
\begin{align}
 x'&=x^2-7xv+8-(q-1)e,\label{eq:x}\\
 e'&=2xP,\qquad
 P'=\lambda ve+\big((q+1)x-8v\big)P-\tfrac{12}{7}xz^2,
 \qquad P(0)=\lambda e(0)/8 .\label{eq:barrier}
\end{align}
These identities hold without assuming that a trajectory stays
in the shooting rectangle. At the right end let $\tau=S-s$.
Smooth closure gives $\bar c=\tau+O(\tau^3)$ odd in $\tau$,
and $v=O(\tau)$. Hence $e=(1-\bar c'^2)/\bar c^2-1$ extends
smoothly and evenly, and $x=\tau^{-1}+O(\tau)$ implies
\begin{equation}\label{eq:P-end}
 P=e'/(2x)=O(\tau^2).
\end{equation}

Using $z<7v/4$ and $7xv=P+7-qe$ in \eqref{eq:barrier} gives
\begin{equation}\label{eq:better}
 P'>\tfrac74 v\big((q+4)e-3\big)
       +\big((q+1)x-\tfrac{35}4v\big)P.
\end{equation}
Write $b_*=3/(q+4)$. If $e\ge b_*$ and $P\ge0$ at a regular
point, then $P$ becomes strictly positive and stays positive.
Indeed, at any zero of $P$ in this region \eqref{eq:better}
gives $P'>0$, and $e$ increases while $P>0$. Near $S$ the
coefficient of $P$ in \eqref{eq:better} is positive, giving
$P'>0$ there. This contradicts \eqref{eq:P-end}.

If $e(0)\ge b_*$, then $P(0)>0$, which puts the solution
in the excluded region for small positive $s$. A first contact
with $b_*$ from below would have $e'\ge0$ and hence $P\ge0$,
also impossible. Thus $e<3/(q+4)$, which gives \eqref{upper}
since $1+3/(q+4)=\lambda/(q+4)$.

\subsection{Contraction of the round factor}
Put
\[
 \sigma=1-(\bar b/\bar a)^2,\qquad r=sz,\qquad
 L=s\bar a'/\bar a,\qquad h=qsx.
\]
By \eqref{monotoneclass}, $\sigma$ increases from zero to
a value greater than $4/5$. Let $s_0$ be the unique point
with $\sigma(s_0)=7/10$. Suppose that $\bar a''\le0$ on
$0<s<s_0$. By continuity the same holds at $s_0$.
Since $\bar a(0)=0$ and $\bar a'(0)=1$, we have
$\bar a\le s$ and $s\bar a'\le\bar a$. In particular
\[
 0<r<L\le1,\qquad v\le\bar a'/\bar a\le 1/s,
\]
where $L-r=s\bar b'/\bar b>0$.

The key change in the estimate of
\cite[Proposition~9.6]{LiuEtAl} is that \eqref{eq:x} now yields
\[
 x'+7x/s=x^2+7x(1/s-v)+8-(q-1)e
       >\frac{5\lambda}{q+4}.
\]
Multiplication by $s^7$ and integration from zero give
\[
 h\ge\frac{5q}{8(q+4)}\lambda s^2\ge\frac5{24}\lambda s^2.
\]
The horizontal equation \cite[(7.3)]{LiuEtAl} reads
\[
 \lambda s^2=-s^2\bar a''/\bar a+
 6\big((1+\sigma)(s/\bar a)^2-L^2\big)+(3r+h)L.
\]
Therefore $\lambda s^2\ge6\sigma+6(1-L^2)+(3r+h)L$.
If $3r+h\le6$, then $(1-L)(6(1+L)-3r-h)\ge0$, so
$h\ge(5/24)(6\sigma+3r+h)$. If $3r+h\ge6$, then
$h\ge6-3r>3>2\sigma+r$. In both cases
\begin{equation}\label{eq:hbound}
 h\ge A(2\sigma+r),\qquad A=15/19 .
\end{equation}

\subsection{A cubic comparison function}
For this argument let a dot denote $s\,d/ds$.
Equation \cite[(8.2)]{LiuEtAl} gives
\[
 \dot\sigma=2(1-\sigma)r,\qquad
 \dot r=(1-7L+3r+h)r+
 (s/\bar a)^2\sigma\left(10-\frac2{1-\sigma}\right).
\]
The last parenthesis is positive for $0<\sigma\le7/10$.
By \eqref{eq:hbound} and $L\le1$,
\[
 \dot r\ge f(\sigma,r),\qquad
 f(\sigma,r)=-6r+(3+A)r^2+2A\sigma r+
 \sigma\left(10-\frac2{1-\sigma}\right).
\]
Choose
\[
 G(\sigma)=\sigma+\tfrac7{16}\sigma^2+\tfrac14\sigma^3,\qquad
 R(\sigma)=\frac{1-\sigma}{\sigma^2}
 \big(f(\sigma,G)-2(1-\sigma)G G'\big),
\]
where $G'$ denotes differentiation in $\sigma$. Expansion gives
\begin{equation}\label{eq:polynomial}
 1216 R(\sigma)=144+301\sigma+2822\sigma^2-3817\sigma^3
                  -1138\sigma^4-744\sigma^5 .
\end{equation}
The function $R(\sigma)/\sigma^2$ is strictly decreasing for
$\sigma>0$, and $R(7/10)=374639/15200000>0$.
Thus $R>0$ on the comparison interval.

For $U=r-G(\sigma)$, subtraction gives
\[
 \dot U\ge B(s)U+\frac{\sigma^2}{1-\sigma}R(\sigma),\qquad
 B=-6+(3+A)(r+G)+2A\sigma-2(1-\sigma)G'.
\]
As $s\downarrow0$ we have $r,\sigma\to0$, so $B\to-8$ and
$U$ is bounded. Integrate in $\log s$ from $\log\varepsilon$.
For fixed $s>0$ the initial term
$U(\varepsilon)\exp(\int_\varepsilon^s B(u)\,du/u)$ tends to
zero since $B\le-4$ near zero. The forcing term is positive,
and its integral over $[s/2,s]$ alone gives a strictly positive
lower bound independent of $\varepsilon<s/2$. Thus $U>0$.
At $s_0$ this implies $r>G(7/10)=8001/8000$, contrary to $r<L\le1$.
Hence $\bar a''>0$ somewhere before $s_0$. The corresponding
horizontal radial curvature is negative and the ratio of the
radii is greater than $\sqrt{3/10}$. Rescaling preserves the
sign and the ratio. This proves \eqref{location} and completes the proof of
Theorem~\ref{curv}.

\section{Invariant tensors and the Einstein equations}\label{analysis}

We return to $\Ric_g=g$ and arclength $t$. The symbols
$x,y,z$ below denote the three logarithmic derivatives in this
scale. We use the equations and endpoint conditions of
\cite[\S7]{LiuEtAl} and explain how they apply to arbitrary
invariant perturbations.

\subsection{Orbit representations}
The three radii in \eqref{hopfmetric} suffice even if
we start with an arbitrary invariant metric. To see this, it is
enough to look at the stabilizer of one point of a regular orbit.
At the first coordinate vector of
$\HH^2$, the stabilizer in $\Sp(2)\times\Sp(1)$ consists of
$(\diag(h,k),h)$ with $h,k$ unit quaternions. It acts by
$w\mapsto kwh^{-1}$ on the horizontal copy of $\HH$ and by
$v\mapsto hvh^{-1}$ on the vertical copy of $\operatorname{Im}\HH$.
On the tangent space of the other sphere we have the standard
action of a separate factor $\OO(q)$.

Each of the three actions is transitive on its unit sphere, so an
invariant inner product on each summand is unique up to scale.
The summands are irreducible and pairwise inequivalent. Even when
two dimensions agree, the independent $\OO(q)$ action distinguishes
the corresponding summands. None has a nonzero fixed vector.
Thus no cross terms occur, even with the radial direction. In
arclength coordinates the metric is
\[
  g=dt^2+a(t)^2g_H+b(t)^2g_V+c(t)^2g_q.
\]
The same representation argument makes the radial--angular Ricci
components vanish.

We choose the normal $\partial_t$ pointing from the collapsing
$\sph^7$ to the collapsing $\sph^q$. Write
\[
 l=(x,y,z)=(a'/a,b'/b,c'/c),\qquad
 (d_1,d_2,d_3)=(4,3,q),\qquad H=\sum_i d_i l_i .
\]
The $l_i$ are the principal curvatures with multiplicities
$d_i$. In this order, \cite[Proposition~7.2, (7.2)]{LiuEtAl}
gives the intrinsic Ricci eigenvalues of the regular orbit as
\begin{equation}\label{ri}
 r_1=12a^{-2}-6b^2a^{-4},\qquad r_2=2b^{-2}+4b^2a^{-4},
 \qquad r_3=(q-1)c^{-2}.
\end{equation}
For the first two entries see also \cite[(1.6)]{Sbiti} with
horizontal parameter $a^2$ and three equal vertical parameters
$b^2$. By \cite[Proposition~7.2, (7.3)--(7.4)]{LiuEtAl},
the equation $\Ric_g=\lambda g$ is equivalent to
\begin{equation}\label{ein}
 l_i'=r_i-Hl_i-\lambda,\quad 1\le i\le 3,\qquad
 H'=-\lambda-4x^2-3y^2-qz^2 .
\end{equation}
Writing $d=\sum_i d_i$, $S=\sum_i d_i r_i$ and
$U=\sum_i d_i l_i^2$, the associated scalar constraint is
\begin{equation}\label{scalarconstraint}
 S-H^2+U=(d-1)\lambda.
\end{equation}
Once $a,b,x,y,z$ are given, the only term still unknown on
the left is the contribution $q(q-1)c^{-2}$ to $S$. This is why we can leave $c$ out of the
matching conditions. Section~\ref{cape} recovers both $c$ and
its differential equation from this constraint.

For the connected group the last tangent representation restricts
to the standard action of $\SO(q)$, still transitive on its unit
sphere for $q\ge2$. The same splitting therefore holds. In
particular every invariant metric or symmetric two-tensor for
the connected action is invariant under $G_q$, by density of
the regular set.

\subsection{Endpoint conditions and curvature data}\label{polar}
We use the sufficient conditions of
\cite[Proposition~7.1]{LiuEtAl} for smooth extension to the
standard sphere. At the left end we check that $a/t,b/t,c$
extend as even analytic functions with values $1,1,c(0)$,
where $c(0)>0$. At the right end we check that $a,b,c/\tau$
are even analytic in $\tau=T-t$ with values $a(T),b(T),1$,
where $a(T),b(T)>0$. Section~\ref{isolation} treats smooth
competitors and their variations separately.

In the notation of \cite[Proposition~7.3, (7.5)]{LiuEtAl},
after changing scale and exchanging the first two radii, write
\[
 a=t+\tfrac12 Xt^3+O(t^5),\qquad b=t+\tfrac12 Yt^3+O(t^5).
\]
The horizontal and vertical radial sectional curvatures
$-a''/a$ and $-b''/b$ tend to $-3X$ and $-3Y$, respectively.
Their difference in the order vertical minus horizontal is
$6k$, where $k=(X-Y)/2$. We write $X_0=X$ and $Y_0=Y$ below.
We use the maximum norm on vectors and its induced norm,
the maximum absolute row sum, on matrices.

\section{Using the mean curvature as a coordinate}\label{cape}

The two ends of our interval look quite different when $q$ is
large. At the left the coefficient of the pole of $H$ is always
seven. At the right, $H\sim -q/(T-t)$. Where should one stop
an integration begun at the right end?

We stop at $H=-8$ and solve a mixed problem on the remaining
cap. Throughout the construction $\lambda=1$, $\eps=1/q$, and
a dot denotes differentiation in arclength from the left.

\subsection{Eliminating the last radius}
Given $a,b,x,y,H$, we know $z$ from the trace and can read off
$c$ from \eqref{scalarconstraint}. Why, then, introduce six
variables? The extra one, $\gamma$, makes the equations polynomial
without adding a matching condition. Put
\[
 Y=(\alpha,\beta,\gamma,x,y,H)=(a^{-2},b^{-2},b^2a^{-4},x,y,H),
 \qquad J_0=H-4x-3y .
\]
Since $J_0=qz$, the term $qz^2$ in the radial equation of
\eqref{ein} becomes $\eps J_0^2$. Together with the first two
tangential equations this gives $\dot Y=\mathcal F_\eps(Y)$, where
\begin{align}
 \dot\alpha&=-2x\alpha,&\dot\beta&=-2y\beta,&
 \dot\gamma&=(2y-4x)\gamma,\notag\\
 \dot x&=12\alpha-6\gamma-Hx-1,&
 \dot y&=2\beta+4\gamma-Hy-1,&
 \dot H&=-1-4x^2-3y^2-\eps J_0^2 .\label{field}
\end{align}
Indeed, $\beta\gamma$ and $\alpha^2$ both solve $\dot f=-4xf$.
They agree everywhere if they agree at one regular point, or if
their ratio tends to one at an endpoint. There is a more substantial
question about $c$. Will the radius supplied by the constraint
satisfy the missing differential equation?

\begin{lemma}[Recovery of the omitted equation]\label{recovery}
Let $Y$ be a real solution of \eqref{field} on a connected regular
interval with $\alpha,\beta>0$ and $\beta\gamma=\alpha^2$. Put
\begin{equation}\label{reducedC}
 C=q+6+H^2-4x^2-3y^2-\eps J_0^2-4r_1-3r_2 .
\end{equation}
If $C>0$ at one point, then $C>0$ everywhere on the interval,
and $a=\alpha^{-1/2}$, $b=\beta^{-1/2}$ and
$c=\sqrt{q(q-1)/C}$ satisfy all of \eqref{ein}.
\end{lemma}
\begin{proof}
The constraint tells us what to try. If a third radius exists, then
$C=qr_3=q(q-1)c^{-2}$, so we should have $\dot C=-2zC$.
We can check this prediction using \eqref{field} alone. Write
\[
 D_0=4x+3y,\quad U_0=4x^2+3y^2,\quad
 S_0=4r_1+3r_2,\quad V_0=4xr_1+3yr_2 .
\]
Equation \eqref{field} gives
$\dot D_0=S_0-HD_0-7$ and
$\dot U_0=2V_0-2HU_0-2D_0$.
Differentiating $S_0=48\alpha+6\beta-12\gamma$ gives
$\dot S_0=-2V_0$. Hence
\begin{align*}
 \dot J_0
 &=6-U_0-\eps J_0^2-S_0+HD_0=C-q-HJ_0,\\
 \dot C
 &=2H(-1-U_0-\eps J_0^2)-2V_0+2HU_0+2D_0\\
 &\qquad -2\eps J_0(C-q-HJ_0)+2V_0\\
 &=-2J_0+2\eps qJ_0-2\eps J_0 C=-2\eps J_0 C .
\end{align*}
In particular, $C$ solves a scalar linear equation and keeps its
sign. We can now define $c$ by the positive square root in the
lemma and compute
\[
 z=\frac{\dot c}{c}=-\frac{\dot C}{2C}=\eps J_0 .
\]
Thus $4x+3y+qz=H$. The first identity now gives precisely the
missing tangential equation,
$\dot z=\eps C-1-Hz=(q-1)c^{-2}-1-Hz$.
\end{proof}

\subsection{Initial data at the collapsing seven-sphere}
Multiply each component by the power of $t$ that cancels its pole.
Write
\[
 v=(t^2\alpha,t^2\beta,t^2\gamma,tx,ty,tH)=(A,B,D,X,Y_2,Z).
\]
Then $t\dot v=F_\eps(v)-t^2 e$, where $e=(0,0,0,1,1,1)$ and
$F_\eps(v)=L(v)+Q_\eps(v,v)$ with
\begin{align*}
 L(v)&=(2A,2B,2D,X+12A-6D,Y_2+2B+4D,Z),\\
 Q_\eps(v,v)&=\big(-2XA,-2Y_2B,(2Y_2-4X)D,-ZX,-ZY_2,\\
 &\hspace{35mm}-4X^2-3Y_2^2-\eps(Z-4X-3Y_2)^2\big).
\end{align*}
Smooth closing fixes the constant term $v_0=(1,1,1,1,1,7)$.
The freedom lies in the next term. Write
$x=t^{-1}+X_0t+O(t^3)$, $y=t^{-1}+Y_0t+O(t^3)$ and
$H=7t^{-1}+H_1t+O(t^3)$. The multiplicities four and three
suggest taking a weighted mean. We pair it with the curvature
parameter $k$ of Section~\ref{polar} and put
\[
 m=\frac{4X_0+3Y_0}{7},\qquad k=\frac{X_0-Y_0}{2},\qquad
 X_0=m+\frac{6k}{7},\quad Y_0=m-\frac{8k}{7}.
\]
The left expansion in \cite[Proposition~7.3, (7.5)]{LiuEtAl}
gives the two free data after changing scale. In our variables
$J_0=O(t)$, so the constant term in the radial equation gives
$H_1=-1-8X_0-6Y_0=-1-14m$. The coefficient of $t^2$ in $v$
used to start the matching calculation is
\[
 v_1=(-X_0,-Y_0,Y_0-2X_0,X_0,Y_0,-1-14m).
\]
Equivalently $(2I-DF_\eps(v_0))v_1=-e$. Introduce $R$ by
$v=v_0+t^2 R$. In the rest of the paper $Q_\eps(Y)$ abbreviates
$Q_\eps(Y,Y)$. We have
\begin{equation}\label{eq:left}
 t\dot R=K R-e+t^2 Q_\eps(R),\qquad
 K=DF_\eps(v_0)-2I,\qquad R(0)=v_1 .
\end{equation}
The matrix $K$ is independent of $\eps$ because
$7-4-3=0$. Its eigenvalues are $-10,-8,-3,-2,0,0$.

To express $c(0)$ in terms of $m$ use
$C=q+\dot J_0+HJ_0$ from Lemma~\ref{recovery}.
Since $J_0=jt+O(t^3)$ with $j=-1-21m$,
we get
\[
 C(0)=q+8j=q-8(1+21m).
\]
Once the series for $v$ converges, both $\dot J_0$ and $HJ_0$ are
even and analytic at zero. The displayed value is positive for
the real parameters of Section~\ref{large}, so $c$ is positive,
even and analytic there as well.

\subsection{The coordinate at the right end}
On a real solution $\dot H\le-1$, so $s=-H$ increases. Where
$H<0$ put $w=s^{-2}$. Since $s\sim q/(T-t)$ at a smooth right
end, $w$ vanishes there to order two. Thus increasing $w$ from
zero takes us \emph{inward}.

On this cap put $u=sx$ and $v=sy$. Here $u,v$ are scalar
functions of the mean curvature coordinate. Set $W=1/64$, so the section
$s=8$ corresponds to $w=W$. With $z=(u,v)$ let
\[
 T_z=4u+3v,\qquad
 B_z=\eps+w+2\eps wT_z+w^2(4u^2+3v^2+\eps T_z^2).
\]
Since $J_0=-s-T_z/s$, equation \eqref{field} gives
$\dot s=B_z/w$ and $\dot w=-2\sqrt w B_z$. Hence
\[
 B_z\frac{d\alpha}{dw}=u\alpha,\qquad
 -B_z\left(u+2w\frac{du}{dw}\right)
       =\dot x=12\alpha-6\gamma+u-1 .
\]
The remaining equations follow by the same substitutions.
Prescribing two radii at $w=W$ and imposing boundedness at zero
turns these equations into the problem below.

% The letters X and z below are local to this estimate.
\subsection{A cap estimate with data at a regular level}
\label{sec:cap-eight}

Set $E=\eps$, $0<E\le1/2$, $W=1/64$, $w=Wr$, $h=E+w$,
and $h_1=E+W$. On $0\le r\le1$ write
\[
 X=(\alpha,\beta,\gamma),\qquad z=(u,v),\qquad
 \mathcal D(z)=(u,v,2u-v),\qquad T_z=4u+3v .
\]
In this subsection $z$ denotes the pair of fast variables.
In this notation let
\[
 f(X)=(1-12\alpha+6\gamma,1-2\beta-4\gamma).
\]
We prescribe $X$ at the \emph{regular} end, and require boundedness
at zero. The equations, with derivatives in $r$, are
\begin{equation}\label{eq:cap-eight}
 \begin{aligned}
 B_z X_i'&=W\mathcal D_i(z)X_i,\qquad
       X(1)=h_1(A,B_0,A^2/B_0)=:\chi,\\
 2r B_z z'+(1+B_z)z&=f(X).
 \end{aligned}
\end{equation}
We use the maximum of the uniform norms of the components.
All decimals in the following estimates denote exact rationals.

\begin{lemma}\label{lem:cap-eight}
Let $(\widehat X,\widehat z)$ be a polynomial trial, possibly
complex. Assume $B_0\ne0$ and
\[
 (|A|,|B_0|,|A^2/B_0|)\le M=(0.60,3.20,0.14)
\]
componentwise. Assume that the three errors
\[
 \begin{aligned}
 d_1&=\|\widehat X(1)-\chi\|_\infty,\\
 d_X&=\max_i\|B_{\widehat z}\widehat X_i'
                   -W\mathcal D_i(\widehat z)\widehat X_i\|_\infty,\\
 d_z&=\|2rB_{\widehat z}\widehat z'
           +(1+B_{\widehat z})\widehat z-f(\widehat X)\|_\infty
 \end{aligned}
\]
are each at most $10^{-18}$, and
$\|f(\widehat X)-\widehat z\|_\infty\le1/2$.
For each $z$ with $\|z-\widehat z\|_\infty\le R=7\cdot10^{-15}$
assume the pointwise bounds
\[
 |\mathcal D_i(z)|\le1.1,\qquad |\operatorname{Im}\mathcal D_i(z)|\le0.01,\qquad
 \operatorname{Re}\mathcal D_i(z)\ge
 \begin{cases}
  0.60,&E\le W,\\
  0.15,&E>W .
 \end{cases}
\]
For these three tests it suffices to allow an error
$R,R,3R$, respectively for the first, second and third components
of $\mathcal D(\widehat z)$.

Then \eqref{eq:cap-eight} has exactly one continuous solution
in this fast-variable ball, with the differential equations
imposed on $(0,1]$. It satisfies
\[
 \|z-\widehat z\|_\infty
 \le \frac{1.001}{1-0.55}\big[d_z+18(d_1+160d_X)\big]
 <7\cdot10^{-15},\qquad
 \|X-\widehat X\|_\infty<1.1\cdot10^{-15}.
\]
In particular the errors in $u(1)/8$ and $v(1)/8$ are less than
$8.75\cdot10^{-16}$. For fixed $E>0$ the solution extends
holomorphically across $r=0$ and depends holomorphically on
complex parameters on any open polydisc where the data and trial
are holomorphic and the stated bounds hold uniformly.
\end{lemma}

\begin{proof}
\stephead{The denominator}
For $z,\tilde z$ in the ball and $d=\|z-\tilde z\|_\infty$,
\[
 |B_z-B_{\tilde z}|
 \le w(14E+15.4w+107.8Ew)d\le18whd .
\]
The same estimate holds on segments to the real part. In
particular $|\operatorname{Im}B_z|\le0.18wh\le0.003h$.
The real parts of $u,v$ exceed the moduli of their imaginary
parts, and the same holds for $T_z$. Thus
\[
 \operatorname{Re}B_z\ge h,\qquad
 |B_z|/h\le 1+15.4W+8.47W+59.29W^2<1.4 .
\]
Consequently $|B_z|/\operatorname{Re}B_z\le1.001$.
Writing $B_z/h=p+ib$ with $1\le p\le1.4$ and $|b|\le0.003$
gives
\[
 \operatorname{Re}\frac{h\mathcal D_i(z)}{B_z}
 \ge \frac{\operatorname{Re}\mathcal D_i(z)-0.00003}{1.4+0.003^2}
 \ge\mu,\qquad
 \mu=\begin{cases}0.4,&E\le W,\\0.1,&E>W.\end{cases}
\]

\stephead{Backward integration}
For an input $z$ solve the first equation exactly by
\[
 X_i[z](r)=\chi_i\exp\left(-\int_r^1
                        \frac{W\mathcal D_i(z)}{B_z}\,ds\right).
\]
The modulus of the propagator from $s$ down to $r$ is at most
$(h(r)/h(s))^\mu$. Thus the absolute residual in the
undivided equation has amplification bounded by
\[
 \int_r^1\left(\frac{h(r)}{h(s)}\right)^\mu\frac{ds}{h(s)}
 =\frac{1-(h(r)/h_1)^\mu}{W\mu}
 \le\min\left\{\frac1E,\frac1{W\mu}\right\}\le160 .
\]
This gives $\|X[\widehat z]-\widehat X\|_\infty\le d_1+160d_X$.
In particular the test on $d_X$ does not require division of a
polynomial residual by a small $E$.

Write $L=(1,1,3)$. The difference of the two exponents in the
formula for $X_i$ is at most
$(L_i+0.31)d\,y$, where $y=\log(h_1/h(r))$. Indeed
$18W\cdot1.1<0.31$ and $\int_r^1 W/h(s)\,ds=y$.
Integrating the complex exponential on the segment between its
arguments yields
\[
 |X_i[z](r)-X_i[\tilde z](r)|
 \le M_i h_1 (L_i+0.31)d\,y e^{-\mu y}.
\]
For $E\le W$ use $h_1\le2W$ and
$y e^{-0.4y}\le1/(0.4\exp(1))<1$.
For $E>W$ use $y\le W/E$ and $h_1 W/E\le2W$. Hence
\[
 \begin{aligned}
 \|X_i[z]-X_i[\tilde z]\|_\infty&\le C_i d,\qquad
       C_i=2W M_i (L_i+0.31),\\
 \|f(X[z])-f(X[\tilde z])\|_\infty
   &\le\max\{12C_1+6C_3,\,2C_2+4C_3\}d<0.4d
 \end{aligned}
\]
when $d>0$. Each $C_i$ is less than $0.132$.

\stephead{Forward integration}
Let $\mathcal L_z y=2rB_z y'+(1+B_z)y$.
For continuous $g$ the unique bounded solution of
$\mathcal L_z y=g$ is
\[
 y(r)=\int_0^r\exp\left(-\int_s^r
      \frac{1+B_z(t)}{2tB_z(t)}\,dt\right)\frac{g(s)}{2sB_z(s)}\,ds .
\]
Indeed the real part $a_z(t)$ of the inner integrand is at least
$1/(2t)$, and
$|1/(2t B_z(t))|\le1.001a_z(t)$.
Integrating with $a_z(s)$ as weight gives exactly one.
Thus the integral converges and
$\|y\|_\infty\le1.001\|g\|_\infty$.
The homogeneous solution is unbounded at zero unless zero.
Subtracting the constant $g(0)/(1+E)$ and applying the same
estimate on $[0,r]$ shows that $y$ extends continuously with
that value.

Define $\mathcal T z=\mathcal L_z^{-1} f(X[z])$.
For $d=\|z-\widehat z\|_\infty$ subtraction of the trial equation
gives
\[
 \begin{aligned}
 \|\mathcal T z-\widehat z\|_\infty
 &\le1.001\big[d_z+18(d_1+160d_X)+0.4d
             +18Wd(1/2+d_z)\big]\\
 &\le 1.001\big[d_z+18(d_1+160d_X)\big]+0.55d<R .
 \end{aligned}
\]
For the term involving $B_z-B_{\widehat z}$ we used
\[
 |B_{\widehat z}|\,|2r\widehat z'+\widehat z|
 \le |f(\widehat X)-\widehat z|+d_z
\]
componentwise. For two inputs replace the trial on the right by
the exact output $y=\mathcal T\tilde z$. Since
\[
 \|f(X[\tilde z])-y\|_\infty
 \le 1/2+18(d_1+160d_X)+0.4R+R<0.51 ,
\]
the Lipschitz constant of $\mathcal T$ is at most
$1.001(0.4+18W\cdot0.51)<0.55$. The contraction principle proves
existence, uniqueness in the ball and the claimed error estimates.

\stephead{Holomorphic dependence and closing}
Iterate from $\widehat z$. For fixed $E>0$ all integrals preserve
holomorphic dependence on the auxiliary parameters. In the
forward integral the kernel for fixed $r>0$ is bounded by
$(s/r)^{1/2}/(2sE)$, and at $r=0$ we have the explicit continuous
value. Uniform contraction gives holomorphic limits.

To see analyticity at zero, fix the resulting $X(0)$ and set
$\nu=(1+E)/(2E)$. On a small complex disc solve the slow
equations forward from $X(0)$ by the exponential formula with
the corresponding limits and sign. Call the solution $X_z$.
The fast equation can be written
\[
 rz'+\nu z=\frac{f(X_z)}{2E}
       +\frac12(B_z^{-1}-E^{-1})(f(X_z)-z).
\]
On a fixed bounded ball of holomorphic functions about the
constant $z(0)=f(X(0))/(1+E)$, both $X_z-X(0)$ and
$B_z^{-1}-E^{-1}$ have sup norm and Lipschitz constant
$O_E(\rho)$ on a disc of radius $\rho$. Indeed $B_z-E=O_E(r)$
with the same bound for its input derivative, and the slow
integral has length at most $\rho$. The inverse of
$r\partial_r+\nu$ is $p\mapsto\int_0^1 t^{\nu-1}p(tr)\,dt$,
of norm at most $1/\nu$. Thus this last integral equation maps
the ball into itself contractively for small $\rho$. Its solution
agrees with the previous continuous solution by the same argument
on the real subinterval. The radius can be chosen locally uniformly
in the auxiliary parameters. Ordinary analytic continuation applies
at positive $r$. No uniform complex radius at $E=0$ is asserted.
\end{proof}

If $A,B_0$ are real and positive and the trial is real, the
solution is real and its three slow components are positive.
The logarithmic derivatives in \eqref{eq:cap-eight} give
$\beta\gamma=\alpha^2$ identically by the data at $r=1$.
For exact checks one can bound each polynomial defect by the sum
of the absolute values of all its coefficients in $2r-1$ and the
normalized parameters. For the third boundary datum first clear
$B_0$ and divide the resulting bound by a certified lower bound
for $|B_0|$.

\subsection{Polar closure and the ratio on the cap}
For fixed $E=1/q>0$ put $\zeta=\sqrt w$ and use inward distance
\begin{equation}\label{cap:distance}
 d(\zeta)=\int_0^\zeta\frac{d\sigma}{B_z(\sigma^2/W)} .
\end{equation}
For a real positive solution from Lemma~\ref{lem:cap-eight}
this is strictly increasing. It is analytic and odd near zero
with $d'(0)=1/E=q$. The inverse is odd as well. Thus the surviving
radii are even and positive as functions of $d$. Since
$H=-1/\zeta$ and $(x,y)=\zeta(u,v)$, equation \eqref{reducedC}
gives
\[
 C=(1-E)\zeta^{-2}+O(1),\qquad
 c=\sqrt{q(q-1)/C}=q\zeta+O(\zeta^3).
\]
The regular part of $C$ is even analytic. Consequently $c$ is odd
analytic in $d$ and has derivative one at the endpoint. This is
the smooth collapse in Section~\ref{polar}. The recovery lemma
continues $c$ wherever the real shot is regular.

To check \eqref{monotoneclass} for the transverse solution we
need a ratio estimate on its cap. The separation of $u$ and $v$
at $r=0$ need not have a uniform positive lower bound as $E$
tends to zero.

\begin{lemma}\label{cap:ratio}
On a real positive cap in Lemma~\ref{lem:cap-eight}, suppose
$B_0>5A$. Then $\beta/\alpha>5$ and $u>v>0$ on $[0,1]$.
\end{lemma}
\begin{proof}
Put $\rho=\beta/\alpha$, $L=\log(\rho/5)$ and
$D(r)=(h(r)/h_1)^\mu$ with $\mu$ as in the cap estimate.
By backward integration $0<X_i\le M_i h_1D(r)$.
The source for the difference of the fast equations is
\[
 f_1-f_2=2\beta(1-1/\rho)(1-5/\rho)
        =2(\alpha-\gamma)(\rho-5).
\]
If $\rho\ge5$, then $0\le1-5/\rho\le L$. For $\rho\le5$ we
have $5-\rho\le5|L|$ and
$|\alpha-\gamma|\le\max(\alpha,\gamma)$. In either case
$|f_1-f_2|\le6.4h_1D(r)|L|$.
The real forward kernel is positive and its mass on $[0,r]$
is at most one, by the proof of Lemma~\ref{lem:cap-eight}.
As $D$ is increasing,
\[
 |u-v|(r)\le6.4h_1D(r)\|L\|_\infty.
\]
The variation of $L$ on the whole interval is therefore bounded by
\[
 \int_0^1\frac{W|u-v|}{B_z}\,dr
 \le6.4h_1\min\{1/\mu,W/E\}\|L\|_\infty
 \le\tfrac12\|L\|_\infty .
\]
Here we split at $E=W$ as before. Since $L(1)>0$, a zero of
$L$ would force the variation to be at least $\|L\|_\infty>0$.
Hence $L>0$. Now $f_1-f_2>0$, so positivity of the forward
kernel and the value at zero yield $u>v$. The bound on $v$ is
part of the cap estimate.
\end{proof}

\section{A transverse matching in every dimension}\label{large}

Fix $E=\eps=1/q$. The left solution $Y_L$ runs from $t=0$ to
$t_m=5/2$ with data $m,k$. The right cap gives data
\[
 Y_*=(\alpha(1),\beta(1),\gamma(1),u(1)/8,v(1)/8,-8)
\]
in the variable $r$ of \eqref{eq:cap-eight}. From $Y_*$ run
\eqref{field} backwards for time $\ell$ to obtain $Y_R$.
With $\pi Y=(\alpha,\beta,x,y,H)$ our map is
\begin{equation}\label{shoot}
 p=(m,k,A,B_0,\ell),\qquad
 \Phi(p)=\pi(Y_L(t_m)-Y_R).
\end{equation}
The notation $Y_R$ refers to the final value of the backward
integration. The parameter $\ell$ can be complex because we
put the integration on a fixed real time interval and multiply
the vector field by $-\ell$.

\subsection{Boxes and the comparison to an affine map}

The coefficient data in Section~\ref{replay} specify a
real polynomial $p_*(s)$ for each of the following 94 cases.
Here $s$ is a parameter in $[-1,1]$, unrelated to the cap variable
$-H$ used earlier.
\begin{itemize}
\item For $q=2,\ldots,31$ use $E=1/q$ and a constant center.
\item For $i=0,\ldots,63$ use $E=(2i+1+s)/4096$ and discard
$E=0$. The union is $(0,1/32]$.
\end{itemize}
Throughout a case put
\begin{equation}\label{eq:box}
 p=p_*(s)+D_*\xi,\qquad
 D_*=2^{-46}\diag(1,24000,60,320,100),\quad \|\xi\|_\infty<1 .
\end{equation}
The estimates allow complex $\xi$ but require real $s$. The
right cap trial is polynomial in $2r-1,s$ and affine in
$\xi_3,\xi_4$. We use the bound of Lemma~\ref{lem:cap-eight}
with the actual defects for the errors in $u/8,v/8$.

For orientation, the following centers are rounded, and do not
replace the exact input data.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$q$ & $m$ & $k$ & $A$ & $B_0$ & $\ell$\\
\midrule
2 & $-.0370464$ & 4.0889930 & .1185462 & .6159303 & 1.9392151\\
7 & $-.0238741$ & 5.1487775 & .2569518 & 1.3540909 & 2.5334545\\
31 & $-.0089276$ & 6.4020088 & .3976799 & 2.1158209 & 3.9174086\\
32 & $-.0087042$ & 6.4210108 & .3995298 & 2.1258943 & 3.9516359\\
128 & $-.0026680$ & 6.9366318 & .4411155 & 2.3533985 & 5.2828138\\
4096 & $-.0002970$ & 7.1402268 & .4469885 & 2.3868953 & 6.2337647\\
\bottomrule
\end{tabular}
\end{center}

Let $\Delta(s)+M(s)\xi$ be the difference of the two projected
trial solutions. Denote by $b^L,b^R$ componentwise enclosures
of the errors in the two six-vectors. Take $P=M(0)^{-1}$, with
the constant matrix in an individual dimension used as is. If
$\Delta_j,M_j$ are coefficients in ascending powers of $s$, set
\begin{align*}
 d_i&=\sum_{j\ge0}|(P\Delta_j)_i|,&
 l_i&=\sum_{j\ge1}\sum_{k=1}^5 |(PM_j)_{ik}|,\\
 e_i&=(|P|\pi(b^L+b^R))_i,&
 \eta&=\max_i(d_i+l_i+e_i).
\end{align*}
Matrix absolute values here and below are entrywise. Then
\begin{equation}\label{eq:test}
 \|P\Phi(p_*(s)+D_*\xi)-\xi\|_\infty\le\eta .
\end{equation}
Multiplying by $P$ before taking absolute values is important.
For instance, movement of the length parameter may cancel part
of the change in the cap data.

\begin{proposition}[Validated matching]\label{prop:bounds}
In every case the two integrations exist and are holomorphic
in the indicated complex polydisc. The real parameters obey
\[
 3X_0>10,\quad -3Y_0>14,\quad C(0)>0,\quad
 k>0,\quad A>0,\quad B_0>5A,\quad 0<\ell<7 .
\]
On the real regular integrations up to $H=-8$ one has
$x>y>0$ and $4x+3y-H>0$. The matrix $M(0)$ is invertible
and the bounds below hold. The first three numerical columns are
bounds for the maxima of the corresponding components. Entries
are rounded up, except the exact zero.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Case & $\max d_i$ & $\max l_i$ & $\max e_i$ & $\eta$\\
\midrule
$q=2,\ldots,31$ & .0002 & 0 & .0306 & .0308\\
$i=0,\ldots,31$ & .0023 & .0089 & .0233 & .0316\\
$i=32,\ldots,63$ & .0022 & .0083 & .0198 & .0267\\
\bottomrule
\end{tabular}
\end{center}
In particular $\eta<4/125$ uniformly.
\end{proposition}

We give the error argument for the proposition first, followed by
the discrete tests needed to certify its numerical bounds.

\subsection{The first left interval}
Use $t_0=5/512$ and $\theta=(t/t_0)^2$. For each component
of a power series in $\theta$ sum the absolute values of its
coefficients, and take the maximum over components. This is our
series norm. For trial polynomials, bounds are uniform in $s,\xi$
by summing absolute coefficients in these variables as well.
The inverse of $2\theta\partial_\theta-K$ on positive degrees
has norm at most three. To see this, set
\[
 T_0=\begin{pmatrix}
 -3&1&2&1&3&1\\
 4&1&2&-4&-4&0\\
 -10&1&2&2&10&2\\
 -12&3&1&0&-3&-1\\
 16&3&1&0&4&0\\
 0&6&7&0&0&8
 \end{pmatrix}.
\]
Direct multiplication gives
$KT_0=T_0\diag(-10,-8,-3,-2,0,0)$.
For $j\ge181$ the Neumann series gives
$\|(2jI-K)^{-1}\|_\infty\le1/335$ since $\|K\|_\infty=27$.
For $1\le j\le180$ form the inverses using this diagonalization.
The entrywise maximum of their absolute values and the matrix
with all entries $1/335$ has row sums at most $12/5$.
The entrywise maximum is taken first because different powers
can realize different maxima.

Write $\mathcal R$ for this inverse on positive degrees, with
zero constant coefficient. The desired fixed point solves
\[
 R=v_1+\mathcal R\big(t_0^2\theta Q_E(R)\big).
\]
Using the absolute coefficient sums, the Lipschitz constant
on the ball $\|R\|\le22$ is at most
$6(7+64E)22t_0^2<1/2$. In this estimate $7+64E$ bounds
the norm of the bilinear form polarizing $Q_E$.
Let $\widehat R$ be the degree twelve trial and let $a$ bound
its error in the constant coefficient. Let $b$ bound the norm
of the positive-degree part of
\[
 (2\theta\partial_\theta-K)\widehat R+e
       -t_0^2\theta Q_E(\widehat R).
\]
The fixed point defect is at most $a+3b$. We verify
$\|\widehat R\|+10^{-10}<22$ and $2(a+3b)<10^{-10}$.
The closed ball of radius $2(a+3b)$ around the trial is
therefore invariant and contractive. Evaluation at $\theta=1$
gives the starting enclosure for the regular integration.
The limit is analytic at zero and holomorphic in the shooting
variables by uniform iteration. Convergence in the series norm
gives continuity at $\theta=1$, where the equation is regular.

\subsection{The two regular integrations}
We use a local time $\theta\in[0,1]$ on each piece. On the left
take, in order, $k'=8,7,\ldots,1$, and for each such $k'$
take $j=8,\ldots,15$. Put
\[
 t=\frac{5(j+\theta)}{16\cdot2^{k'}},\qquad
 (j+\theta)R_\theta=KR-e+t^2Q_E(R).
\]
There are 64 consecutive pieces, ending at $5/2$. On the right
use 64 pieces of equal backward length, so that
\[
 64Y_\theta=\ell(e-L_0Y-Q_E(Y)),\qquad
 L_0Y=(0,0,0,12\alpha-6\gamma,2\beta+4\gamma,0).
\]
The time degrees are 34 on the left and 24 on the right.
At each step the next trial starts at the preceding polynomial
evaluated at one, with no truncation in this evaluation.

We describe the enclosures in detail. Write $\widehat V$ for a
trial of $R$ or $Y$, $v$ for its coefficient independent of
$\theta,s,\xi$, $r$ for the vector of absolute sums of all
other coefficients, and $l$ for the absolute sums of terms linear
in $\xi$. All regular trials are affine in $\xi$. Let $b_0$
bound the coefficient sums of the defects of degrees zero and
one in $\xi$ in the equations as displayed, including arithmetic
errors. Define the nonnegative quadratic map
\[
 Q_E^+(a,b,c,x,y,H)=
 \begin{pmatrix}
 2xa\\2yb\\(2y+4x)c\\Hx\\Hy\\
 4x^2+3y^2+E(H+4x+3y)^2
 \end{pmatrix}.
\]
Its derivative is nonnegative on the positive orthant.
For the left equations, with $t_-,t_+$ the ends of the step,
the full defect is bounded by
\[
 f_L=b_0+t_+^2Q^+_{E_+}(l).
\]
The same rule on the first interval, with $t_+=t_0$, gives the
bound $b$ above by taking the maximum. We use a central $E_c$
and a radius $E_r$ with $|E-E_c|\le E_r$, $E_+=E_c+E_r$.
Let $J=DQ_{E_c}(v)$ and put
\[
 U=DQ^+_{E_+}(r+10^{-10}\one)
          +DQ^+_{E_r}(|v|)-DQ^+_0(|v|).
\]
Then $|DQ_E(V)-J|\le U$ throughout the tube
$\|V-\widehat V\|_\infty\le10^{-10}$, by linearity of the
derivative in $V$ and affine dependence on $E$.

For a real matrix $A$ denote by $\mathfrak m(A)$ the matrix with
the same diagonal and the absolute values of the other entries.
Use the error coordinates $D^{-1}(V-\widehat V)$ with $D=T_0$
on the first 32 regular left pieces and $D=I$ thereafter.
Let $b$ now denote a vector of componentwise absolute error
bounds in these coordinates. In time $d\tau=d\theta/(j+\theta)$
the comparison equation is $b'=C_L b+|D^{-1}|f_L$ with
\begin{align*}
 C_L={}&\mathfrak m\big(D^{-1}(K+t_-^2J)D\big)\\
 &+|D^{-1}|\big((t_+^2-t_-^2)|J|+t_+^2U\big)|D|.
\end{align*}
Initialize by applying $|T_0^{-1}|$ to the first enclosure.
At the coordinate change multiply by $|T_0|$. At $t_m$ the
errors in the last three components acquire a factor $t_m$
when $R$ is converted to $Y$, while the first three are unchanged.

On the right use the original coordinates, $d\tau=d\theta/64$,
$J_R=-L_0-J$, and write $\ell_0$ for the constant coefficient
of $\ell$, $\omega$ for the sum of its other absolute coefficients,
$\ell_+=\ell_0+\omega$, and $\delta_\ell=(D_*)_{55}$.
The corresponding comparison equation is $b'=C_R b+f_R$ with
\begin{align*}
 C_R&=\ell_0\mathfrak m(J_R)+\omega|J_R|+\ell_+ U,\\
 f_R&=b_0+\ell_+Q^+_{E_+}(l)
             +\delta_\ell(|J_R|+U)l .
\end{align*}
Indeed the omitted terms in the defect consist of the quadratic
part in the state increment multiplied by the full length, and
the product of the length increment with the first derivative
at the trial with $\xi=0$ applied to the state increment.
The initial bounds for $X$ are $10^{-18}$ by the boundary test.
For $x,y$ we use Lemma~\ref{lem:cap-eight} and the rounding
allowance in Section~\ref{replay}. The error in $H=-8$ is zero.

For either comparison, subtract the trial equation and integrate
the derivative of the field on the segment between the two
states. In a nonzero component the derivative of the modulus
uses the real part of the diagonal coefficient. For a zero
component the same upper bound holds for the upper right
derivative. This proves the componentwise differential inequality
even for complex states. Since the off-diagonal entries of $C_L$
and $C_R$ are nonnegative, the comparison solutions dominate the
absolute errors. We check a strict bound below $10^{-10}$ on the
entire step in the original coordinates. Thus a first exit from
the tube is impossible. Ordinary continuation and analytic
dependence for the polynomial equations give existence and
holomorphy up to each final time.

\subsection{End of the matching argument}

\begin{proof}[Proof of Proposition~\ref{prop:bounds}]
For each of the 94 cases use the coefficient arrays and the
arithmetic rules of Section~\ref{replay}. The parameter
inequalities follow by subtracting from the constant coefficient
the sum of absolute values of the others, using the upper bound
on $m$ in $C(0)=q-8(1+21m)$. In particular, if $m_-,m_+$
enclose the first parameter and $k_-$ bounds the second from
below in the real box, the two curvature tests in each case are
\[
 3(7m_-+6k_-)>70,\qquad 3(8k_--7m_+)>98 .
\]
The tests on the right polynomial
verify the hypotheses of Lemma~\ref{lem:cap-eight}. The left
series and the two regular integrations give the following
componentwise maxima. The last column bounds the error of the
cap trial in $u(1)/8,v(1)/8$ before rounding.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Case & $\|b^L\|_\infty$ & $\|b^R\|_\infty$ & Cap error\\
\midrule
$q=2,\ldots,31$ & $2.20\cdot10^{-14}$ & $7\cdot10^{-16}$ & $1.2\cdot10^{-22}$\\
$i=0,\ldots,31$ & $4.5\cdot10^{-15}$ & $1.6\cdot10^{-15}$ & $3.0\cdot10^{-22}$\\
$i=32,\ldots,63$ & $4.9\cdot10^{-15}$ & $9\cdot10^{-16}$ & $5\cdot10^{-23}$\\
\bottomrule
\end{tabular}
\end{center}

For the signs let $V$ denote $R$ on the left and $Y$ on the
right, numbering components from one. On each piece, including
the left power series, form the trial combinations
\[
 \widehat V_4-\widehat V_5,\qquad
 4\widehat V_4+3\widehat V_5-\widehat V_6.
\]
Both have lower bound greater than $10^{-9}$. To get a lower
bound retain the constant term, add only the negative pure time
coefficients, and subtract the absolute values of all coefficients
involving $s$ or $\xi$. This uses $0\le\theta\le1$ and real
parameters. For $\widehat V_5$ use its constant term minus the
absolute sum of all other coefficients. This gives a lower bound
greater than $10^{-10}$ after adding $1/t_+^2$ on the left and
zero on the right. The tube bounds preserve all three signs.
Indeed on the left $x-y=t(R_4-R_5)$,
$4x+3y-H=t(4R_4+3R_5-R_6)$ and $y=t(t^{-2}+R_5)$.
On the right the inequalities are already in the desired
variables.

Finally, rational elimination inverts $M(0)$ in each case.
Computing $d_i,l_i,e_i$ gives the bounds in the proposition.
All entries in both tables are tested as rational inequalities.
\end{proof}

\begin{corollary}[Uniform transversality]\label{transverse}
For each integer $q\ge2$ the chosen box \eqref{eq:box} contains
a unique zero $p_q=p_*(s)+D_*\xi_q$ of \eqref{shoot}. The zero
is real, $\|\xi_q\|_\infty<4/125$, and the scaled derivative
$J_q=P D_p\Phi(p_q)D_*$ satisfies
\[
 \|I-J_q\|_\infty<4/121,\qquad
 \|J_q^{-1}\|_\infty<121/117 .
\]
At a parameter common to two interval cases the statement
applies separately to each box.
\end{corollary}
\begin{proof}
Fix the real interval parameter $s$. On the complex unit polydisc
set $B(\xi)=\xi-P\Phi(p_*(s)+D_*\xi)$. By \eqref{eq:test},
$\|B\|_\infty\le\eta<4/125$. Thus every fixed point lies in
the closed polydisc of radius $1/2$, which $B$ maps into itself.
For any vector $h$ of maximum norm one, apply the Cauchy estimate
on complex lines to each component of $B(\xi+\zeta h)$ and let
the radius tend to $1-\|\xi\|_\infty$. This gives
\[
 \|DB(\xi)\|_\infty\le\frac{\eta}{1-\|\xi\|_\infty}.
\]
On the smaller polydisc $2\eta<1$ is a Lipschitz bound.
The contraction theorem gives a unique fixed point $\xi_q$.
It is real by conjugation, and $\|\xi_q\|_\infty\le\eta$.
Since $P$ is invertible this proves the assertion about the zero.
At the fixed point
\[
 \|I-J_q\|_\infty=\|DB(\xi_q)\|_\infty
 \le\frac{\eta}{1-\eta}<\frac4{121}.
\]
The Neumann series gives the inverse bound. Since $P,D_*$
are invertible, $D_p\Phi(p_q)$ is invertible as well.
\end{proof}

\begin{lemma}\label{selectedmetric}
The transverse zero of Corollary~\ref{transverse} determines a
metric in $\mathcal M_q$.
\end{lemma}
\begin{proof}
At the real zero both shots have positive $\alpha,\beta$,
by their scalar differential equations. The identity
$\beta\gamma=\alpha^2$ holds on the left by the leading terms,
and on the right by the cap data. Thus the five equations give
agreement of all six variables. Ordinary uniqueness joins the
solutions smoothly and Lemma~\ref{recovery} recovers $c$ since
$C(0)>0$. The total length is $5/2+\ell+d(1/8)$ with
$d$ given by \eqref{cap:distance}. The endpoint expansions in
Section~\ref{cape} verify the hypotheses of
\cite[Proposition~7.1]{LiuEtAl}, so the metric extends smoothly
to the standard sphere.

On the regular integrations Proposition~\ref{prop:bounds} gives
$x>y>0$ and $c'/c=E(H-4x-3y)<0$. On the right cap
Lemma~\ref{cap:ratio} gives $x>y>0$ for $w>0$, while $H<0$.
Consequently $(b/a)'<0$, and $b(T)/a(T)=\rho(0)^{-1/2}<1/\sqrt5$.
This verifies \eqref{monotoneclass} for this particular zero.
\end{proof}

\section{Isolation and infinitesimal rigidity in the invariant class}\label{isolation}

We work with the metric selected in Lemma~\ref{selectedmetric}.
We implement the isolation criterion of
\cite[Corollary~2.16]{Siffert} for the matching map \eqref{shoot}.
Here the two shots meet at a fixed left distance, and the right
shot has a free travel time from $H=-8$. We must recover the
five matching parameters continuously from any nearby smooth
invariant Einstein metric in this gauge. The
analytic germ theorem \cite[Proposition~7.3]{LiuEtAl} describes
the endpoint data. Here we also need uniqueness for smooth
competitors and for their first variations, including those
which need not integrate to an Einstein family.

\subsection{Arclength for varying metrics}\label{regularcompetitor}
For smoothness conditions on the normal slice see
\cite[Theorems~A and B]{VZsmooth}. Here we need the dependence
of the radial gauge and the endpoint coefficients on a varying
smooth invariant metric. In the angular coordinate $\theta$ of
Section~1 the radial part is $\psi(\theta)^2\,d\theta^2$
by Section~\ref{analysis}. Consider a normal line through a singular
orbit, with a signed coordinate on the line. At the left end the
group contains the reflection $u\mapsto-u$, and at the right end
it contains $v\mapsto-v$. Hence $\psi^2$ is smooth and even in the
signed coordinate. Integrating its positive square root from the
origin gives an odd smooth function with positive derivative. Its
inverse is odd as well.

This change of coordinate works on the whole normal disc. Indeed,
an odd change of radius $r\mapsto r\,f(r^2)$, with $f(0)>0$, acts
there by $w\mapsto f(|w|^2)w$. It is smooth and equivariant. When
the lengths of the intervals differ, we can first rescale arclength
linearly to a common angular interval.

To measure a radius, choose an angular vector of unit length for
the corresponding round metric and follow it along the ray. We may
take it to be the restriction of a vector field generated by the
group action. Its squared length is smooth and even by the same
reflections. If the factor survives, taking the positive square root
finishes the argument.

If the factor collapses, the vector field vanishes at the origin.
Its derivative along a unit normal is the infinitesimal rotation
of that normal in the slice representation. Transitivity on the
normal sphere makes the normal inner product a scalar multiple of
the standard one. With arclength as the variable and the angular
vector normalized as above, the squared length is therefore
$r^2+O(r^4)$. Divide by $r^2$, take the positive square root of
the resulting even function, and multiply by $r$. This gives the
odd extension with derivative one. All these operations depend
continuously on the metric in the smooth topology. In particular,
division by $r^2$ on smooth functions vanishing to second order
is continuous by Taylor's formula with integral remainder.

\subsection{Identification of the left shot}\label{flatunique}
For analytic solutions the left data determine the germ by
\cite[Proposition~7.3]{LiuEtAl}. To justify the identification
in the smooth category, take two smooth solutions with the same
$m,k$.
By Section~\ref{regularcompetitor} the scaled variables are smooth
and even. This includes the logarithmic derivatives multiplied by
$t$. For instance, if $a=tA_*(t^2)$ with $A_*(0)=1$, then
\[
 t\,\frac{a'}a=1+2t^2\frac{A_*'(t^2)}{A_*(t^2)}.
\]
Taylor comparison in \eqref{eq:left} gives the same constant
coefficient $v_1$ for $R$ and determines successive coefficients
by $jI-K$, invertible for $j\ge1$. Thus the difference of two
solutions for $v$ is flat at zero. Denote the solutions by
$v^{(1)},v^{(2)}$ and set $e=v^{(1)}-v^{(2)}$ locally.

Subtracting the equations gives
\[
 te'=A(t)e,\qquad
 A(t)=\int_0^1 DF_\eps\big(v^{(2)}(t)+u e(t)\big)\,du .
\]
The matrix $A(t)$ is bounded near zero, say by $C_0$. Fix a
sufficiently small $t>0$. For $0<s<t$, Gronwall's inequality gives
\[
 \nn{e(t)}\leq \left(\frac{t}{s}\right)^{C_0}\nn{e(s)}.
\]
Flatness gives $\nn{e(s)}=O(s^N)$
for every integer $N$. Choose $N>C_0$. The right side is now
$O(s^{N-C_0})$ for fixed $t$. Letting $s$ decrease to zero gives
$e(t)=0$, and ordinary uniqueness continues the equality.

\subsection{Right coordinates and local isolation}

We use the same coordinates for the nonlinear and linearized
problems. Fix $q\ge2$, $\eps=1/q$ and $\lambda=1$. The left
parameters $m,k$ are Taylor coefficients at a singular orbit.
The right parameters $A,B_0$ are measured at a regular orbit.
We first explain why the latter are local coordinates on the
space of smooth caps.

\begin{lemma}\label{lem:rightcoordinate}
Fix a real positive cap at an interior point of the parameter
domain of Lemma~\ref{lem:cap-eight}. Let $\alpha_+(r),\beta_+(r)$
denote its first two slow variables. The map
\[
 \Gamma\colon(A,B_0)\longmapsto
       \big(\alpha_+(0),\beta_+(0)\big)
\]
is a local analytic diffeomorphism. Here $r=0$ denotes the right
pole and $r=1$ the level $H=-8$, where
\[
 \big(\alpha_+(1),\beta_+(1)\big)=(\eps+W)(A,B_0),
 \qquad W=1/64.
\]
The two pole values determine the smooth cap uniquely up to the
choice of radial coordinate. Their first variations likewise
determine a smooth solution of the linearized cap equations in
the fixed $r$ coordinate.
\end{lemma}

\begin{proof}
Use $X=(\alpha,\beta,\gamma)$ and $z=(u,v)$ locally as in
\eqref{eq:cap-eight}, with $w=Wr=H^{-2}$ and
$(u,v)=(-Hx,-Hy)$. For inward distance $d$ from the right end,
smooth closing gives
\[
 H=-q/d+O(d),\qquad x,y=O(d),\qquad
 \zeta=-1/H=d/q+O(d^3).
\]
The functions $x,y$ and $\zeta$ extend oddly, and $X,z$ are
smooth even functions of $\zeta$. Hence they are smooth in
$r=\zeta^2/W$ up to $r=0$. This also holds for smooth families
by the inverse function theorem with parameters.

Since $\gamma=\alpha^2/\beta$ and $\beta>0$ at the reference
pole, the two pole values determine $X(0)$. The fast equation at
zero gives $(1+\eps)z(0)=f(X(0))$. Write the cap system as
$rY'=\mathcal P(r,Y)$ with $Y=(X,z)$, dividing the equations by
$B_z$ and $2B_z$, respectively, and multiplying the slow equation
by $r$. The right side is analytic near the initial values because
$B_z(0)=\eps>0$. Its derivative in $Y$ there is
\[
 J_+=
 \begin{pmatrix}
 0_{3\times 3} & 0\\
 Df/(2\eps) & -\dfrac{1+\eps}{2\eps} I_2
 \end{pmatrix}.
\]
Here $B_z(0)$ is independent of $z$. For two solutions with the
same pole values their difference $D$ solves $rD'=M(r)D$ with
$M(0)=J_+$ by averaging the derivative on the segment between
them. The same equation, with the derivative along the reference
solution, holds for a variation with zero pole data.

In either case $D(0)=0$, and $jI-J_+$ is invertible for each
integer $j\ge1$. Induction on the Taylor coefficients shows
that $D$ is flat. If $\|M\|\le C$ on a small interval, then
\[
 \|D(r)\|\le (r/s)^C\|D(s)\|,\qquad 0<s<r .
\]
Letting $s\downarrow0$ gives $D=0$. Ordinary uniqueness continues
this conclusion over the common regular interval.

Lemma~\ref{lem:cap-eight} supplies holomorphic dependence of
the cap on $(A,B_0)$. If a parameter variation belongs to
$\ker D\Gamma$, the linear uniqueness just proved makes the
entire variation zero. At $r=1$ this gives
$(\eps+W)(\delta A,\delta B_0)=0$. Thus $D\Gamma$ is invertible.
The inverse function theorem now applies, also over the reals
because the cap family respects conjugation. In particular any
nearby smooth Einstein cap agrees with the shot obtained by
applying $\Gamma^{-1}$ to its pole values. No assumption about
its distance from the polynomial trial is needed for this last
identification.
\end{proof}

\begin{proof}[Local isolation in Theorem~\ref{main}]
Fix $q$ and take a sufficiently close invariant solution with
the same normalization. Section~\ref{regularcompetitor} allows us
to read $m,k$ continuously from the left cubic coefficients,
and Section~\ref{flatunique} identifies the left shot. The two
right pole values vary continuously, so
Lemma~\ref{lem:rightcoordinate} determines the nearby right shot.
Since $\dot H\le-1$, the time $t_*$ with $H(t_*)=-8$ varies
continuously and satisfies $t_*>5/2$. Hence the fifth parameter
$\ell=t_*-5/2$ also varies continuously. The five parameters give
a zero of \eqref{shoot} inside the same open polydisc for every
sufficiently close metric. Corollary~\ref{transverse} identifies
the two parameter vectors. The solutions in arclength coordinates
and their total lengths agree, including the contribution
\eqref{cap:distance}. The radial changes in
Section~\ref{regularcompetitor} give the required equivariant
diffeomorphism.
\end{proof}

\subsection{Infinitesimal rigidity}\label{infinitesimal}
\begin{proposition}\label{infrigid}
Let $g$ be a smooth $G_q$-invariant metric with $\Ric_g=g$
obtained at an interior zero of the five matching equations
where the derivative in $(m,k,A,B_0,\ell)$ is invertible.
If a smooth $G_q$-invariant symmetric two-tensor $h$ satisfies
$D\Ric_g[h]=h$, then $h=\mathcal L_Vg$ for a smooth
$G_q$-invariant vector field $V$. In particular $h=0$ if
$\operatorname{div}_g h=0$.
\end{proposition}

\begin{proof}
Take $g_\eta=g+\eta h$ and write $\delta$ for differentiation
at $\eta=0$. The hypothesis gives
\[
 \Ric_{g_\eta}-g_\eta=O(\eta^2)
\]
in the smooth topology. We shall use only the vanishing of the
error and its first derivative. In particular we do not assume
that $h$ integrates to a family of Einstein metrics.

\stephead{Moving coordinates}
Let $t$ be arclength from the left for each $g_\eta$, $T_\eta$
the total length and $d=T_\eta-t$ inward distance from the right.
The arclength charts and the even or odd extensions of the radii
are smooth in $\eta$ and the signed inward distance. For example,
if $F_\eta$ is the squared length of a collapsing unit angular
field, then
\[
 \frac{F_\eta(d)}{d^2}=\int_0^1(1-s)F_\eta''(sd)\,ds
\]
extends smoothly with value one at the pole. Taking its positive
square root proves the corresponding assertion for the radius
divided by $d$. The same argument works on the left. Pullback
by a moving coordinate chart preserves the vanishing of the
Einstein error to first order at every regular point. Thus the
first variations in these charts satisfy the differentiated
equations there, and the scaled identities extend to the poles
by smoothness.

\stephead{The left solution}
Use the six scaled variables
\[
 v=(t^2\alpha,t^2\beta,t^2\gamma,tx,ty,tH),
 \qquad v_0=(1,1,1,1,1,7).
\]
Denote by $F_\eps$ the autonomous part of their equation, so that
for the reference shot and for variations at fixed $t$,
\begin{equation}\label{infvariation}
 t v'=F_\eps(v)-t^2(0,0,0,1,1,1),\qquad
 t(\delta v)'=DF_\eps(v)\,\delta v .
\end{equation}
Read $m_\eta,k_\eta$ from the cubic terms of the two radii of
$g_\eta$ as in the left shooting construction. If the coefficients
of $t$ in $x,y$ are $X_0,Y_0$, then
$X_0=m+6k/7$ and $Y_0=m-8k/7$. The coefficient of $t$ in $H$
is $-1-14m$ by the radial equation, which holds to first order
for the perturbed family. Consequently the variation of the
quadratic coefficient of $v$ is
\[
 (-\delta X_0,-\delta Y_0,\delta Y_0-2\delta X_0,
                     \delta X_0,\delta Y_0,-14\delta m).
\]
This is exactly the variation for the family of exact left
shots with data $m_\eta,k_\eta$.

The difference of the variations therefore vanishes through
degree two. Directly from the six equations,
\[
 \det(\xi I-DF_\eps(v_0))
   =\xi(\xi-2)^2(\xi+1)(\xi+6)(\xi+8).
\]
The term with coefficient $\eps$ in the last equation contributes
no linear part at $v_0$ since $7-4-3=0$.
For $j\ge3$ the matrix $jI-DF_\eps(v_0)$ is invertible. Taylor
comparison followed by the flatness estimate in
Lemma~\ref{lem:rightcoordinate} identifies the two variations
near zero. They agree up to $t=5/2$ by uniqueness on regular
intervals. This also identifies the variation of $c$, since
\eqref{scalarconstraint} determines $c$ from the six variables
to first order and $q(q-1)>0$.

\stephead{The right solution}
Read the pole values of the perturbed family and set
\[
 (A_\eta,B_{0,\eta})
   =\Gamma^{-1}\big(a_\eta(T_\eta)^{-2},b_\eta(T_\eta)^{-2}\big).
\]
Here the radii are expressed in left arclength. Along the reference
cap $\dot H\le-1$ by \eqref{ein}. The section $H=-8$ persists
smoothly at a time $t_{*,\eta}$ near $t_{*,0}$. On the cap the
coordinate $\zeta=-1/H$ remains valid for small $\eta$ by the
odd expansion at the pole and strict monotonicity on compact
regular intervals. In this chart the first variations of the
perturbed family solve the linearization of
\eqref{eq:cap-eight}. By construction their pole data agree with
those of the exact shot with parameters $(A_\eta,B_{0,\eta})$.
Lemma~\ref{lem:rightcoordinate} proves equality of the variations
at fixed $r$ all the way to $r=1$. In particular one could have
read the same first variations of $A,B_0$ directly at $H=-8$.

There is also a length to recover. The equation for $H$ gives
$\dot H=-B_z/w$ on the reference cap, hence
\[
 d_*=T-t_*=\int_0^{1/8}\frac{d\zeta}{B_z(\zeta^2/W)} .
\]
This identity holds to first order for the perturbed family.
Indeed $\partial_\zeta d=1/B_z$ holds to first order at each positive
$\zeta$ by the radial equation. Both sides and their first
variations extend smoothly to zero with $B_z(0)=\eps$.
Thus the variation of $d_*$ agrees with the one obtained by
differentiating the exact cap length. This argument only requires
$\eps>0$ for the fixed dimension.

\stephead{The moving matching time}
Set $\ell_\eta=t_{*,\eta}-5/2$ and
$p_\eta=(m_\eta,k_\eta,A_\eta,B_{0,\eta},\ell_\eta)$.
Starting at $H=-8$ with the cap values
$(\alpha,\beta,\gamma,u/8,v/8,-8)$, integrate the regular
system backwards for time $\ell_\eta$, keeping $x,y,H$ measured
in the forward direction. At any fixed backward time the first
variation of the exact solution agrees with the corresponding
variation for $g_\eta$ by ordinary linear uniqueness. Evaluation
at the moving time $\ell_\eta$ preserves this equality, since the
derivative multiplying $\delta\ell$ is evaluated on the same
reference solution.

Both descriptions of $g_\eta$ refer to the same orbit at
$t=5/2$. Their difference vanishes identically there. Replacing
them by the exact shots leaves the derivative of that difference
unchanged. Applying the projection
\[
 (\alpha,\beta,\gamma,x,y,H)\longmapsto(\alpha,\beta,x,y,H)
\]
therefore gives $D\Phi(p_0)\,\delta p=0$ for the five-component
matching map $\Phi$. Transversality implies $\delta p=0$.
In particular $\delta t_*=0$ and $\delta d_*=0$, the latter
because the exact cap length depends only on $A,B_0$ for fixed
$q$. Hence $\delta T=0$. The first variations of the radii
at fixed left arclength vanish on the whole regular interval by
the left comparison and ordinary uniqueness.

\stephead{Returning to the sphere}
Let $\psi_\eta$ carry a point at reference arclength $t$ to the
point of the same ray at $g_\eta$-arclength $tT_\eta/T_0$. This
rescales right inward distance by the same factor. The odd radial
changes give a smooth family of equivariant diffeomorphisms across
both singular orbits with $\psi_0$ the identity. Since $\delta T=0$,
the radial and angular parts of $\psi_\eta^*g_\eta$ have zero
variation everywhere. Thus $h=\mathcal L_Vg$ with $V=-\delta\psi$.
Finally integration by parts gives
\[
 \int |h|_g^2\,dV_g
 =\int\langle h,\mathcal L_Vg\rangle_g\,dV_g
 =-2\int(\operatorname{div}_g h)(V)\,dV_g .
\]
This proves the assertion for divergence-free tensors.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
Lemma~\ref{selectedmetric} gives membership in $\mathcal M_q$
and Corollary~\ref{transverse} supplies the invertibility required
in Proposition~\ref{infrigid}. By Section~\ref{polar} the limiting
curvatures are $-3X_0$ and $-3Y_0$, so the two strict inequalities
follow from Proposition~\ref{prop:bounds}. The representation calculation in
Section~\ref{analysis} identifies the invariant tensors for the
two groups. The equivariant changes of coordinates and invariant
vector fields constructed for $G_q$ work for its identity
component as well.
\end{proof}

\section{Symmetry restrictions on arbitrary infinitesimal deformations}
\label{sect:broken}

We now allow arbitrary smooth variations on the whole sphere.
The results of this section use only the geometry of the metric
and hold for every member of $\mathcal M_q$, except where we
explicitly invoke Theorem~\ref{main}.

\subsection{Gauge and two useful variation identities}
Set $n=q+8$. Take $\delta=-\operatorname{div}$ on symmetric
tensors, and $(\delta^*\omega)_{ij}=(\nabla_i\omega_j+
\nabla_j\omega_i)/2$. Use the curvature action for which
$\mathring R g=\Ric$ and
$\langle\mathring R h,h\rangle=\sum_{i,j}K_{ij}h_{ii}h_{jj}$
in a frame diagonalizing $h$, with $K_{ii}=0$.
At $\Ric=g$ the standard linearization is
\begin{equation}\label{eq:fullE}
 \mathcal E h:=2(D\Ric_g[h]-h)
  =\nabla^*\nabla h-2\mathring R h
  -2\delta^*(\delta h+\tfrac12 d\operatorname{tr}h).
\end{equation}
See \cite{Besse,Koiso}. We denote by $\mathcal K_g$ the kernel of
$\nabla^*\nabla-2\mathring R$ on trace-free, divergence-free
symmetric tensors (TT tensors). All traces and norms use $g$
unless specified.

Every solution of $\mathcal E h=0$ has a unique TT representative
modulo Lie derivatives. Indeed, solve $2\delta\delta^*\omega=\delta h$
orthogonally to the Killing forms. This elliptic equation is solvable
by orthogonality, and subtracting $2\delta^*\omega$ preserves the
linearized equation. For the resulting divergence-free tensor the
scalar curvature variation gives
$(\nabla^*\nabla-1)\operatorname{tr}h=0$, since the scalar
curvature is stationary. The first positive function eigenvalue
is at least $n/(n-1)$ by the integrated Bochner formula. Uniqueness
follows by taking the inner product of a divergence-free tensor
with a Lie derivative. This construction commutes with isometries.
In particular $\mathcal K_g^{G_q}=0$ for the metric of
Theorem~\ref{main}.

We give two calculations for an Einstein metric $g=g_D+G_x$
with $\Ric_g=g$ on a product over $D$, where $G_x$ is a metric on the compact
fibre $F$. All tests in these calculations have compact support
over the interior. For a vertical field $Y$ independent of $x$ and
divergence-free for every $G_x$, let $k(A)$ have mixed entries
$k(A)_{ai}=A_a(G_x)_{ij}Y^j$ and zero diagonal blocks. Here $A$
is a one-form on $D$. Then
\begin{equation}\label{eq:twist}
 \tfrac12\int\langle\mathcal E k(A),k(A)\rangle
 =\int\left(|Y|^2 |dA|^2+
       \tfrac12|\mathcal L_YG_x|^2 |A|^2\right).
\end{equation}
The volume form on both sides is that of the total metric and
two-forms have the exterior power norm.

To see this, keep the fibre and base metrics and lift a base
vector $Z$ horizontally as $Z-\epsilon A(Z)Y$. The variation is
$k(A)$ and the volume element is unchanged. In the scalar
curvature formula for a Riemannian submersion
\cite[Chapter~9]{Besse}, the integrated terms depending on the
horizontal distribution are the negative squared norms of the
integrability tensor and fibre second fundamental form, together
with the squared mean curvature. The divergence term has zero
variation after integration. In a base orthonormal frame the
integrability tensor is $-\epsilon(dA)_{ab}Y/2$. The second
fundamental form in direction $a$ is
$-(\partial_aG_x-\epsilon A_a\mathcal L_YG_x)/2$ by the Koszul
formula. Its trace is unchanged by the divergence assumption.
Thus the coefficient of $\epsilon^2$ in the integral of
$\operatorname{Scal}-(n-2)$ is
$-\int(|Y|^2|dA|^2/2+|\mathcal L_YG_x|^2|A|^2/4)$.
The first variation at the Einstein metric vanishes, and since
$k(A)$ is trace-free this coefficient also equals
$-\int\langle\mathcal E k(A),k(A)\rangle/4$. This proves
\eqref{eq:twist}, including its polarized form. For several
fibrewise Killing fields the polarized formula uses their
pointwise inner products. The bracket term in the horizontal
curvature is then of order $\epsilon^2$ and does not enter the
second variation.

The second calculation concerns the vertical block of the
Ricci endomorphism of $g_D+G_x$. With
$L_a=G_x^{-1}\partial_aG_x/2$, it is
\begin{equation}\label{eq:verticalRic}
 \operatorname{Ric}^{\#}_{FF}
   =\operatorname{Ric}^{\#}(G_x)-
       D^aL_a-(\operatorname{tr}L^a)L_a .
\end{equation}
Here $D$ differentiates the base index and uses the fixed product
identification on fibre indices. Indeed the mixed Christoffel
symbols are $\Gamma^i_{aj}=(L_a)^i{}_j$ and
$\Gamma^a_{ij}=-(G_xL^a)_{ij}$. In the covariant Ricci tensor
the two mixed quadratic terms give $2G_x L^aL_a$, cancelling
the derivative of $G_x$ in $-D^a(G_xL_a)$.

\subsection{Breaking the right quaternionic symmetry}
\label{sect:triax}
\begin{proposition}\label{prop:enhance}
For $g\in\mathcal M_q$, every $\Sp(2)$-invariant element of
$\mathcal K_g$ is invariant under the right $\Sp(1)$ as well.
There is no assumption on its dependence on $\sph^q$.
Consequently the metric in Theorem~\ref{main} has no essential
infinitesimal Einstein deformation invariant under
$\Sp(2)\times\SO(q+1)$.
\end{proposition}
\begin{proof}
Use $\sph^7$ as the fibre. The base is the open $(q+1)$-ball
with metric $g_D=dt^2+c^2g_q$, including the centre at $t=T$.
Let $Y_i(u)=u e_i$ for an orthonormal imaginary quaternion basis
$e_1,e_2,e_3$, and let $\eta_i$ be the round dual forms on $\sph^7$.
The vertical orbit metric is
$G_x=a^2g_H+b^2\sum\eta_i^2$ and its volume density relative to
the round sphere is $J=a^4b^3$.

The left isotropy $\Sp(1)$ acts irreducibly on the horizontal
four-plane and trivially on the three remaining directions.
Thus, besides the right-invariant part, there are only two types
of $\Sp(2)$-invariant symmetric tensors. They have the forms
\[
 h_U=b^2\sum U_{ij}\eta_i\otimes\eta_j,\quad
     U=U^{\mathsf T},\quad\operatorname{tr}U=0,\qquad
 h_A=\sum_i k_i(A_i),
\]
where $k_i$ is defined using $Y_i$. The coefficients are functions
or one-forms on $D$. The two types transform under the right
action as trace-free symmetric matrices and vectors in three
dimensions, respectively. These and the trivial type are inequivalent.
The projections onto the three types are smooth globally, being
compact group projections, and each preserves $\mathcal K_g$.

For $h_U$ vary the vertical three by three matrix as
$b^2(I+\epsilon U)$. In \eqref{eq:verticalRic} the background
$L_a$ on this block is scalar, $\delta L_a=\partial_a U/2$ and
$\delta\operatorname{tr}L_a=0$. To differentiate the intrinsic
Ricci endomorphism diagonalize $U$ at the point. For diagonal
coefficients $s_i$ the $i$th vertical eigenvalue is
\[
 \frac{2(s_i^2-s_j^2-s_k^2)}{s_i s_j s_k}+\frac4{s_i}
       +\frac{4s_i}{a^4},\qquad \{i,j,k\}=\{1,2,3\},
\]
by \cite[(1.6)]{Sbiti}. Its linearization at $s_i=b^2$ in the
trace-free direction is $(4/b^2+4b^2/a^4)U_{ii}$. Equivariance
gives the matrix formula without differentiating an eigenbasis.
The Einstein equation in endomorphism form now yields
\[
 -J^{-1}\operatorname{div}_D(J\,dU)
       +8(b^{-2}+b^2a^{-4})U=0.
\]
At $t=0$, smoothness gives $|U|=O(1)$ and
$|\partial_tU|=O(t^{-1})$, by evaluating on fields of length $b$
and differentiating. The boundary term at $t=\epsilon$ is
$O(\epsilon^6)$ since $J=O(t^7)$. Testing against $U$ proves
$U=0$.

For $h_A$, the fields $Y_i$ are Killing for every $G_x$ and
$\langle Y_i,Y_j\rangle=b^2\delta_{ij}$. By polarization of
\eqref{eq:twist} the equations are
$\delta_D(Jb^2 dA_i)=0$. Smoothness gives
$A_i=O(t^{-1})$, $dA_i=O(t^{-2})$ at the missing boundary.
For instance $b^2 A_i$ is a mixed component with one test field
vanishing linearly in $t$ and with bounded first derivatives.
Testing on $t\ge\epsilon$ against $A_i$ gives a boundary term
$O(\epsilon^6)$ and hence $dA_i=0$. The ball is simply connected,
so $A_i=dv_i$ with $v_i=O(1+|\log t|)$ by integration on rays.
We have $h_A=\mathcal L_{\sum v_iY_i}g$. Integrating its inner
product with $h_A$ and using $\delta h_A=0$ gives zero in the
limit, since the boundary measure is $O(t^7)$ and the vector
field is $O(t(1+|\log t|))$. Thus $h_A=0$.

This proves the first assertion. With the additional $\SO(q+1)$
symmetry, the tensor is invariant under the identity component
of $G_q$, and Theorem~\ref{main} applies.
\end{proof}

\subsection{Breaking the round factor symmetry}\label{sect:round}
Reverse the roles of the factors. The base is now the open
eight-ball $B$ with metric
$g_B=dt^2+a^2g_H+b^2g_V$, including $t=0$, and the fibre is
$(\sph^q,\gamma)$ with $\gamma=g_q$ and warping function $c$.
A scalar mode of degree $j$ means a sum of tensors of the form
\begin{equation}\label{eq:scalarform}
 h_{ab}=M_{ab}Y,\qquad h_{ai}=W_a\,\partial_iY,\qquad
 h_{ik}=c^2\big(\psi Y\gamma_{ik}+2T(D_\gamma^2Y)^\circ_{ik}\big),
\end{equation}
where $-\Delta_\gamma Y=j(j+q-1)Y$ and the coefficients live
on $B$. Here $a,b$ as indices denote base directions and $i,k$
fibre directions. The superscript $\circ$ removes the trace.
In degree zero the gradient term vanishes, and in degrees zero
and one the trace-free Hessian vanishes.

\begin{proposition}\label{prop:round}
For every $g\in\mathcal M_q$ the restriction of any element
of $\mathcal K_g$ to $B\times\sph^q$ consists only of scalar modes.
In particular the coefficient tensors in \eqref{eq:scalarform}
may depend on all eight base coordinates.
\end{proposition}
\begin{proof}
We give the energy argument, including the collapsing end.
For the local warped-product equations and harmonic splitting
compare \cite[\S\S2--5, (4.2), (5.2), (5.5)]{IK}.
Here the base is Riemannian. On the unit sphere, split one-forms
into gradients and coclosed forms. A trace-free symmetric tensor
splits orthogonally into TT tensors, symmetrized derivatives of
coclosed forms, and trace-free Hessians. Indeed the adjoint of
the trace-free symmetrized derivative is divergence up to sign,
its symbol is injective, and the two pieces of its image are
orthogonal by the constant Ricci curvature. Use orthonormal
rough Laplacian eigenbases in the coclosed and TT spaces.
On a round sphere these spaces are preserved by the rough
Laplacian by commutation of covariant derivatives.

For a unit fibre TT eigentensor $Z$ of rough eigenvalue $\nu$,
write its projection as $c^2 fZ$. The TT equation gives
\begin{equation}\label{eq:roundtt}
 \delta_B(c^q df)+(\nu+2)c^{q-2}f=0.
\end{equation}
For clarity, when testing with $k=c^2pZ$ the total trace and
divergence vanish. Writing $U=d\log c$, fibre integration with
unit sphere measure gives
\[
 \int_{\sph^q}|\nabla k|^2\,dV_\gamma
   =|dp|^2+(\nu/c^2+2|U|^2)p^2,\qquad
 \mathring R k=-K_q k.
\]
The extra two terms in the norm come from the mixed slots of
$\nabla k$. They cancel the gradient term in $2K_q$.
Equivalently $\mathcal E k$ has only the $Z$ component, since
the contractions in the other slots are the trace and divergence
of $Z$. This proves \eqref{eq:roundtt} by polarization.
At $t=T$, $c$ is comparable to $T-t$. Smoothness gives
$f=O(1)$ and $df=O(c^{-1})$. Testing on $\{c\ge\epsilon\}$
against $f$ gives boundary flux $O(\epsilon^{q-1})$. Thus $f=0$.

For a unit coclosed eigenform with dual field $Y$ and rough
eigenvalue $\mu$, set
\[
 m_Y=\mu-(q-1)=\tfrac12\|\mathcal L_Y\gamma\|_{L^2(\gamma)}^2
\]
by integration by parts. Its sector has mixed entries
$c^2 A_aY_i$ and fibre block $c^2 u\mathcal L_Y\gamma$,
where $Y_i$ uses $\gamma$. Omit the second term if $m_Y=0$.
When $m_Y>0$, subtract $\mathcal L_{uY}g$ in the interior to
obtain $k(B_1)$ with $B_1=A-du$. For $m_Y=0$ set $B_1=A$.
In both cases \eqref{eq:twist} gives
\begin{equation}\label{eq:roundvector}
 \delta_B(c^{q+2}dB_1)+m_Y c^q B_1=0.
\end{equation}

We spell out why these tests apply to an arbitrary TT solution.
In coordinates the mixed connection symbols are
$\Gamma^i_{aj}=U_a\delta^i_j$ and
$\Gamma^a_{ij}=-c^2 U^a\gamma_{ij}$. Hence for a compactly
supported mixed test $k(D)$, \eqref{eq:fullE} has base block
zero, mixed block proportional in the fibre to $Y_i$, and
vertical block proportional to $\mathcal L_Y\gamma$. Indeed the
possible fibre contractions are $\operatorname{div}_\gamma Y$,
$Y$, its rough Laplacian, and its symmetrized derivative.
The test therefore pairs only with the indicated sector.
Also $\mathcal E k(D)$ is divergence-free, by the linearized
contracted Bianchi identity since its trace is zero.
The pairing with $\mathcal L_{uY}g$ vanishes, and
$\int\langle h,\mathcal E k(D)\rangle=0$ follows from
\eqref{eq:fullE} and $\delta h=0$. Polarizing \eqref{eq:twist}
now gives \eqref{eq:roundvector}.

We have $A=O(c^{-1})$, $dA=O(c^{-2})$, $u=O(1)$ and
$du=O(c^{-1})$. These bounds follow by pulling back a smooth
tensor in polar coordinates, where each angular argument supplies
one factor of $T-t$ and a normal derivative can lose one factor.
Since $dB_1=dA$, testing \eqref{eq:roundvector} against $B_1$
has boundary flux $O(\epsilon^{q-1})$. The two nonnegative terms
in the energy imply $B_1=0$ when $m_Y>0$, and $dA=0$ otherwise.
In the latter case take $A=du$ on the ball with
$u=O(1+|\log c|)$ by radial integration.
In either case the projection is $\mathcal L_{uY}g$.
On $\{c\ge\epsilon\}$ its squared norm integrates to its pairing
with $h$ by fibre orthogonality. Integrating by parts against
$\delta h=0$ leaves a boundary term
$O(\epsilon^{q+1}(1+|\log\epsilon|))$. Thus the projection
vanishes. No extension of the gauge field through the singular
orbit has been assumed.
\end{proof}

\subsection{A further test in the scalar sector}\label{sect:scalar}
There is a useful restriction even in the exceptional degree one.
Consider a TT solution supported in a single positive degree.
One can separate the individual real harmonics in
\eqref{eq:scalarform} by averaging with matrix coefficients
of $\OO(q+1)$, since the
space of degree $j$ harmonics is irreducible for $\OO(q+1)$.
For one such harmonic, subtract the Lie derivative by
\[
 X=Y(W-c^2dT)^{\sharp_B}+T\operatorname{grad}_\gamma Y.
\]
For $j=1$ take $T=0$. This removes the mixed and vertical
trace-free entries, leaving
$Y(k+\phi c^2\gamma)$, where $k$ is a base tensor.
The original coefficients satisfy $W=O(c)$ and $T=O(1)$
with $dT=O(c^{-1})$, so $|X|=O(c)$ at the boundary.

\begin{proposition}\label{prop:conformal}
If the trace-free part of $k$ on the base vanishes, then the
original TT mode is zero.
\end{proposition}
\begin{proof}
Write $k=\xi g_B$ and $U=d\log c$. The mixed and base trace-free
equations respectively are
\begin{align}
 7d\xi+(q-1)d\phi &=(q+6)\xi U,\label{eq:mixscalar}\\
 \left[-D^2(6\xi+q\phi)+q U\odot d(\xi-\phi)\right]^\circ&=0 .
 \label{eq:bbscalar}
\end{align}
Here $\odot$ denotes the sum of the two tensor products and
$D$ is the base connection. To verify them, differentiate
\[
 e^{\epsilon\xi Y}
       \big(g_B+c^2e^{\epsilon(\phi-\xi)Y}\gamma\big).
\]
For the inner metric $g_B+e^{2v}\gamma$ the mixed Ricci component
is $-(q-1)\partial_a\partial_i v$ and the base component is
$\Ric_B-q(D^2_Bv+d_Bv\otimes d_Bv)$, by the block Christoffel
symbols. Adding the first-order conformal term
$-(q+6)\operatorname{Hess}_g(\xi Y)/2$ modulo pure trace gives
\eqref{eq:mixscalar}--\eqref{eq:bbscalar}.

Taking an exterior derivative in \eqref{eq:mixscalar} gives
$d\xi\wedge U=0$. Since $c'<0$, both functions depend only on $t$.
Comparing the horizontal and vertical Hopf entries of
\eqref{eq:bbscalar} gives
$(a'/a-b'/b)(6\xi+q\phi)'=0$.
The first factor is positive by \eqref{monotoneclass}. Now the
radial entry compared with a tangential entry gives
$(c'/c)(\xi-\phi)'=0$. Thus $\xi,\phi$ are constant, and
\eqref{eq:mixscalar} forces $\xi=0$.
Only a change of the fibre metric by $\phi Y\gamma$ remains.
The fibre equation requires
$D\Ric_\gamma[\phi Y\gamma]=(q-1)\phi Y\gamma$.
Taking the trace gives $(j(j+q-1)-q)\phi=0$.
In degree one $\operatorname{Hess}_\gamma Y=-Y\gamma$, so the
remaining term is the Lie derivative by
$-\phi\operatorname{grad}_\gamma Y/2$. Its norm as a vector field
is $O(c)$. Integration by parts as in Proposition~\ref{prop:round}
annihilates the original TT mode in every case.
\end{proof}

\section{Uniform bounds on the possible angular frequencies}
\label{sect:freq}
In this section $g$ is a metric certified by Section~\ref{large}.
The aim is to bound the angular frequencies of \emph{every}
element of $\mathcal K_g$. The estimates below are deliberately
one-sided. Their constants are independent of $q$.

\subsection{Mixed curvature and the eight-dimensional base}
Let $\lambda=q+7$ as in Section~\ref{comparison}. On $B$ put
$\mathcal W=-\operatorname{Hess}_B c/c$. We first show
\begin{equation}\label{eq:Wnorm}
 |\mathcal W|<9/\lambda,\qquad
 |dc|\le1,\qquad c^2\le\lambda .
\end{equation}
Use the scaled variables $x,v,z,e$ of Section~\ref{comparison}
temporarily and set $m_*=xv$. Multiplication and addition of
the two equations \cite[(8.3)]{LiuEtAl} give
\[
 m_*'=\big((q-1)x+8v\big)(1-m_*)
 -(q-1)(v+qx/7)e-12xz^2/49.
\]
By \cite[(8.5)]{LiuEtAl}, $m_*(0)=1-(q-1)e(0)/8$.
The lower bound $e\ge0$ recalled in Section~\ref{comparison}
shows $0<m_*\le1$ in the interior by an integrating factor
starting at positive time and passage to the limit at zero.
The two tangential eigenvalues of $\lambda\mathcal W$ are
$x(v+3z/7)$ and $x(v-4z/7)$, positive and bounded above by
$7/4$ and $1$, with multiplicities four and three.
The radial eigenvalue of $\mathcal W$ is
$1-(q-1)K_q-7m_*/\lambda$. By
$1/\lambda\le K_q<1/(q+4)$ its magnitude is at most $8/\lambda$.
Since $64+4(7/4)^2+3<81$, this proves the first bound.
The other two follow from $K_q=(1-c'^2)/c^2\ge1/\lambda$
in the original scale.

We return to $t$ and the notation of Section~\ref{cape}.
In particular $x=a'/a$ and $y=b'/b$.
Let $\kappa_B$ be the largest absolute sectional curvature of
$g_B$ at the point in question.

\begin{lemma}\label{lem:boundsB}
Along the selected solution,
\begin{equation}\label{eq:globalgeom}
 \frac{a^2}{b^2}<6,\qquad \frac{a^2}{q+7}\le16,\qquad
 (a')^2\le10,\qquad \kappa_B\le90,\qquad a^2\kappa_B\le60 .
\end{equation}
\end{lemma}
\begin{proof}
First we give a sectional curvature estimate valid at every
regular level. We use $\alpha=a^{-2},\ \beta=b^{-2},\
\gamma=b^2a^{-4}$ as in Section~\ref{cape}. Define
\begin{align*}
 D_1&=\max\{|1+Hx-r_1-x^2|,\ |1+Hy-r_2-y^2|\},\\
 D_2&=3(\beta-\alpha)+
         \max\{|\alpha-x^2|,|\alpha-y^2|\}.
\end{align*}
Then
\begin{equation}\label{eq:Bsec}
 \kappa_B\le \max(D_1,D_2)+2(x-y)/a .
\end{equation}
Indeed $D_1$ bounds the radial curvatures by \eqref{ein}.
For the intrinsic slice $a^2(g_H+\rho g_V)$, $\rho=b^2/a^2\le1$,
the extremal curvature formulas in \cite[\S2, p.~6]{VZpinch}
give $|K_{\rm slice}-\alpha|\le3(\beta-\alpha)$.
To see this in the unit horizontal scale, the maximum is
$\max\{1/\rho,4-3\rho\}$. The minimum is $\rho$ for
$\rho\le4/5$, and $(16\rho^2-8\rho+4)/(11\rho+1)$ for
$\rho\ge4/5$, which is at least $2\rho-1$.
The determinant of the shape operator restricted as a quadratic
form to a tangent two-plane lies in $[y^2,x^2]$. Gauss gives
the bound $D_2$.

For the Codazzi terms, let $\Pi$ denote the vertical projection
on the slice. Its covariant derivative obeys
$\|\nabla^{\rm slice}_Z\Pi\|_{\rm op}\le b/a^2$ for unit $Z$.
Indeed the three unit vertical fields $Y_i/b$ are Killing on
the slice with duals $b\eta_i$. For a horizontal vector $Z$ their
derivatives are horizontal, given up to sign by
$(b/a^2)Ze_i$ in quaternionic notation, since
$d\eta_i(Z,W)=2\langle Ze_i,W\rangle_{\rm round}$.
These three vectors are mutually orthogonal.
Vertical derivatives preserve the splitting since the Hopf fibres
are totally geodesic, also seen from the same Killing field
formula. Differentiating $\Pi$ now gives the asserted bound on
its two adjoint off-diagonal blocks. The shape operator is
$xI+(y-x)\Pi$. Thus the Codazzi component on three unit tangent
vectors is bounded by $2(x-y)b/a^2\le2(x-y)/a$. Any two-plane
has an orthonormal basis consisting of a tangent vector and a
combination of a tangent vector and the radial normal. The mixed
coefficient in its curvature has absolute value at most one,
proving \eqref{eq:Bsec}.

\stephead{Entry data and the regular integrations}
The following are additional rational tests on exactly the
boxes of Section~\ref{large}. Put $A_-$ and $B_+$ equal to the
lower bound for $A$ and upper bound for $B_0$ obtained by
coefficient sums, including the box radii. Take $E_-$ to be the
lower end of the parameter interval, or
$2^{-110}\lfloor 2^{110}/q\rfloor$ in a single dimension.
In all 94 cases,
\begin{equation}\label{eq:geombox}
 A_->1/10,\qquad 5B_+<27A_-,\qquad (E_-+W)A_->1/144 .
\end{equation}
Consequently $a^2\le144$ through the section $H=-8$ by
monotonicity. On the cap, the variation estimate for
$\log(\beta/(5\alpha))$ in Lemma~\ref{cap:ratio} gives
$\beta/\alpha\le5(B_+/(5A_-))^2<6$. This holds before the cap
as well by monotonicity.

For reproducibility we specify all remaining interval operations
for the regular part. Use the constant vector plus or minus the
absolute sum of all other coefficients, enlarged in each component
by $10^{-10}$, for each of the 65 left trials (including the
initial series) and 64 right trials. These enclosures follow from
the tube estimates in Section~\ref{large}. For right trials use
\eqref{eq:Bsec} directly, replacing the last term by
$\alpha+(x-y)^2$. Bound $a^2$ by
$1/\max\{1/144,\inf\alpha\}$ and $(a')^2$ by this bound times
$\sup |x|^2$.

For left trials let $\tau=t^2$ range over the piece and write
$R=(A_1,A_2,A_3,X,Y,Z)$ as in \eqref{eq:left}.
The two signed radial curvatures are
\[
 1+5X+Z-12A_1+6A_3+\tau X(Z-X),\qquad
 1+5Y+Z-2A_2-4A_3+\tau Y(Z-Y).
\]
Use for $D_2$ and the mixed term the bounds
\[
 3|A_2-A_1|+\max_{p=X,Y}|A_1-2p-\tau p^2|,
 \qquad |X-Y|\,|2+\tau A_1|,
\]
respectively, since $2t/a\le1+t^2/a^2$.
Upper bounds for $a^2$ and $(a')^2$ are
\[
 \frac{1}{\max\{1/144,1/\sup\tau+\inf A_1\}},\qquad
 \frac{(\sup|1+\tau X|)^2}
 {\max\{\inf(1+\tau A_1),(\inf\tau)/144\}} .
\]
The latter denominator is tested positive. Evaluate sums by
adding endpoints and products by the four endpoint products.
The resulting bounds checked in \texttt{geometry.py} are
\begin{equation}\label{eq:geomtrial}
 \kappa_B<90,\qquad a^2\kappa_B<38,\qquad (a')^2<5
 \qquad(H\ge-8).
\end{equation}
The tests use the corresponding upper bounds separately before
multiplication, with no divisions by $t$ at the pole.

\stephead{The remaining cap}
In the variables of \eqref{eq:cap-eight}, set $h=E+w$.
Since $0<\gamma\le\alpha\le\beta$, the positive forward kernel
in Lemma~\ref{lem:cap-eight} gives $0<v<u\le1$.
Since $B_z\ge h$, integrating the $\alpha$ equation backwards
gives $\alpha\ge A h$. Thus
\[
 a^2\le10/h,\qquad (a')^2=a^2wu^2\le10,\qquad
 \alpha\le0.60(E+W)<0.31.
\]
Subtract the two fast equations from the equations for the
constant one under $2rB_z\partial_r+1+B_z$. The sources for
$1-u,1-v$ are $B_z+12\alpha-6\gamma$ and $B_z+2\beta+4\gamma$,
respectively. The kernel has mass at most one, $B_z\le1.4h$,
and $h,\alpha,\beta$ increase with $r$. Hence
\[
 0\le1-u\le1.4h+12\alpha\le26\alpha,\qquad
 0\le1-v\le1.4h+6\beta\le50\alpha.
\]
Here $Hx=-u$, $Hy=-v$, $r_1\le12\alpha$ and $r_2\le16\alpha$.
It follows that $D_1\le50\alpha$, $D_2\le25\alpha$ and
$2(x-y)/a\le2\sqrt{10}\,\alpha$. This proves the remaining
curvature bounds. Finally $a^2/(q+7)\le16$ follows from
$a^2\le144$ off the cap and $a^2\le10q$ on it.
\end{proof}

\subsection{Two energy inequalities}
For arbitrary trace-free $h$, use the splitting into the base,
round and mixed blocks, denoted by $h_B,h_F,h_m$. The trace
of $h_F$ equals $-\operatorname{tr}h_B$. The curvature contraction
on $h_B$ is bounded above by $7\kappa_B|h_B|^2$ by diagonalizing
this block and using the seven off-diagonal entries in each row.
The fibre contribution is
$K_q((\operatorname{tr}h_F)^2-|h_F|^2)$.
The coupling between diagonal blocks equals
$2(\operatorname{tr}h_F)\langle\mathcal W,h_B\rangle$.
The remaining term has absolute value at most
$\|\mathcal W\|_{\rm op}|h_m|^2$, counting both mixed slots.
By \eqref{eq:Wnorm} and $|\operatorname{tr}h_B|\le\sqrt8|h_B|$,
\[
 \langle\mathring R h,h\rangle
 \le \left(7\kappa_B+\frac{72}{q+7}\right)|h|^2.
\]
Indeed $8(q+7)/(q+4)\le12$ and $18\sqrt8+8<60$.
Lemma~\ref{lem:boundsB} therefore gives upper bounds $638$
and $1572$ for the coefficient and its product with $a^2$.

For $h\in\mathcal K_g$, integrate the Einstein operator against
$h$ and $a^2h$. The weight extends smoothly to the sphere.
With $\Delta=\operatorname{div}\operatorname{grad}$,
$\Delta(a^2)/2=aa''+Haa'+(a')^2=a^2(r_1-1)+2(a')^2\le32$.
We obtain
\begin{equation}\label{eq:weightedTT}
 \int|\nabla h|^2\le1276\int |h|^2,\qquad
 \int a^2|\nabla h|^2\le3176\int |h|^2 .
\end{equation}

\subsection{Casimir bounds}
Use the positive Casimir, the negative sum of the squares of
infinitesimal generators for an orthonormal Lie algebra basis.
For $\Sp(2)$ take $Q(X,Y)=-\operatorname{Re}\operatorname{tr}(XY)$
on skew-Hermitian quaternionic matrices, and denote its eigenvalue
on an irreducible representation $\pi$ by $\chi_\pi$.
For $\SO(q+1)$ we take the elementary rotations with angular speed
one. We allow complex tensors by extending the estimates to the
real and imaginary parts.

\begin{proposition}\label{prop:cut}
If a nonzero component of $\mathcal K_g$ has left $\Sp(2)$ type
$\pi$ and round scalar degree $j$, then
\[
 \chi_\pi<10000,\qquad j(j+q-1)<1444(q+7),\qquad j\le1443 .
\]
\end{proposition}
\begin{proof}
The projections commute with the Einstein operator, trace and
divergence. For a Killing field $K$, write
$\mathcal L_K h=\nabla_K h+(\nabla K)\cdot h$, with the second
term acting on both arguments. For the round rotation fields
$K_i$ one has
$\sum_i K_i\otimes K_i=c^2\operatorname{pr}_F$ as a cometric,
and $\sum_i|\nabla_V K_i|^2\le q|V|^2$. In fact at any point
one can choose the rotations to consist of the isotropy rotations
within the fibre tangent space and $q$ rotations whose derivatives
mix the radial direction with one fibre direction with coefficient
$c'$. Use $|c'|\le1$ from \eqref{eq:Wnorm}. The bound on the two
tensor indices is therefore $4q|h|^2$ after summation.
The maps from $Y$ to its gradient and trace-free Hessian are
equivariant, so all terms in \eqref{eq:scalarform} have
Casimir $j(j+q-1)$. By the triangle inequality in the direct
sum of the $L^2$ spaces and \eqref{eq:weightedTT},
\[
 \sqrt{j(j+q-1)}\le\sqrt{1276(q+7)}+2\sqrt q<38\sqrt{q+7}.
\]
This excludes $j\ge1444$.

For a $Q$-orthonormal basis of $\mathfrak{sp}(2)$ the ten
fundamental fields satisfy
$\sum_i K_i\otimes K_i\le a^2\operatorname{pr}_{\sph^7}$.
Indeed the evaluation map $X\mapsto Xu$ from the Lie algebra
with $Q$ to the round tangent space has norm at most one,
and the two radius factors are at most $a$.

We record the derivative estimate to keep the Casimir normalization
explicit. On a slice divided by $a^2$, put $\rho=b^2/a^2$
and let $K(u)=Xu$, $Q(X,X)=1$. Its dual form is
\[
 K^\flat_\rho=K^\flat_1-(1-\rho)\sum_i f_i\eta_i,\qquad
 f_i=\langle Xu,u e_i\rangle_{\rm round}.
\]
The operator norm of $\tfrac12 dK^\flat_1$ is at most one
in the round metric. On vertical pairs the exterior derivative
scales by $\rho$ since the vertical distribution is integrable.
On mixed pairs it scales by $\rho$ as well, because
$df_i(Z)=2\langle XZ,u e_i\rangle_{\rm round}$ for horizontal
$Z$ and $d\eta_i$ has no mixed part. On horizontal pairs
$\tfrac12\sum f_i d\eta_i$ has norm at most one by quaternionic
multiplication and $|f|\le1$. After the change of metric the
vertical, mixed and horizontal blocks of $\nabla^{\rm slice}K$
therefore have norms at most $1,\sqrt\rho,2$, respectively,
using the Killing equation. The whole tangential skew operator
has norm at most three. The additional radial skew block has
norm $|L K|\le a'$ where $L$ is the shape operator, and there
is no round-factor block. Hence
$\|\nabla K\|_{\rm op}\le3+\sqrt{10}<13/2$.
Using \eqref{eq:weightedTT} once more gives
$\sqrt{\chi_\pi}\le\sqrt{3176}+13\sqrt{10}<100$.
\end{proof}

\section{The first scalar harmonic}\label{sect:dipole}

Fix the solution of Theorem~\ref{main}. Degree one is exceptional
because its spherical Hessian has no trace-free part. We use the
resulting gauge freedom to fix the volume of the seven-sphere.

\begin{proposition}\label{prop:dipole}
For every $q\ge2$ the $\Sp(2)$-fixed part of $\mathcal K_g$ in
round degree one is zero.
\end{proposition}

\subsection{Volume gauge and the constraints}
By Proposition~\ref{prop:enhance} we may assume both quaternionic
symmetries. Put
\[
 u=\tfrac17\log(a^4b^3),\quad \xi=\log(b/a),\quad
 v=u',\quad w=\xi',\quad L=c'/c,\quad \kappa=12/7.
\]
Thus $x=v-3w/7$, $y=v+4w/7$, $H=7v+qL$ and $v>0>w$ on the
open interval. Write
\[
 r=(4r_1+3r_2)/7,\qquad f=r_2-r_1,\qquad \theta=w/v .
\]
Here $r,f$ are functions of $(u,\xi)$ with $r_u=-2r$,
$f_u=-2f$ and $r_\xi=-2\kappa f/7$ by \eqref{ri}.
The background satisfies
\begin{equation}\label{eq:dipbackground}
 v'=r-1-Hv,\qquad w'=f-Hw,\qquad
 H'=-1-7v^2-\kappa w^2-qL^2.
\end{equation}

Take one first harmonic $Y$, so $D_\gamma^2Y=-Y\gamma$ on
the unit round factor. Write the variations of $u,\xi$ as
$\widetilde uY,\widetilde\xi Y$ and the remaining entries as
$2A Y\,dt^2+W\,dt\odot dY+2C_0Yc^2\gamma$.
Subtract the Lie derivative by
\[
 pY\partial_t+\eta\operatorname{grad}_\gamma Y,\qquad
 p=\widetilde u/v,\qquad \eta'=(W-p)/c^2.
\]
The mixed entry and variation of $u$ vanish. The variations
of $\xi$, the lapse and $\log c$ have coefficients
\[
 F=\widetilde\xi-wp,\qquad N=A-p',\qquad C=C_0-Lp+\eta .
\]
Set $d=C'-LN$. With $\mathscr L$ denoting the shape operator,
the mixed and scalar constraints give
\begin{equation}\label{eq:dipcon}
 \begin{split}
 (q-1)d&=7vN-\kappa wF,\\
 N&=\frac{\kappa\{wF'-(w'-7vw/(q-1))F\}}{Jv^2+\kappa w^2},
 \qquad J=\frac{7(q+6)}{q-1}.
 \end{split}
\end{equation}
Indeed the principal curvature variations, suppressing $Y$,
are $-3F'/7-xN$, $4F'/7-yN$ and $d$. In the round directions
the variation of $\operatorname{div}\mathscr L$ is
$(d-\kappa wF)dY$. The connection term is
$4(L-x)(-3F/7)+3(L-y)4F/7$.
Subtracting the derivative of the mean curvature variation
$-7vN+qd$ gives the first constraint.
The scalar curvature of the level varies by $-2\kappa fF$.
Indeed the Laplacian terms from the two orbit radii sum to zero
by the volume gauge, and $2CY\gamma$ is an infinitesimal
diffeomorphism on the round level. Furthermore
\[
 \delta\operatorname{tr}\mathscr L^2
 =-2N(7v^2+\kappa w^2)+2\kappa wF'+2qLd
\]
in the same convention. Varying
$\operatorname{Scal}_{\rm level}-H^2+\operatorname{tr}\mathscr L^2
=n-2$ and substituting the first constraint yields the second.

For general functions $u,\xi$ on the base $D$ of
Section~\ref{sect:triax}, equation \eqref{eq:verticalRic} reads
\[
 \Delta_D u+7|du|^2=r-1,\qquad
 \Delta_D \xi+7\langle du,d\xi\rangle=f ,
\]
where the Laplacian is divergence of gradient. Vary the base by
$2NY\,dt^2+2CYc^2\gamma$. The extra term in the variation of
$\Delta_D b_0$ for a fixed radial function $b_0$ is
$[-2N(b_0''+qLb_0')+(qC'-N')b_0']Y$.
Thus
\begin{align*}
 -2N(v'+7v^2)+(qd-N'-qLN)v&=r_\xi F,\\
 F''+HF'-qF/c^2-2N(w'+7vw)+(qd-N'-qLN)w&=f_\xi F .
\end{align*}
Subtracting $\theta$ times the first equation gives
\begin{equation}\label{eq:dipF}
 F''+HF'-(q/c^2+f_\xi-\theta r_\xi)F-2v\theta' N=0 .
\end{equation}

\subsection{A first order pair and a multiplier}
Introduce
\[
 Z=\frac{F}{c\theta},\quad
 \sigma=\frac{\kappa w^2}{Jv^2+\kappa w^2},\quad
 D_0=(\log\sigma)',\quad
 \Omega=a^4b^3c^{q+2}\sigma,\quad \mathcal A=(\log\Omega)' .
\]
Write $K=K_q$ and put
\[
 P=K+c''/c=qK-1-7vL,\quad U=\frac{(q-1)P}{7v},\qquad
 \mathcal R=\frac{(q+6)(1-qK)}{7(1-\sigma)} .
\]
In particular $\mathcal R>0$ by Theorem~\ref{curv}.
The transformed equation is
\begin{equation}\label{eq:dipZ}
 Z''+\mathcal A Z'+(1-K+UD_0)Z=0 .
\end{equation}
Here are details of the cancellation. Set $R=v'/v$,
$T_0=\theta'/\theta=f/w-(r-1)/v$ and $I=F/w=cZ/v$.
Then $D_0=2(1-\sigma)T_0$ and
$N=\sigma(I'+7vI/(q-1))$. Differentiating $w'=f-Hw$ and
using \eqref{eq:dipF} gives
\[
 I''+(H+2R+D_0)I'
 +\left(-H'-q/c^2-2vf/w+\theta r_\xi
                  -14v\sigma T_0/(q-1)\right)I=0.
\]
Use $R'=-2r+\theta r_\xi-H'-HR-R^2$ and
$L'+HL=(q-1)/c^2-1$. After the change $I=cZ/v$ the potential
is $1-K+D_0(L-R-v-\kappa w^2/(7v))$.
The scalar constraint for the background gives
$7v(L-R-v)=(q-1)P+\kappa w^2$, proving \eqref{eq:dipZ}.

Since $K'=-2LP$, differentiation gives
\[
 P'=v[(q+7)K-1]-[(q+1)L+8v]P+\kappa Lw^2 .
\]
Using this equation and the same scalar constraint yields
\[
 U'+(\mathcal A-U)U-(1-K+UD_0)=-\mathcal R .
\]
Consequently $\Psi=Z'+UZ$ satisfies
\begin{equation}\label{eq:dipPsi}
 \Psi'=-(\mathcal A-U)\Psi-\mathcal R Z,\qquad
 (\Omega Z\Psi)'=\Omega(\Psi^2-\mathcal R Z^2).
\end{equation}

\stephead{Endpoint terms}
At the left end $\widetilde u$ is even and
$\widetilde\xi=O(t^2)$ is even, since the normal metric at the
origin is scalar. The mixed coefficient $W$ is odd. These
parities follow by restricting to a normal line and using
$-I\in\Sp(2)$. Hence $p=O(t)$ is odd, $F=O(t^2)$ is even and
$\theta=-2kt^2+O(t^4)$ with $k>0$.
At the right end use $s=T-t$. The functions $\widetilde u$ and
$\widetilde\xi$ are smooth odd functions of $s$, by the antipodal
map on the normal sphere. The mixed coefficient $W=O(s^2)$
is even, since one angular vector contributes a factor $s$
and the degree-one part of the normal two-tensor vanishes at
the origin by parity. By Lemma~\ref{cap:ratio}, $f(T)>0$, and
$w=-f(T)s/(q+1)+O(s^3)$. Since $v+4w/7>0$ and $v$ is odd,
$v$ also has a simple zero. Thus $p$ is even and bounded,
$F=O(s)$ is odd and $\theta$ has a nonzero even limit.
Although $\eta$ may be $O(1/s)$, the gauge vector is bounded.

It follows that $Z$ is smooth even at either end. At the left
$U=O(t)$, and at the right $P=O(s^2)$ since $c=s+O(s^3)$
is odd and the limiting radial and tangential round curvatures
agree. Hence $\Psi=O(t)$ and $O(s)$, respectively, while
$\Omega$ vanishes to orders $11$ and $q+2$.

\stephead{The square identity}
For $S=4v+p_0 qL$ with $p_0=7/10+3/(2q)$ define
\[
 G=1+S'+(\mathcal R S-\mathcal A+2U)S .
\]
Equation \eqref{eq:dipPsi} gives the identity
\begin{equation}\label{eq:dipsquare}
 [\Omega(Z\Psi+S\Psi^2)]'
   =\Omega\{G\Psi^2-\mathcal R (Z+S\Psi)^2\}.
\end{equation}
The bracket vanishes at both ends. To show that $G<0$ write
$E=1/q$, $\zeta=\kappa\theta^2/7$ and use
\begin{align}
 \mathcal C:=\mathcal A-2U
 &=-H+2v(1+\zeta)+2(1-\sigma)f/w-2\sigma(1-r)/v ,
 \label{eq:dipcomputable}\\
 \frac{\sigma}{1-\sigma}&=\frac{1-E}{1+6E}\zeta,\qquad
 \mathcal R\le\mathcal R_+
 =\frac{1+6E}{(1+7E)(1-\sigma)} .\label{eq:dipRplus}
\end{align}
The first identity follows by eliminating $P$ and $D_0$.
The bound uses $K\ge 1/(q+7)$.

\subsection{The sign on the cap}
Put $\delta=-1/H$, $h=\delta^2\le1/64$ and denote the two fast
variables of \eqref{eq:cap-eight} by $u_1=x/\delta$ and
$u_2=y/\delta$. In this subsection $h$ is the cap coordinate
called $w$ in Section~\ref{cape}. Let $m=v/\delta=(4u_1+3u_2)/7$
and $d_0=-w/\delta=u_1-u_2$. Then
\[
 \mathscr D m=1-r,\qquad \mathscr D d_0=f,\qquad
 \mathscr D=2hB_z\partial_h+1+B_z .
\]
We use the additional box test
$(E_++1/64)A_+<1/16$, with upper endpoints including the box
radii. Thus $\alpha\le1/16$ on the cap by \eqref{eq:cap-eight}.
For $5<\rho=\beta/\alpha<6$ we have
\[
 r=\alpha(48+6\rho-12/\rho)/7\le41/56,\qquad
 0<f=\alpha(2\rho-12+10/\rho)\le5/48 .
\]
The positive kernel for $\mathscr D$ gives $0<m\le1$ and
$d_0/m\le7/18$, hence $\zeta\le1/27$.
We also need $f/d_0\ge1+E$. To see this, differentiate $f$ using
\eqref{eq:cap-eight}, which gives
$B_z f_h=u_2 f+(20\gamma-12\alpha)d_0$.
Thus $g_0=f-(1+E)d_0$ satisfies
\begin{align*}
 2hB_z(g_0)_h+(1+E-2hu_2)g_0
 =\big[(1+E)(B_z-E+2hu_2)-2h(12\alpha-20\gamma)\big]d_0 .
\end{align*}
The right hand side is nonnegative by $B_z\ge E+h$,
$u_2\ge0.15$ and $12\alpha-20\gamma\le13/24$.
Since $g_0(0)=0$ and the undifferentiated coefficient is
positive, $g_0\ge0$.

Now write $b_0=-\delta S=p_0+(7p_0-4)hm$.
Equation \eqref{eq:dipRplus} gives
$(1+E)\sigma\le1/28$ and $\mathcal R\le28/27$.
In \eqref{eq:dipcomputable} discard the last, nonpositive term.
It follows that
\[
 \delta\mathcal C\le-1-2E+\frac{56}{27\cdot64}+\frac1{14},
 \qquad
 \mathcal R b_0\le\frac{28}{27}
               \left(p_0+\frac{7p_0-4}{64}\right).
\]
The two upper bounds sum to less than $-3/20$ on $[0,1/2]$.
Since $v'=r-1+m\ge-1$ and $H'\le-1$, we have
$S'=p_0H'+(4-7p_0)v'\le6p_0-4$. Consequently
\[
 \delta^2 G\le(6p_0-3)/64-3b_0/20<0 .
\]

\subsection{The sign up to the cap}
On the rest of the interval we verify
\begin{equation}\label{eq:dipcert}
 1+p_0H'+(4-7p_0)v'+(\mathcal R_+ S-\mathcal C)S
 <-\frac1{100}
 \begin{cases}
  t^{-2},&0<t\le5/2,\\
  1,&5/2<t\le T-\text{length of the cap}.
 \end{cases}
\end{equation}
The following gives the finite rational test. It uses the same
trials and error tube as Proposition~\ref{prop:bounds}. In the
backward integration form the five linear combinations
\[
 4x+3y,\quad y-x,\quad H-4x-3y,\quad
 48\alpha+6\beta-12\gamma,\quad 2\beta+10\gamma-12\alpha .
\]
They equal $7v,w,qL,7r,f$, respectively. On the left apply the
same combinations to the regular remainders in the trial. If
the results are $7v_0,w_0,l_0,7r_0,f_0$, use
\[
 tv=1+t^2v_0,\quad tw=t^2w_0,\quad tqL=t^2l_0,\quad
 t^2r=6+t^2r_0,\quad tf/w=f_0/w_0 .
\]
This evaluates $t^2$ times the left side of \eqref{eq:dipcert}
even on the first piece. Use \eqref{eq:dipbackground} for the
two derivatives.

For each combination keep the pure time polynomial and sum
absolute coefficients of all other monomials. Add $10^{-10}$
times the absolute row sum to this error, using the component
tube from Section~\ref{large}. Evaluate by interval Horner
arithmetic on the local time interval $[0,1]$, bisecting when a
denominator sign or the strict inequality is undecided. All
arithmetic in \texttt{dipole.py} is rounded outwards to multiples
of $2^{-60}$ using integers. For each of the 94 boxes start with
the 65 left and 64 backward pieces. Reject a box if any test is
undecided after twelve bisections along a branch. All tests pass
with a total of $17847$ final intervals, between $173$ and $208$
per box. The bounds use the whole parameter boxes and so apply
at the matching zeros. The extra upper endpoint test on $\alpha$
is implemented in \texttt{verify.py}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:dipole}]
We have $G<0$ on the open interval. Integrating
\eqref{eq:dipsquare} forces $\Psi=Z=0$. Thus $F=0$ and
\eqref{eq:dipcon} gives $N=C'=0$.
The constant $C$ is removed by the field
$-C\operatorname{grad}_\gamma Y$.
The original TT tensor is a Lie derivative on the regular part
by a bounded field. Pairing with this TT tensor and integrating
by parts, the two boundary integrals tend to zero by the area
orders $t^7$ and $(T-t)^q$. This proves the proposition.
\end{proof}

\section{Higher scalar degrees with quaternionic symmetry}
\label{sect:higher}

\begin{proposition}\label{prop:higher}
For every $q\ge2$, the $\Sp(2)$-fixed part of $\mathcal K_g$
vanishes in every round degree $j\ge3$. It also vanishes in
degree two for $2\le q\le128$.
\end{proposition}

We first reduce the problem to a scalar quadratic form. We then
estimate that form in the different degrees. Write
$\mu=j(j+q-1)$ and $\nu=(\mu-q)/c^2$, and retain the notation
of Section~\ref{sect:dipole}. Use Proposition~\ref{prop:enhance}.
Here $j\ge2$, so the trace-free Hessian is available.

\subsection{The additional constraint term}
First put the perturbation in the gauge of Section~\ref{sect:scalar}
with zero mixed part and zero spherical trace-free part. On $D$
introduce the conformal metric and two real functions
\[
 \varphi=e^{7u/(q-1)},\quad
 \bar g=\varphi^2 g_D=d\tau^2+b_1^2\gamma,\quad
 d\tau=\varphi\,dt,\quad b_1=\varphi c,\quad
 X=(\sqrt J\,u,\sqrt\kappa\,\xi).
\]
Use a dot for $\partial_\tau$. Write the variations of $\bar g,X$
as $2AY\,d\tau^2+2CYb_1^2\gamma$ and $Y X_1$, respectively.
Let $F=\delta\xi-\theta\delta u$ with the common $Y$ suppressed.
This coefficient is unchanged by any scalar gauge field.

To compare with \eqref{eq:dipcon}, pass temporarily to the
volume gauge, again keeping the mixed term zero. The angular
variation in the original metric is now
$2c^2(C_0Y\gamma+B D_\gamma^2Y)$. We have
\[
 C=C_0+(L+7v/(q-1))c^2 B' .
\]
Indeed the subtraction returning to the first gauge has angular
coefficient $B$ and radial coefficient $-c^2 B'$.
In the constraints of Section~\ref{sect:dipole}, with
$d=C_0'-LN$, the round shape variation is now
$dY\,I+B'(D_\gamma^2Y)^\sharp$. The mixed constraint becomes
$(q-1)(d-B')=7vN-\kappa wF$, using
$\operatorname{div}D_\gamma^2Y=(q-1-\mu)dY$.
The variation of the level scalar curvature gains
$2(q-1)\nu C_0Y$ by the conformal variation on the round sphere.
The round contributions to $\delta H$ and
$\delta\operatorname{tr}\mathscr L^2$ are $qd-\mu B'$ and
$2L(qd-\mu B')$. Substitution in the Gauss constraint gives
\[
 N=\frac{\kappa\{wF'-(w'-7vw/(q-1))F\}+(q-1)\nu C}
          {Jv^2+\kappa w^2}.
\]
In the difference equation \eqref{eq:dipF} only $q/c^2$ changes
to $\mu/c^2$, since the change of the trace of the round shape
cancels. Thus $Z=F/(c\theta)$ satisfies
\begin{equation}\label{eq:highZ}
 Z''+\mathcal A Z'+(1-K+UD_0-\nu)Z
       -\frac{(q-1)\nu D_0}{Jvc}C=0 .
\end{equation}

\subsection{Positivity of the coupling}
Return to the first gauge. The base block with the quaternionic
symmetries is
\[
 \Ric_D=g_D+7(D^2u+du\otimes du)+\kappa\,d\xi\otimes d\xi .
\]
This follows by tracing the two shape blocks, with derivatives
of their traces contributing $7D^2u$. The conformal change
formula and the two scalar equations above \eqref{eq:dipF} give
\[
 \Ric_{\bar g}=dX\cdot dX+V\bar g,\qquad
 \Delta_{\bar g} X=(q-1)\nabla_X V/2,\qquad
 V=\frac{q+6-7r}{(q-1)\varphi^2}.
\]
In the second equation use $r_u=-2r$ and $r_\xi=-2\kappa f/7$.
Write $\dot X=\ell e$ with $\ell>0$, take $n_0$ the positive
quarter turn of the unit vector $e$, and put
$\dot e=\lambda_0 n_0$, $X_1=\ell I e+Y_0 n_0$,
$M=\dot b_1/b_1$, $P_0=\ell^2/(q-1)$.
We claim
\begin{equation}\label{eq:framecon}
 A=-(q-2)C,\qquad
 \dot C+(q-2)MC=-P_0 I,\qquad
 \dot I=-\left(q-2+\frac{\nu}{\varphi^2 P_0}\right)C+
                                      \frac{2\lambda_0Y_0}{\ell}.
\end{equation}
In the trace-free angular equation the intrinsic conformal change
contributes $-(q-2)C(D_\gamma^2Y)^\circ$ and the lapse contributes
$-A(D_\gamma^2Y)^\circ$. All shape terms are pure trace.
The mixed equation is
$-(q-1)(\dot C-MA)=\dot X\cdot X_1$. For the scalar constraint
use
\[
 \operatorname{Scal}_{\rm level}
 -(\operatorname{tr}\bar{\mathscr L})^2+|\bar{\mathscr L}|^2
 =|d_{\rm level}X|^2-|\partial_{\bar n}X|^2+(q-1)V
\]
with unit normal $\bar n$ and shape $\bar{\mathscr L}$.
Equating coefficients of $2Y$ in its first variation gives
\begin{align*}
 (q-1)(\nu C/\varphi^2-qM(\dot C-MA))
 &= -\dot X\cdot\dot X_1+A\ell^2+
                      (\ddot X+qM\dot X)\cdot X_1\\
 &= \ell^2(A-\dot I+qMI)+2\ell\lambda_0Y_0 .
\end{align*}
This proves \eqref{eq:framecon}. Since
$e=(\sqrt J,\sqrt\kappa\,\theta)/\sqrt{J+\kappa\theta^2}$,
direct differentiation gives
$2\lambda_0Y_0/\ell=\sigma D_0 c Z/v$.
Multiply the last equation of \eqref{eq:framecon} by
$b_1^{q-2}C$ and integrate the derivative on the left, using
the second equation. We obtain
\begin{equation}\label{eq:couplepos}
 \int_0^T\frac{\Omega D_0}{vc^3}ZC\,dt
 =\int b_1^{q-2}\left(P_0 I^2+
             \left(q-2+\frac{\nu}{\varphi^2P_0}\right)C^2\right)d\tau
 =:\mathfrak p\ge0 .
\end{equation}

For the endpoint justifications, at the left the first gauge
has $C,\delta u=O(1)$ and $\delta\xi=O(t^2)$, by the normal-line
argument above. Thus $I=O(t\varphi)$, $Z$ is bounded and even,
and $Ib_1^{q-2}C=O(t^8)$. At the right the original orbit
coefficients of degree $j\ge2$ are $O(s^2)$ by Taylor expansion
in normal coordinates, where $s=T-t$. The gauge field in
Section~\ref{sect:scalar} has radial coefficient $O(s)$, so
$v,w=O(s)$ give the same bounds for the new coefficients.
The angular coefficient of the gauge field is bounded with
bounded radial derivative. Indeed, after removing the polar
frame factors the harmonic coefficients are integrals of
smooth functions of $s$ and the normal direction on a fixed
unit sphere. Thus $C=O(1)$, $I=O(s)$, $Z=O(s)$ with bounded
derivative, and $Ib_1^{q-2}C=O(s^{q-1})$. These estimates also
justify the integrations below. The volume gauge need only be
used in the interior.

Multiplying \eqref{eq:highZ} by $-\Omega Z$ and using the
identity for $U$ preceding \eqref{eq:dipPsi} gives
\begin{equation}\label{eq:highenergy}
 0=\int_0^T\Omega\left[(Z'+UZ)^2+(\nu-\mathcal R)Z^2\right]dt
        +\frac{(q-1)(\mu-q)}{J}\mathfrak p .
\end{equation}
If $Z=0$, then \eqref{eq:couplepos} forces $I=C=0$.
The first equation of \eqref{eq:framecon} gives $A=0$ and
$F=0$ gives $Y_0=0$. Thus both $X_1$ and the metric variation in
the first gauge vanish. Pairing the original TT tensor with the
Lie derivative as in Proposition~\ref{prop:dipole} finishes the
argument in this case.

\subsection{All degrees at least three}
Since $y=v+4w/7>0$, we have $|\theta|<7/4$.
By \eqref{eq:Wnorm} and \eqref{eq:dipRplus},
\[
 c^2\mathcal R\le(q+6)(1+\kappa\theta^2/J)
 <q+6+\tfrac34(q-1)=\tfrac74(q+3).
\]
For $j\ge3$, $\mu-q\ge2(q+3)$.
Therefore \eqref{eq:highenergy} gives $Z=0$ in every such degree.

\subsection{The second degree in dimensions 10 through 136}\label{sect:quadsmall}
Here $\nu=(q+2)/c^2$. Complete the square in
\eqref{eq:highenergy} with
\[
 B_*=a_*L-k_*Ev,\qquad a_*=22/25,\qquad
 k_*=\begin{cases}1/5,&2\le q\le31,\\
                   7/25,&32\le q\le128 .\end{cases}
\]
The integrand inside brackets becomes
$(Z'+UZ-B_*Z)^2+\mathcal Q Z^2$ after integration, where
$\mathcal Q=\nu-\mathcal R-B_*'-\mathcal C B_*-B_*^2$.
The flux $\Omega B_*Z^2$ vanishes. Write $l=qL$.
Using $L'=(q-1)K-1-7vL-L^2$ and
\eqref{eq:dipRplus}, and bounding $K$ below by $1/(q+7)$
with positive coefficient $q+2-a_*(q-1)$, gives
\begin{equation}\label{eq:quadcheck}
 \begin{split}
 \mathcal Q/E\ \ge\ Q_-:={}&
 \frac{8a_*-4-(q-1)\zeta}{1+7E}
   +a_*(7v-\mathcal C)l+(1+(2+a_*-a_*^2)E)l^2\\
 &+k_*\{v'+(\mathcal C+2a_*El-k_*Ev)v\}.
 \end{split}
\end{equation}
On the cap the first fraction is positive. Indeed $\zeta\le1/27$ on the
cap, which suffices there for $q\le64$. For $q\ge64$ on the cap
use $\alpha\le0.60/32$ so $f\le5\alpha/3$ and
$r\le82\alpha/7$. The positive kernel bound then gives
$\zeta\le(\kappa/7)(\sup f/\inf(1-r))^2<1/1000$.

\stephead{Cap estimate}
Use the cap notation from Section~\ref{sect:dipole}. We have
$0.15\le m\le1/(1+E)$, the upper estimate following from
$\mathscr Dm=1-r$ and $B_z\ge E$.
Put
\[
 A_*=1+(2+14E)/(1+E)+(7+49E)/64 .
\]
We claim
\[
 f/d_0\le1+E+A_*h,\qquad (1-r)/m\le1+E+A_*h .
\]
In fact $B_z f_h\le u_2 f\le mf$ and
$B_z r_h=mr-\kappa f d_0/7\ge0$ by the previous bounds
and $r\ge 10\alpha$, $f\le5\alpha/3$.
Also $1+B_z+2hm\le1+E+A_*h$ by the formula for $B_z$
and $0<u_i\le1$, the latter by the positive kernel for
\eqref{eq:cap-eight}. For $g=f$ or $1-r$ it follows that
$\mathscr D(g/(1+E+A_*h))\le g$. Comparison proves the claim.

Set $l_0=-\delta l=1+7mh\in[1,71/64]$.
By \eqref{eq:dipcomputable},
\[
 7mh-\delta\mathcal C
 \le(1+2E)l_0+h\{2A_*-(2+14E)m\}
 \le(1+2E)l_0+h(6+24E).
\]
Consequently, using $v'\ge-1$ and dropping the positive fraction
in \eqref{eq:quadcheck} on the cap, we have
\begin{align*}
 h Q_-\ge{}&
 l_0^2\left(0.12+0.3456E-\frac{0.88(6+24E)}{64}\right)\\
 &-\frac{0.28}{64}
 \left[1+(1+2E)l_0+h(6+24E)+2a_*El_0\right]
 -\frac{0.28^2 E}{4096}>0 .
\end{align*}
For the last inequality the first parenthesis is at least
$0.0375$ and the square bracket is less than five.

\stephead{The other pieces}
For the 30 individual boxes and the 48 parameter intervals
from $[16/2048,17/2048]$ through $[63/2048,64/2048]$,
the algorithm of \eqref{eq:dipcert} gives $t^2Q_->1/1000$ on
the left and $Q_->1/1000$ in the backward integration. In
\texttt{dipole.py} this is the degree-two test, with $20605$
accepted intervals in total and between $193$ and $491$ per box.
A zero count for this test marks a parameter interval outside
its range. This proves $\mathcal Q>0$ throughout for the stated
dimensions. Substitution in \eqref{eq:highenergy} completes the
proof of Proposition~\ref{prop:higher}.

\subsection{A multiplier for degree two in large dimensions}
\label{sect:largequad}

We now treat the trivial left type in degree two for $q\ge129$.  The second integral in
\eqref{eq:highenergy} will compensate for a term in the first
integral which need not be small as $1/q$ tends to zero.
Throughout this subsection primes are $t$-derivatives. Set
\[
 Q=q-1,\qquad E=1/q,\qquad \nu=(q+2)/c^2,\qquad
 F_*=cZ,\qquad X_*=-QC,\qquad i_*=-I/\varphi .
\]
In particular the earlier variable $F=\delta\xi-\theta\delta u$
is $\theta F_*$.  We use
\begin{gather*}
 A=Jv^2+\kappa w^2,\qquad z=7v/Q,\qquad h_*=(q-2)(L+z),\\
 g_*=1-1/Q+\nu/A,\qquad \omega=a^4b^3c^q,\qquad V_0=\omega J\sigma=J\Omega/c^2 .
\end{gather*}
Here $w=\xi'$, $J=7(q+6)/Q$, $\sigma=\kappa w^2/A$ and
$D_0=\sigma'/\sigma$.  Write $K=(1-c'^2)/c^2$ and recall
$P=qK-1-7vL$, $U=QP/(7v)$.

\stephead{The constraint as a positive quadratic form}
Since $\varphi'/\varphi=z$, $P_0=A/(Q\varphi^2)$ and
$2\lambda_0 Y_0/\ell=\sigma'F_*/v$, equations
\eqref{eq:framecon} give
\begin{equation}\label{eq:quadcon}
 X_*'+h_*X_*=-A i_*,\qquad
 i_*'+zi_*+g_*X_*=-\frac{\sigma'}vF_* .
\end{equation}
For real functions $X,T_1$ put
\begin{align*}
 i_X&=-(X'+h_*X)/A,\qquad
 \mathcal L X=i_X'+zi_X+g_*X,\\
 \mathcal Q(X,T_1)&=\int_0^T\omega\nu
            \big(A i_X i_{T_1}+g_*XT_1\big)\,dt .
\end{align*}
The equality $(\log(\omega\nu))'=H-2L=h_*+z$ gives
$\mathcal Q(X,T_1)=\int\omega\nu T_1\mathcal L X\,dt$
when the endpoint flux $\omega\nu i_XT_1$ vanishes.
In particular $\mathcal Q(X,X)\ge0$.
Multiplying \eqref{eq:highenergy} by $J$, using
$b_1=\varphi c$, $d\tau=\varphi\,dt$ and $\varphi^Q=a^4b^3$,
turns its second term into $\mathcal Q(X_*,X_*)$.
In the first term integrate the cross term $2UZZ'$ by parts.
The identity
$U'+((\log\Omega)'-U)U=\Lambda-\mathcal R$,
where $\Lambda=1-K+UD_0$, gives
\begin{equation}\label{eq:quadenergy}
 0=\int_0^T V_0\big[(F_*'-LF_*)^2+
           (\nu-1+K-UD_0)F_*^2\big]\,dt+\mathcal Q(X_*,X_*).
\end{equation}

\stephead{Choice of multiplier}
Define $W_*=-(q+6)P/\nu=-JvU/\nu$ and $j_0=Jv/A=(1-\sigma)/v$.
We claim that
\begin{align}
 \nu i_{W_*}&=(q+6)L(1-P/A)+(1-K)j_0,
       \label{eq:quadfirst}\\
 \nu\left(-\frac{\sigma'}v-\mathcal L W_*\right)
 &=(1-K-\nu)\frac{\sigma'}v+
      j_0 U\left(2P+\frac{2}{c^2}-L\frac{A'}A\right).
       \label{eq:quadres}
\end{align}
Indeed, the background equations give
\begin{align*}
 K'&=-2LP,\qquad L'=P-K-L^2,\qquad
 v'/v=L+z-A/(7v)-U,\\
 P'&=7vK+L(7v^2+\kappa w^2)-[(q+1)L+7v]P .
\end{align*}
Thus $P'+(H-z)P=AL-LP+z(1-K)$, which proves
\eqref{eq:quadfirst} since $h_*+2L=H-z$ and
$\nu'/\nu=-2L$.  For the second identity use
\[
 j_0'+zj_0=-\sigma'/v+(U-L)j_0+J/7,\qquad
 j_0U=(q+6)P/A .
\]
In differentiating \eqref{eq:quadfirst} set $N_*=L'+(2L+z)L$.
After subtracting $(1-K-\nu)\sigma'/v$, the left side of
\eqref{eq:quadres}, divided by $q+6$, is
\begin{align*}
 &-\big[N_*-(1-1/Q)P+(1-K)/Q\big]\\
 &\quad+\frac1A\left[
 (N_*+\nu+K-1)P+L(P'-PA'/A)-zL(1-K+2P)\right].
\end{align*}
The first bracket is $L^2$.  Substituting the equation for $P'$
leaves $(P/A)[2P+2/c^2-LA'/A]$, as asserted.

For the remaining estimates introduce the scaled quantities
\begin{align*}
 l&=qL,\qquad k=qK,\qquad p=qP,\qquad \delta=q(1-qK),\\
 \delta&=\frac{-14vl-42v^2+\kappa w^2-7(1-r)}{1-E},
 \qquad k=1-E\delta,\qquad p=-\delta-7vl,\\
 \nu&=(1+2E)(k+El^2),\qquad U=(1-E)p/(7v).
\end{align*}
The formula for $\delta$ follows from the scalar constraint.
With $\alpha_*=4/5$ set
\begin{align}
 \epsilon_*&=\frac{U^2(1-\sigma)}{\nu\sigma},
 \qquad
 G_0=4k-\alpha_*lD_0+(1-\alpha_*)
    [-\delta-k+(1+(2+\alpha_*)E)l^2], \label{eq:quadgzero}\\
 M_*&=UD_0\frac{\delta-3k-(1+2E)l^2}{\nu}
   +\epsilon_*\left[2p+2(k+El^2)-l\frac{A'}A\right].
       \label{eq:quadloss}
\end{align}
For a continuous, piecewise smooth $G$ with the endpoint behaviour
specified below, positivity of $\mathcal Q(X_*-W_*G,X_*-W_*G)$
implies
\begin{align}
 0\ \ge\ \int_0^T V_0\big\{&
       [F_*'-(1+\alpha_*)LF_*]^2+E G_0F_*^2
        -UD_0(F_*-G)^2 \notag\\
        &\hspace{23mm} - E M_*G^2-\epsilon_*G'^2\big\}\,dt .
       \label{eq:quadlower}
\end{align}
To see this, bound the last term of \eqref{eq:quadenergy} below by
$2\mathcal Q(X_*,W_*G)-\mathcal Q(W_*G,W_*G)$ and use
\[
 \mathcal Q(W_*G,W_*G)=\mathcal Q(W_*,W_*G^2)
                 +\int_0^T\omega\nu\,W_*^2 G'^2/A\,dt .
\]
By \eqref{eq:quadcon} and \eqref{eq:quadres} this lower bound equals
\[
 \int_0^T V_0\big[UD_0(2F_*G-G^2)-E M_*G^2-\epsilon_*G'^2\big]\,dt .
\]
Here $\nu W_*^2/(AJ\sigma)=\epsilon_*$ and
$1-K-\nu=E[\delta-3k-(1+2E)l^2]$.
Finally $(\log V_0)'=H+D_0$ and $L'+HL=(q-1)/c^2-1$ yield
\[
 E G_0=\nu-1+K-\alpha_*[L'+(H+D_0)L]
                     -(2\alpha_*+\alpha_*^2)L^2 .
\]
An integration by parts gives the square in \eqref{eq:quadlower}.

We take $t_0=5/512$ and $G(t)=F_*(\max\{t,t_0\})$.
Near zero $A$ has order $t^{-2}$, $\sigma$ has order $t^4$,
$F_*,X_*,W_*$ are bounded and $i_*,i_{W_*}=O(t)$.
Indeed $F_*$ is the quotient of two smooth even functions
vanishing to order at least two, with denominator $\theta$ of
order exactly two.  At the other end, with $s=T-t$, one has
$F_*=O(s^2)$, $X_*=O(1)$, $i_*=O(s)$, $A$ of order $s^2$,
$P=O(s^2)$, $W_*=O(s^4)$ and $i_{W_*}=O(s)$.
These bounds and the smooth polar expansions justify the integrations
above.  The boundary terms at $t_0$ cancel by continuity of $G$,
since derivatives fall on $X_*$ or $W_*$ in the constraint pairing.

\begin{lemma}\label{lem:largequad}
In the trivial left type and degree two the kernel vanishes if the
following two sets of inequalities hold.  On $0<t\le t_0$ require
\begin{equation}\label{eq:quadleft}
 9\le t(H+D_0)\le13,\quad |UD_0|\le1,\quad
 |L|\le 2Et,\quad G_0\ge\tfrac12,\quad |t^2M_*|\le10^{-5}.
\end{equation}
On $t_0\le t<T$ require
\begin{equation}\label{eq:quadregular}
 \epsilon_*<1,\qquad
 G_1:=G_0-M_*-\frac{(1+\alpha_*)^2\epsilon_*E l^2}{1-\epsilon_*}>0 .
\end{equation}
\end{lemma}
\begin{proof}
On $[t_0,T)$ the integrand in braces in \eqref{eq:quadlower} is
\[
 (1-\epsilon_*)\left[F_*'-\frac{(1+\alpha_*)L}{1-\epsilon_*}
     F_*\right]^2+E G_1 F_*^2 .
\]
On $(0,t_0)$ the coefficient $\epsilon_*$ can have a pole.
Here $G$ is constant, so its derivative contributes nothing.
Write $\|f\|_0^2=\int_0^{t_0}V_0 f^2\,dt$.
Since $(V_0/t)'\ge8V_0/t^2$ and $F_*(t_0)-G(t_0)=0$,
integration by parts and Cauchy--Schwarz give
\[
 \|(F_*-G)/t\|_0^2\le\tfrac1{16}\|F_*'\|_0^2 .
\]
The logarithmic derivative bounds in \eqref{eq:quadleft} also give
$(t/t_0)^{13}\le V_0(t)/V_0(t_0)\le(t/t_0)^9$.  Consequently
\[
 \|G/t\|_0^2\le\frac{14}{8t_0^2}\|G\|_0^2
 \le\frac{14}{8t_0^2}\left(2\|F_*\|_0^2+
                                 \frac{t_0^2}{8}\|F_*'\|_0^2\right).
\]
Using $(x-y)^2\ge x^2/2-y^2$ in the first square, the left
interval contributes at least
\begin{align*}
 &\left(\frac12-\frac{t_0^2}{16}-\frac{14E\,10^{-5}}{64}\right)
           \|F_*'\|_0^2\\
 &\qquad +E\left(\frac12-4(1+\alpha_*)^2Et_0^2
                     -\frac{28\,10^{-5}}{8t_0^2}\right)\|F_*\|_0^2 .
\end{align*}
Both coefficients are positive.  Thus \eqref{eq:quadlower} implies
$F_*=0$ throughout.  Equation \eqref{eq:quadenergy} gives
$X_*=i_*=0$, so the longitudinal representative vanishes.
The original TT tensor is zero by the integration by parts for the
gauge field.
\end{proof}

\stephead{Regular expressions at the left endpoint}
The quantities in \eqref{eq:quadleft} can all be evaluated without
division by $t$.  Write $R=(R_1,\ldots,R_6)$ as in \eqref{eq:left}
and put
\[
 m_L=(4R_4+3R_5)/7,\quad \widehat v=tv=1+t^2m_L,\quad
 \widehat w=w/t=R_5-R_4,\quad \widehat l=l/t=R_6-7m_L .
\]
Then $r=6/t^2+r_L$ and $f=f_L$, with
$7r_L=48R_1+6R_2-12R_3$, $f_L=2R_2-12R_1+10R_3$.
Use
\begin{align*}
 \delta&=\frac{-14\widehat v\widehat l
   -42m_L(2+t^2m_L)+\kappa t^2\widehat w^2-7+7r_L}{1-E},\\
 \widehat A&=t^2 A=J\widehat v^2+\kappa t^4\widehat w^2,\qquad
 \widehat\sigma=\sigma/t^4=\kappa\widehat w^2/\widehat A,\\
 \widehat U&=U/t=(1-E)p/(7\widehat v),\qquad
 \widehat D=tD_0=2(1-\sigma)
       \left[\frac{f_L}{\widehat w}
               -\frac{6+t^2(r_L-1)}{\widehat v}\right],\\
 t A'/A&=2\left[\frac{6+t^2(r_L-1)}{\widehat v}
                           -7-t^2R_6\right]+\frac{\sigma\widehat D}{1-\sigma},
 \qquad
 t^2\epsilon_*=\frac{\widehat U^2(1-\sigma)}{\nu\widehat\sigma}.
\end{align*}
In \eqref{eq:quadgzero}--\eqref{eq:quadloss} use
$lD_0=\widehat l\widehat D$, $UD_0=\widehat U\widehat D$ and
$lA'/A=\widehat l(tA'/A)$.  The denominators at zero are nonzero
since $\widehat v(0)=1$ and $\widehat w(0)$ is minus twice the
positive left shooting parameter.

\stephead{Verification up to the section \(H=-8\)}
Use the sixteen boxes \texttt{c0} through \texttt{c15}, which cover
\(0\le E\le1/128\).  The regular flow estimates, together with the
finite check in \texttt{quadbulk.py}, give the following stronger
bounds for the selected solutions.
\begin{equation}\label{eq:quadbulk}
\begin{aligned}
 0<t\le t_0:\quad&
 10<t(H+D_0)<12,\quad |UD_0|<1/300,\quad |L|<Et,\\
 &G_0>5,\qquad |t^2M_*|<1/800000,\\
 t\ge t_0,\ H\ge-8:\quad&
 \epsilon_*<1/1000,\qquad G_1>1/8 .
\end{aligned}
\end{equation}
We give the details of the check, in particular how to keep the
cancellations in \(p\) when \(E\) and \(w\) are small.

On the left use the preceding regular expressions and write
\[
 \tau=t^2,\quad (V,W,\mathcal B)=(\widehat v,\widehat w,\widehat l),
 \quad R_* =6+\tau(r_L-1),\qquad C_*=42m_L(1+V).
\]
On the pieces integrated backwards from \(H=-8\) use instead
\[
 \tau=1,\quad (V,W,\mathcal B)=(v,w,l),\quad R_*=r-1,\quad
 C_*=42V^2,\qquad r_L=r,\quad f_L=f .
\]
On both sets of pieces first form the two polynomials
\begin{align*}
 N&=7(1+E)V\mathcal B+C_*-\kappa\tau W^2+7(1-r_L)=(1-E)p,\\
 Z_*&=Vf_L-R_*W .
\end{align*}
Then use \(\delta=-p-7V\mathcal B\) and
\[
 \eta=\frac{\kappa\tau^2 W^2}{JV^2},\qquad
 \sqrt{\tau}\,D_0=\frac{2 Z_*}{(1+\eta)VW},\qquad
 U/\sqrt{\tau}=\frac N{7V},\qquad
 \tau\epsilon_*=\frac{(1-E)(1+6E)p^2}{12\nu W^2}.
\]
In particular the first piece uses \(\tau M_*\) without division
by \(\tau\).  The check requires \(V>0\), \(W<0\) and \(\nu>0\)
on every accepted interval.

The input is the same array of trial coefficients as in the
regular flow verification.  On box \(i\) write \(E=(2i+1+s)/4096\)
with \(|s|\le1\) and use the step coordinate \(0\le z\le1\).
For the five linear combinations giving \(7m_L,\widehat w,\widehat l,
7r_L,f_L\) on the left, or \(7v,w,l,7r,f\) on the reverse pieces,
add respectively \(7,2,8,66,24\) times \(10^{-10}\) to the error,
in addition to the sum of absolute coefficients in the nonconstant
affine channels.  Up to the formation of \(N,Z_*\) keep a polynomial
in \(z,s\) of bidegree at most \((14,5)\) and a uniform error radius.
For a product of polynomials \(P_1,P_2\) with radii \(e_1,e_2\)
the propagated radius is
\[
 \|P_1\|_1e_2+\|P_2\|_1e_1+e_1e_2,
\]
where \(\|\cdot\|_1\) is the sum of absolute coefficients.
Add the absolute coefficients of all discarded terms, allowing
\(2^{-60}\) per rounded coefficient and rounding radii upwards.
Integer convolution uses row stride equal to one plus the sum of
the two parameter degrees, so different time degrees stay separate.

Finally add the absolute coefficients of all positive powers of
\(s\) to each radius and use interval Horner evaluation in \(z\)
with outward rounding on \(2^{-60}\mathbb Z\).
Bisect a step in \(z\) whenever a denominator sign or a bound
in \eqref{eq:quadbulk} is undecided.  Running
\texttt{python -B quadbulk.py} in the verification directory
gives 2954 accepted intervals
over the sixteen boxes, including the first piece in every box.
The count is \(186\) per box for \(i=0,1\), \(185\) for
\(2\le i\le7\) and \(184\) for \(8\le i\le15\).

\stephead{The cap for \(0<E\le 1/128\)}
Write \(h=H^{-2}\), \(x=E+h\), and denote the two fast variables
of \eqref{eq:cap-eight} by \(u_1,u_2\). In this cap computation $n$ denotes the fast difference, as follows.
\[
 m=(4u_1+3u_2)/7,\qquad n=u_1-u_2,\qquad
 r=(4r_1+3r_2)/7,\qquad f=r_2-r_1 .
\]
On \(0\le h\le1/64\) we have
\begin{equation}\label{eq:quadcap}
\begin{gathered}
 0<n\le\min\{1/10,m/4\},\qquad
 .9n\le f\le1.6n,\qquad .9m\le1-r\le1.6m,\\
 |fm-(1-r)n|\le mn/20,\qquad
 |1-(1+7E)(1+7hm)m|\le n/10 .
\end{gathered}
\end{equation}

Let \(\delta_0=10^{-6}\). For rows \(\texttt{c0},\ldots,\texttt{c15}\),
\texttt{quadcap.py} verifies \eqref{eq:quadcap} outside
\(h,E<\delta_0\) by tensor product Bernstein coefficients.
The first row uses the two rectangles cut out by \(h\ge\delta_0\)
and \(E\ge\delta_0\), respectively. In the two trial variables
\(128h-1\) and the normalized parameter, the linear tests have
bidegree at most \((28,12)\) and the last two at most \((57,25)\).
On an interval \([a/d,b/d]\) the coefficient of index \(i\)
for the monomial of degree \(k\), elevated to degree \(N\), is
\[
 \frac{\sum_j\binom{k}{j}\binom{N-k}{i-j}a^{k-j}b^j}
 {d^k\binom{N}{i}} .
\]
All comparisons use integers after clearing denominators.
The two perturbation channels in coefficient norm together with
Lemma~\ref{lem:cap-eight} give an error below \(e=10^{-12}\)
in each of the five trial components. Thus the errors in
\((m,n,f,1-r)\) are at most \(e(1,2,24,10)\).
The four central polynomials have coefficient norms below \(1.9\),
so each factor has magnitude below \(2\) throughout the error tube.
The product rule now bounds the change in each signed inequality
by \(100e\), the margin required of every Bernstein coefficient.
On \(h=\delta_0,\ 0\le E\le\delta_0\) the same test with margin
\(10e\) after cross multiplication gives
\[
 .53934\le\alpha/x\le.53938,\qquad
 5.3619\le\beta/\alpha\le5.3621 .
\]

To treat \(0<E\le\delta_0,\ 0\le h\le\delta_0\), put
\(\mathcal D=2hB_z\partial_h+1+B_z\).
We have \(x\le B_z\le(1+14h)x\) since \(0<u_2<u_1\le1\).
We have \(\mathcal D n=f\), \(\mathcal D(1-m)=B_z+r\) and
\(\mathcal D(1-u_i)=B_z+r_i\le1.001x+13\alpha\) by
\(5<\beta/\alpha<6\). The last bound increases with \(h\),
so the positive forward kernel gives \(1-u_i\le1.001x+13\alpha\).
Writing \(y=\alpha/x\), we obtain
\[
 0\le -(\log y)_h=1/x-u_1/B_z\le16+13y .
\]
Integrating towards zero gives \(y<.54\), since up to a first
crossing the upper bound is \(.53938\exp(31\delta_0)<.54\).
Thus \(1-u_i\le9x\). The ratio satisfies
\(\left|(\log(\beta/\alpha))_h\right|\le9\) because \(n/B_z\le9\).
It follows that
\[
 .5393\le\alpha/x\le.5395,\qquad
 5.361\le\beta/\alpha\le5.363 .
\]
Substitution yields \(6.003x<r<6.007x\) and
\(.316x<f<.319x\). Since \(x\le\mathcal D x\le1.000005x\),
comparison gives
\[
 7x\le1-m\le7.01x,\qquad .315x\le n\le.319x.
\]
In particular \(f/n\) and \((1-r)/m\) both belong to
\((.99,1.013)\). Finally the last absolute value in
\eqref{eq:quadcap} is at most
\(.01x+(14\cdot7.01+49)x^2<.0315x\).
This proves all the inequalities up to the pole.

\stephead{Reduction of the test on the cap}
We explain why the polynomial inequalities \eqref{eq:quadcap}
suffice for \eqref{eq:quadregular} on $H\le-8$.  Use
$h=H^{-2}$, $v=m\sqrt h$, $w=-n\sqrt h$ and $b_*=1+7hm$,
so $l=-b_*/\sqrt h$ and $0<m\le1$.  In particular
$k=1+Ep-7Emb_*$.  Substitution into the equation for $P'$ gives
\[
 -2hB_z p_h=h[7mk-b_*(7m^2+\kappa n^2)]+(1+E+7Ehm)p .
\]
With $\mathcal D_*=2hB_z\partial_h+1+E+14Ehm$ it follows that
\[
 \mathcal D_*p=h\big[\kappa b_*n^2-7m(1-(1+7E)b_*m)\big],
 \qquad
 \mathcal D_*(hn)=h\big[f+(B_z+E+14Ehm)n\big].
\]
Here we used $2hB_z n_h+(1+B_z)n=f$.  By \eqref{eq:quadcap}
and $b_*<1.11$, the first right hand side has absolute value below
$.9hn$ for $h>0$, whereas the second is at least $.9hn$.
The positive integrating factor for bounded solutions gives $|p|\le hn$.

Since $0\le\delta\le7$ and $1/(1+7E)\le k\le1$, one has $\nu>.94$.
Also
\[
 \epsilon_*=\frac{(1-E)(1+6E)p^2}{12\nu hn^2}<.002,\qquad
 \sqrt h\,D_0=2(1-\sigma)\left(\frac{1-r}{m}-\frac f n\right).
\]
The quantity $\sqrt h\,A'/(2A)$ is a convex combination of
$1-(1-r)/m$ and $1-f/n$.  Consequently
$\sqrt h\,|D_0|\le .1$, $\sqrt h\,|A'/A|\le1.2$ and
$|UD_0|\le .1n/(7m)<.004$.  These estimates give
\begin{align*}
 hG_0&\ge .2-.8\cdot1.11\cdot .1-.2\cdot 8/64>.086,\\
 h|M_*|&\le \frac{.004}{.94}\left[\frac{10}{64}
              +(1+2E)1.11^2\right]
       +.002\left[\frac4{64}+2E\cdot1.11^2+1.11\cdot1.2\right]<.015 .
\end{align*}
Finally $h(1+\alpha_*)^2\epsilon_*El^2/(1-\epsilon_*)<.0001$,
proving \eqref{eq:quadregular} throughout the cap.

\begin{proof}[Proof of Theorem~\ref{thm:left}]
Apply Proposition~\ref{prop:enhance} and then
Proposition~\ref{prop:round}. The degree-zero component vanishes
by Proposition~\ref{infrigid} and the TT condition.
Proposition~\ref{prop:dipole} handles degree one.
Proposition~\ref{prop:higher} leaves only degree two for
$q\ge129$. For these dimensions \eqref{eq:quadbulk} and the
cap argument verify both hypotheses of Lemma~\ref{lem:largequad},
which eliminates this last component. The gauge construction
in Section~\ref{sect:broken} commutes with the left action.
\end{proof}

\section{Scalar modes with nontrivial left action}\label{sect:nontriv}

We continue with the selected metric. Write $G_t=a^2g_H+b^2g_V$
for a seven-dimensional slice. We first remove tensors carried
by this slice, without any invariance assumption.

\subsection{A tangential vanishing lemma}
\begin{lemma}\label{lem:tangential}
A bounded TT solution of the Einstein operator equation on the
regular set whose only entries are tangent to $\sph^7$ vanishes.
The coefficients may depend on all angular variables.
\end{lemma}
\begin{proof}
The tangential divergence equation is the divergence equation
on $(\sph^7,G_t)$. The radial one reads
$\operatorname{tr}(L_7 h)=0$ for the slice shape operator
$L_7=x\Pi_H+y\Pi_V$, identifying forms and endomorphisms.
Together with trace zero and $x>y$, this gives separate trace
zero in the two blocks. We claim on the slice that
\begin{equation}\label{eq:slicestrict}
 \Ric_{G_t}:h^2-2\langle\mathring R_{G_t}h,h\rangle>0
 \qquad(h\ne0)
\end{equation}
on this subspace, where the colon means full contraction.

Work at unit horizontal scale and write $\rho=b^2/a^2$.
The horizontal and vertical trace-free blocks have curvature
action $-(4-3\rho)$ and $-1/\rho$, respectively, by polarization
of their sectional curvatures. Indeed the horizontal plane
curvatures are $4-3\rho$ by the Hopf submersion formula, since
for a horizontal unit vector $X$ the three $Xe_i$ span its
horizontal orthogonal complement. The fibres are totally
geodesic round three-spheres. Both blocks are orthogonal for
the curvature pairing to each other and to the mixed block,
by the inequivalent isotropy types given below.

For clarity, let $V_i(u)=ue_i/\sqrt\rho$ and $J_i X=Xe_i$,
using $e_ie_j=-\delta_{ij}+\sum_k\epsilon_{ijk}e_k$.
For a basic horizontal lift $X$, one has
$[V_i,X]=0$, $[V_i,J_jX]=2\sum_k\epsilon_{ijk}J_kX/\sqrt\rho$,
$\nabla_XV_i=\nabla_{V_i}X=\sqrt\rho J_iX$ and
$\nabla_{V_i}V_j=\sum_k\epsilon_{ijk}V_k/\sqrt\rho$.
These follow from the round duals $\eta_i$ as in
Lemma~\ref{lem:boundsB}, or directly from the Koszul formula.
Consequently
\begin{align*}
 R(X,V_i)V_j&=\rho\delta_{ij}X+
                       (\rho-1)\sum_k\epsilon_{ijk}J_kX,\\
 R(V_i,V_j)X&=2(1-\rho)\sum_k\epsilon_{ijk}J_kX .
\end{align*}
For a mixed tensor $h(X,V_i)=\langle P_i,X\rangle$ the
curvature action sends the triple to
\[
 -\rho P_i+3(1-\rho)\sum_{jk}\epsilon_{ijk}J_kP_j.
\]
Put $C=\sum_j J_jP_j$. Since
$J_iJ_j=-\delta_{ij}-\sum_k\epsilon_{ijk}J_k$, the sum is
$-J_iC-P_i$, with quadratic form
$|C|^2-\sum|P_i|^2\le2\sum|P_i|^2$.
The largest mixed eigenvalue is therefore at most $6-7\rho$.
The Ricci coefficient on this block is the average of
\eqref{ri}, equal to $6-\rho+1/\rho$. The difference
$13\rho+1/\rho-6$ is strictly positive. Restoring the factor
$a^{-2}$ proves \eqref{eq:slicestrict}.

On a closed slice, expanding the square of
$\nabla_i h_{jk}+\nabla_j h_{ki}+\nabla_k h_{ij}$ gives
\[
 \int|\nabla^{G_t} h|^2\ge
 2\int(\Ric_{G_t}:h^2-\langle\mathring R_{G_t}h,h\rangle).
\]
Each cross integral equals the negative of the last integral
without its factor two, by integrating by parts, using zero
divergence and commuting derivatives. On the total space Gauss
adds $\operatorname{tr}(L_7 hL_7 h)-(\operatorname{tr}L_7h)^2$
to the slice curvature pairing, while entries of $\nabla h$
with a radial argument contribute $2|L_7 h|^2$.
Since $\operatorname{tr}(L_7 hL_7 h)\le|L_7 h|^2$, the Einstein
energy of a compactly supported radial cutoff times $h$ bounds
twice the integral of \eqref{eq:slicestrict} for that tensor.
By the equation, the energy equals $\int|d\chi|^2|h|^2$ for
cutoff $\chi$. This tends to zero using strips of width
$\epsilon$ with gradient $O(1/\epsilon)$ at the two ends,
since $h$ is bounded and $q\ge2$. This proves the lemma.
\end{proof}

\subsection{The radial row and a sharper scalar bound}
In the gauge of Section~\ref{sect:scalar}, write the result as
$Y(M+\phi g)$, so $M=k-\phi g_B$ is a tensor on the eight-ball.
Here $D$ denotes its connection. Put
\[
 U=d\log c,\quad b_*=M(U^\sharp,\cdot),\quad
 H_c=D^2c/c,\quad \Theta=\operatorname{tr}_B M,\quad
 \Delta_q=D^aD_a+qD_{U^\sharp}.
\]
In this subsection $\operatorname{div}_p$ means divergence for
density $c^p$ relative to $g_B$.

\begin{proposition}\label{prop:row}
For $j\ge2$ a scalar kernel element with fixed harmonic is
determined by $M(\partial_t,\cdot)$. A nonzero one requires
$\mu\le631(q+7)+59$ and $j\le630$.
\end{proposition}
\begin{proof}
With $S=-\Delta_q\phi+(\mu/c^2-2)\phi$ the equations are
\begin{align}
 \Theta&=-(q+6)\phi,\qquad
 \operatorname{div}_{q-2}M=0,\label{eq:baseconstraint}\\
 S&=-2\operatorname{div}_q b_*=-2(H_c+U\otimes U):M,
 \label{eq:baseS}\\
 0&=-\Delta_q M+\mu c^{-2}M-2\mathring R_BM
       +q\,U\odot b_*+4\operatorname{sym}Db_*+Sg_B .
 \label{eq:baseM}
\end{align}
Here $\operatorname{sym}$ averages the two orders.
To verify this, use \eqref{eq:fullE}. The conformal contribution
is $-(q+6)\operatorname{Hess}_g(\phi Y)+SYg$.
The fibre trace-free Hessian therefore has coefficient
$-\Theta-(q+6)\phi$, giving the first equation. This cancels
the full Hessian terms. For $YM$ the divergence on the base
is $Y\operatorname{div}_qM$ and its fibre component vanishes.
Using $\Gamma^a_{ij}=-U^a g_{ij}$ and
$\Gamma^i_{aj}=U_a\delta^i_j$, the rough Laplacian has mixed
entry $-2(b_*)_a\partial_iY$, fibre entry
$-2Y b_*(U^\sharp)g_{ij}$ and base block
$Y(-\Delta_q M+\mu c^{-2}M+qU\odot b_*)$.
Thus the mixed equation gives $\operatorname{div}_qM=2b_*$.
The fibre curvature term is $2Y(H_c:M)g_{ij}$.
Adding the divergence terms yields
\eqref{eq:baseS}--\eqref{eq:baseM} since
$DU=H_c-U\otimes U$.

The gauge is smooth at the centre of $B$. At $c=0$, in the
notation of \eqref{eq:scalarform}, the coefficients $W/c,T,\psi$
and the original base components are smooth up to the boundary
in the polar pullback by the same angular projection argument
as in Section~\ref{sect:higher}. The gauge formula then gives
bounded $M,\phi$ and bounded first base derivatives. In particular
the apparent division by $c$ in the change of the round trace
is applied to a smooth coefficient vanishing at least linearly.
All boundary fluxes below are $O(c^{q-1})$ or smaller.

If the radial row vanishes then $b_*=0$, so $S=0$.
For the base volume measure one has
\[
 \int_B c^q\left(|d\phi|^2+\frac{\mu}{c^2}\phi^2\right)
 =\int_B c^q\left(|d\phi-j\phi U|^2+
                  j(1+(j-1)K_q)\phi^2\right).
\]
Expand the square and use
$\operatorname{div}_q U=(q-1)c^{-2}-1-|U|^2$.
Since $j\ge2$ and $K_q>0$, testing $S=0$ gives $\phi=0$.
Then \eqref{eq:baseconstraint} makes $YM$ TT on the total
space, and Lemma~\ref{lem:tangential} gives $M=0$.
As before, pairing with the original TT tensor eliminates
the gauge field.

For the quantitative assertion write
$(d^DM)_{abc}=D_a M_{bc}-D_b M_{ac}$ with the exterior norm in
the first two slots. Use $dV_q=c^q\,dV_B$. Commuting derivatives
in the cross term of its square gives
\begin{align*}
 \int |DM|^2\,dV_q=\int\big(
 |d^D M|^2+|\operatorname{div}_qM|^2
 -(\Ric_B-qDU):M^2+\langle\mathring R_BM,M\rangle\big)\,dV_q .
\end{align*}
Indeed transferring $D_a$ in
$D_aM_{bc}D_bM_{ac}$ gives $-(D_a+qU_a)D_bM_{ac}$,
whose commutator produces the two curvatures and $qD_bU_a$.
Here $\Ric_B-qDU=g_B+qU\otimes U$.
Test \eqref{eq:baseM} by $M$ and use
$\operatorname{div}_qM=2b_*$ to obtain
\begin{align*}
 0=\int\big[|d^D M|^2+(\mu/c^2-1)|M|^2
 -\langle\mathring R_BM,M\rangle
 +(q-4)|b_*|^2-2\Theta (H_c+U\otimes U):M\big]\,dV_q .
\end{align*}
The curvature pairing is at most $7\kappa_B|M|^2$ by
diagonalization. Use Lemma~\ref{lem:boundsB},
\eqref{eq:Wnorm}, $|\Theta|\le\sqrt8|M|$ and $|U|\le1/c$.
The integrand is bounded below by
\[
 c^{-2}|M|^2\left\{\mu-631(q+7)-18\sqrt8-2\sqrt8-2\right\}.
\]
Since $20\sqrt8+2<59$ and $M=0$ forces $\phi=0$, the bounds
follow.
\end{proof}

\subsection{The two quaternionic labels}
Use complex representations for counting. Write $(m,n_1;d)$
for the left highest weight $(m,n_1)$ in orthogonal coordinates
($m\ge n_1\ge0$ integers), together with right highest weight
$d\ge0$. Put $l=m-n_1$. Thus the standard left representation
has weight $(1,0)$ and its adjoint has weight $(2,0)$.
For the normalization of Section~\ref{sect:freq}, the two
coordinate weights on the diagonal torus are orthonormal.
The positive roots are $2e_1,2e_2,e_1-e_2,e_1+e_2$, with
half sum $2e_1+e_2$. Thus the usual highest-weight formula
for the Casimir gives
$\chi_{(m,n_1)}=m(m+4)+n_1(n_1+2)$.
Write $V_p$ for the $\Sp(1)$ representation of highest weight $p$.
The two entries of a stabilizer type $(p,r)$ refer in order to
$k,h$ in $(\diag(h,k),h)$ from Section~\ref{analysis}.

\begin{proposition}\label{prop:weights}
In every round degree the only possible quaternionic types of
the kernel have $d=l$ or $d=l\pm2$. The types
\[
 (1,1;2),\qquad (2,0;0),\qquad
 (m,0;m+2)\quad(m\ge1)
\]
do not occur.
\end{proposition}

Restrict the left representation to the two diagonal quaternionic
factors, ordered with $k$ first. The result is
\[
 \bigoplus_{i=0}^{l}\ \bigoplus_{s=0}^{n_1}
        V_{i+s}\boxtimes V_{l-i+s}.
\]
Indeed, if $\chi_b$ is the $\Sp(1)$ character of $V_b$, the
rank-two Weyl character formula gives
\[
 \frac{\chi_{m+1}(z)\chi_{n_1}(w)-
             \chi_{n_1}(z)\chi_{m+1}(w)}
      {\chi_1(z)-\chi_1(w)}.
\]
Multiplication of the proposed sum by the denominator telescopes
to the numerator by $\chi_1\chi_b=\chi_{b+1}+\chi_{b-1}$,
$\chi_{-1}=0$. The right factor now couples $V_{l-i+s}$ to $V_d$.
The Clebsch--Gordan rule gives $|d-l|\le p+r$ and
$d-l\equiv p+r\bmod 2$ for any occurring stabilizer type.

The horizontal and vertical tangent representations are
$(1,1)$ and $(0,2)$, respectively. The possible types for
symmetric two-tensors on the total space, forgetting the round
isotropy, are
\[
 (0,0),\quad (1,1),\quad (0,2),\quad
 (2,2),\quad (0,4),\quad (1,3).
\]
Indeed the trace-free diagonal blocks on $\sph^7$ are $(2,2)$
and $(0,4)$, and the mixed block is $(1,1)\oplus(1,3)$.
The multiplicity of a quaternionic representation in sections
of a given bundle is the multiplicity of the bundle fibre in its
restriction, with summands counted separately. This is the
evaluation correspondence for a homogeneous space.
If $|d-l|=4$, only the last three types can appear, so the tensor
is entirely tangent to $\sph^7$.
Lemma~\ref{lem:tangential} proves the first assertion.

\subsection{Two small representations}
Work over the ball $D$ of Section~\ref{sect:triax} and use
$G=G_t$ on the fibre. The following multiplicities follow
from the displayed restriction by counting $r$ from
$|l-i+s-d|$ to $l-i+s+d$ in steps of two.
\[
\begin{array}{c|ccc}
 &\text{functions}&\text{vectors}&\text{symmetric two-tensors}\\ \hline
 (1,1;2)&0&2&2\\
 (2,0;0)&0&2&1\\
 (m,0;m+2),\ m\ge1&0&1&2
\end{array}
\]
In particular all the orbit fields here are divergence-free
for every $G_t$, and there are no base--base entries. We use
real fields, or real and imaginary parts after complexification.

For $(1,1;2)$ take a trace-free quaternionic Hermitian matrix
$P$ of order two and an imaginary quaternion $e$. Put
$f(u)=\langle Pu,u\rangle$ in the real Euclidean product, and
$Z_e(u)=ue$. The two vector copies are
\[
 Y_1=fZ_e,\qquad Y_2=Pue .
\]
Indeed trace-free Hermitian matrices form the five-dimensional
left type $(1,1)$ by conjugation (the traceless part of the
second exterior power), and $e$ transforms by the right adjoint.
For $G_\rho=g_H+\rho g_V$, $\rho=b^2/a^2$, we have
\[
 \mathcal L_{Y_1}G_\rho=\rho\,df\odot\eta_e,\qquad
 \mathcal L_{Y_2}G_\rho=(\rho-1)\mathcal L_{Y_2}g_V .
\]
Here $\eta_e$ is round dual to $Z_e$ and $Y_2$ is round Killing
by skew-adjointness. For $e=e_1$ the second tensor on
$(X,Z_{e_j})$, $X$ horizontal, is proportional to
$\langle Pu[e_1,e_j],X\rangle$, since
$[Y_2,Z_{e_j}]=Pu[e_1,e_j]$. It vanishes for $j=1$ and can be
nonzero for $j=2$, whereas the first tensor is nonzero for
$j=1$ at a regular point of $f$. Thus the maps are independent
and Lie differentiation onto orbit tensors is invertible.

For $(2,0;0)$ use $P\in\mathfrak{sp}(2)$. The field $Pu$ is
Killing for all $G_t$, whereas its vertical projection
$X=\sum_i\langle Pu,ue_i\rangle Z_{e_i}$ has
\[
 \mathcal L_X G_\rho=\rho\sum_i d\langle Pu,ue_i\rangle
                                  \odot\eta_i .
\]
This map is nonzero, as is seen at the first coordinate vector
by taking $P$ off diagonal and varying $u$ horizontally.
Thus the map onto orbit tensors is surjective with fixed kernel
the left Killing fields.

In each case subtract the Lie derivative of a base-dependent
orbit field to remove the orbit tensor, using the indicated
complement of the kernel. Only $k(A)$ remains, with $A$ a
one-form on $D$ valued in the fixed space of orbit fields.
The polarized formula \eqref{eq:twist} applies to this whole
space with terms $|d_D A|_G^2$ and
$\tfrac12\sum_a|\mathcal L_{A_a}G|^2$. Indeed the trace
condition holds for every field, and the bracket in the
integrability tensor starts in order two.

We detail the endpoint estimates. All coefficient estimates for
fields on $\sph^7$ use the fixed round norm. In a polar frame
the original orbit tensor divided by $a^2$ is bounded with
bounded radial derivative. Its angular coefficients on $D$
are smooth in the noncollapsing directions at the left.
Since $1-\rho=2kt^2+O(t^4)$, the field used in the subtraction
is $O(t^{-2})$ with derivative $O(t^{-3})$ in the first case.
It is bounded with bounded derivative in the second.
The original mixed coefficients, after raising by $G$, are
$O(t^{-1})$ with derivative $O(t^{-2})$. The subtraction changes
these coefficients by an exact differential, so
$A=O(t^{-3})$ and $d_D A=O(t^{-2})$ suffice in both cases.
There is no singularity at the centre of $D$.

Testing with a cutoff times $A$ in the polarized identity gives
a boundary error bounded by a constant times
$t^7t^2 t^{-3}t^{-2}=t^4$ on a strip of width comparable to $t$.
The factors $t^7$ and $t^2$ come from fibre volume and the
field metric. Consequently $d_D A=0$ and every value is Killing.
In the first case $A=0$. In the second it takes values in the
fixed Killing space and is exact on the ball, with primitive
$O(1+|\log t|)$ by radial integration. The original TT tensor
is therefore a Lie derivative with vanishing boundary pairing
by these estimates. This excludes the first two types.

\subsection{A family of vertical fields}
Consider now $(m,0;m+2)$, $m\ge1$. The only vector copy is
vertical for the Hopf map, and the orbit tensors have types
$(0,4)$ and $(1,3)$. For a vector $X$ in this copy,
$\mathcal L_Xg_H=0$ since $g_H$ is pulled back. Split
$\mathcal L_Xg_V=P(X)+Q(X)$ into vertical and mixed blocks.
Vertical divergence on each Hopf fibre is zero since the
orbit divergence vanishes and the round submersion has fixed
fibre volume density in bundle charts.

Both maps are nonzero and hence injective on this representation.
If $P$ vanished, the restrictions to each round three-sphere
would be Killing. Its Killing algebra consists of left and
right translations, with right weights only zero and two,
whereas $d=m+2\ge3$. If $Q$ vanished, $X$ would commute
with all basic horizontal lifts, since their brackets with
$X$ are vertical and are tested by the mixed Lie derivative.
It would commute also with the vertical parts of brackets
of these lifts. Along each fibre those parts are right-invariant
and span its tangent space, by the Hopf curvature formula
$d\eta_i(Z,W)=2\langle Ze_i,W\rangle$ for horizontal vectors.
Their centralizer consists of left-invariant fields of right
weight two, again impossible. These restriction arguments
use equivariance under the right action, which preserves
each fibre.

By the multiplicities above, we may remove the mixed orbit
block by a Lie derivative. What remains is
\[
 h=b^2P(X)+k(A),
\]
where $X$ and the components of $A$ take values in the same
fixed vector copy and vary over $D$. We record the positivity
calculation, since the mixed identity alone would omit an
interaction between $X$ and $A$.

For compactly supported data take the path of orbit metrics
\[
 G_\epsilon=a^2g_H+b^2g_V\exp(\epsilon P(X)^{\sharp_V}),
\]
where the exponential acts on the vertical bundle with indices
raised by $g_V$. Lift a base vector $Z$ as
$Z-\epsilon A(Z)$. The total volume form is fixed. In the
submersion over $D$ the shape in direction $a$, up to sign, is
\[
 L_a(\epsilon)=\tfrac12G_\epsilon^{-1}
      (\partial_a G_\epsilon-\epsilon\mathcal L_{A_a}G_\epsilon).
\]
The horizontal diagonal block is fixed since $A_a$ is vertical.
The vertical block has constant trace in $\epsilon$ by fixed
vertical volume and vanishing vertical divergence. Thus
$\operatorname{tr}(L_a(0)L_a''(0))=0$, and
\[
 2L_a'(0)=G^{-1}b^2\{P(\partial_a X-A_a)-Q(A_a)\}.
\]
As in \eqref{eq:twist}, the integrability and shape terms in
the negative second variation of the total scalar functional
therefore contribute the nonnegative sum
\[
 \int\left[|d_D A|_G^2+\tfrac12\sum_a
 \big\{|P(\partial_a X-A_a)|_{g_V}^2+|b^2Q(A_a)|_G^2\big\}\right] .
\]

The remaining term is the negative second variation of the
integrated intrinsic orbit scalar curvature. Apply the same
submersion formula inside the orbit, for the Hopf map.
The base and connection stay fixed. The fibres have zero mean
curvature throughout since their volume forms are unchanged
and the original horizontal transports preserve them.
Their second fundamental form starts at zero, giving a
nonnegative contribution to the negative second variation.
On each round three-sphere the variation of the fibre metric
is a Lie derivative. The fibre total scalar curvature has zero
second derivative along this path. Indeed the round metric is
critical at fixed volume and the pullback path with the same
velocity has constant functional. Finally the integrability
term is a positive multiple, in the negative second variation,
of the sum of $|P(X)^{\sharp_V}W|^2$ over vertical brackets
$W$ of horizontal frame fields, with the vertical metric.
This follows by differentiating the exponential twice. These
brackets span the vertical bundle, giving strict positivity
for $P(X)\ne0$.

The gauge coefficient removing $Q$ is bounded since $b/a$
stays away from zero, and the maps $P,Q$ are fixed.
The polar estimates give $X=O(1)$,
$d_D X,A=O(t^{-1})$ and $d_D A=O(t^{-2})$ in fixed norms.
Polarize the second variation against a radial cutoff times
$(X,A)$. The derivative of the cutoff only occurs against
$P(d_D X-A)$ and $d_D A$, with the latter paired using
$G=O(t^2)$ on orbit fields. Thus the errors are $O(t^6)$.
All energies vanish in the limit, so $P(X)=Q(A_a)=0$.
Injectivity gives $X=A=0$. Pairing the original TT tensor
with the removed Lie derivative proves vanishing.
This completes Proposition~\ref{prop:weights}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:broken}]
Use Propositions~\ref{prop:enhance} and~\ref{prop:round} for
the two general assertions. For the selected solution apply
Theorem~\ref{thm:left} and Propositions~\ref{prop:cut},
\ref{prop:row} and~\ref{prop:weights}. The numerical degree
bounds hold automatically for $j=0,1$.
\end{proof}

\section{Elimination of the nontrivial left representations}\label{sect:remaining}

We prove Theorem~\ref{thm:full}. Throughout the section the metric
is the one selected in Theorem~\ref{main}. We retain the trace
constraint in every estimate. The divergence constraint is useful
in the reduction but most of the estimates below hold on the
larger space of trace-free tensors.

\subsection{Equivariant boundary problems}
We first record the precise residual test. This also specifies endpoint conditions
without choosing singular gauges. Write $\mathcal H_j$ for the
degree $j$ scalar harmonics of the unit $\sph^q$. Consider only
pairs $(\pi,j)$ with $\pi=(m,n_1;d)$ satisfying all restrictions
in Theorem~\ref{thm:broken}. These are finitely many labels
uniformly in $q$, by the Casimir bound on the fixed left group,
the three possibilities for $d$ and the bound on $j$.
The spaces $\mathcal H_j$ themselves depend on $q$.

Let $L=\Sp(2)\times\Sp(1)\times\OO(q+1)$, allowing a finite
ineffective kernel. Let $L_0$ be the stabilizer of the chosen
principal point on a normal geodesic. Its factors are the two
copies of $\Sp(1)$ from Section~\ref{analysis} and $\OO(q)$.
Use parallel orthonormal frames along the geodesic, which identify
the tangent spaces with a fixed $L_0$-module $V$. Put
\[
 E_{\pi j}=\operatorname{Hom}_{L_0}
   \big(V_\pi\otimes\mathcal H_j,\operatorname{Sym}^2V^*\big).
\]
Complexification is understood. An $L$-equivariant family of
tensors parametrized linearly by $v\in V_\pi\otimes\mathcal H_j$
is recovered uniquely from its values $F(t)v$ on the geodesic,
where $F(t)\in E_{\pi j}$. This follows by translating the
evaluation with the group action. Use Hilbert--Schmidt inner
products on these spaces.

Take $e_0=\partial_t$ and tangent orthonormal vectors $e_i$,
$1\le i\le n-1$. At each $t$ choose $X_i$ in the Lie algebra
of $L$ with fundamental vector $K_i=e_i$ at the point in question.
When computing $\nabla K_i$, hold this generator fixed. With the
action on tensors given by inverse pullback and the parameter
representation denoted by $\varrho$, define
\begin{equation}\label{eq:angular}
 (A_i F)v=-F(d\varrho(X_i)v)+[\nabla K_i,Fv].
\end{equation}
Here we raise one tensor index and use the commutator of
endomorphisms, with $(\nabla K_i)Z=\nabla_Z K_i$.
This is precisely the derivative $\nabla_{e_i}$ of the translated
family, since the infinitesimal action is $-\mathcal L_{K_i}$.
Thus the choice of a lift $X_i$ is immaterial. The radial
derivative in the parallel frames is $F'$.
Write $\omega=a^4 b^3 c^q$. The remaining equations on $(0,T)$ are
\begin{align}
 -\omega^{-1}(\omega F')'+\sum_{i=1}^{n-1} A_i^* A_i F
      -2\mathring R F&=0,\label{eq:mode}\\
 \operatorname{tr} F=0,\qquad
 \iota_{e_0}F'+\sum_{i=1}^{n-1}\iota_{e_i} A_iF&=0 .
 \label{eq:constraints}
\end{align}
Here the adjoints in the first line take values in $E_{\pi j}$,
and insertion and trace act on the symmetric tensor slots.
At the two ends require
\begin{equation}\label{eq:energy}
 \int_0^T\omega\left(|F|^2+|F'|^2+
                     \sum_{i=1}^{n-1}|A_iF|^2\right)\,dt<\infty .
\end{equation}

\begin{proposition}\label{prop:remaining}
The metric of Theorem~\ref{main} is infinitesimally rigid under
arbitrary smooth perturbations at fixed Einstein constant if and
only if every remaining system
\eqref{eq:mode}--\eqref{eq:energy} has zero solution space.
\end{proposition}
\begin{proof}
The kernel is finite dimensional by ellipticity. A nonzero
irreducible summand supplies a nonzero equivariant family by
Theorem~\ref{thm:broken}.
For a regular compactly supported test family, sum the weak
Einstein operator pairing over an orthonormal parameter basis.
The resulting integrand is constant along each orbit. Integrating
over it yields the measure $\omega\,dt$ up to a constant. The
radial and angular terms are precisely those of \eqref{eq:mode}
by \eqref{eq:angular}. The TT conditions give
\eqref{eq:constraints} and smoothness gives \eqref{eq:energy}.

Conversely, translating a solution gives a TT family on the
regular part. Its Einstein operator is equivariant, so testing
against equivariant families suffices, by averaging tests over
$L$ in the space of parameter-linear families. Thus the equation
holds on the regular part. Cut off at distance $\epsilon$ from
each singular orbit, with the cutoff equal to one beyond
$2\epsilon$ and gradient bounded by $C/\epsilon$. The squared
$L^2$ norm of its gradient is $O(\epsilon^6+\epsilon^{q-1})$,
since the normal dimensions are eight and $q+1$.
Condition \eqref{eq:energy} and Cauchy--Schwarz first identify
the interior covariant derivative as the global weak derivative
and then allow passage to the limit in the weak equation. The
trace and divergence constraints persist. Elliptic regularity
now gives a smooth global TT family. A nonzero family supplies
a nonzero real kernel element by taking a real or imaginary part.
\end{proof}

\subsection{A pointwise estimate for large left weights}
\label{sect:highleft}

\begin{proposition}\label{prop:highleft}
For the selected solutions every nonzero component of the
infinitesimal Einstein kernel satisfies
\[
            \chi=m(m+4)+n_1(n_1+2)<32 .
\]
In particular \(m\le3\), and for \(m=3\) only \(n_1=0,1,2\)
need be considered.  This estimate does not use a restriction on
the right weight or the round degree.
\end{proposition}

\stephead{Separating the left Casimir}
Work at one regular level and use parallel orthonormal frames.
Write \(T,H,V,F\) for the radial, horizontal, vertical and round
summands, respectively. Put
\[
 X=a',\quad Y=b',\quad r=b^2/a^2,\quad C=\sqrt r X-Y,\quad
 p=a^2,\quad E=1/q.
\]
In particular \(X,Y\) are dimensionless.  At \(u=(1,0)\) take
the four horizontal generators
\(\left(\begin{smallmatrix}0&-\bar e\\e&0\end{smallmatrix}\right)\)
and the three vertical generators \(\diag(e_i,0)\), for a real
orthonormal basis \(e\) of \(\HH\) and imaginary units \(e_i\).
Their squared lengths in \(Q\) are two and one.  The orbit
derivatives, multiplied by \(a\) or \(b\), are given by the
infinitesimal action in the parameter representation plus the
action of the following skew maps on the tensor slots. We use the
dual parameter representation in \eqref{eq:angular}, so the two
actions appear with a plus sign. The slot maps are
\[
 \begin{array}{c|ccc}
       &T&H&V\\ \hline
 S_e& Xe&\text{negative adjoint}& V_i\mapsto\sqrt r J_i e\\
 S_i& YV_i &(r-1)J_i& V_j\mapsto-Y\delta_{ij}T+
                                  \sum_k\epsilon_{ijk}V_k .
 \end{array}
\]
Here \(T\) in an entry denotes the unit radial vector, \(V_i\)
are vertical unit vectors, and the maps vanish on \(F\).
Indeed the orbit correction is the covariant derivative of
the fundamental field.  For the horizontal generator its
derivative on \(V_i\) follows by commuting with the right
fields \(ue_i\).  For the vertical generator subtract \(ue_i\)
from its field at \(u\).  The difference vanishes there with
linear action \(-J_i\) on \(H\) and \(2e_i\times\) on \(V\).
Adding back the derivative of \(ue_i\) gives the displayed
formula.  The entries in the radial row come from the shape
operator.

Let \(\mathcal S_H,\mathcal S_V\) denote the sums of the
squared norms of these actions on a tensor \(M\), over the four
and three generators.  Thus the action of a skew matrix is a
commutator on symmetric endomorphisms.  Write \(\mathcal C_K\)
for the Casimir quadratic form of the lower diagonal
\(\Sp(1)\) on the slots.  For any \(0<u<1,\ 2ur<1\), set
\[
                  A=\frac1{2(1-u)},\qquad B=\frac1{1-2ur}.
\]
Young's inequality
\(|P+S|^2\ge v|P|^2-v|S|^2/(1-v)\)
with \(v=u,2ur\) for the two sets of generators respectively
shows, on summing over a parameter basis, that \(a^2\) times
the seven angular derivative squares bounds below
\[
 2u\big(\chi |M|^2-\mathcal C_K(M)
                         -A\mathcal S_H(M)-B\mathcal S_V(M)\big).
\]
Here and below quadratic forms on the evaluation tensor are
summed over that basis. To see the factor $2u$, the weighted
squares of the parameter actions have coefficients $u$ on
the four horizontal generators and $2u$ on the upper three
diagonal ones. Adding the lower three with coefficient $2u$
would give $2u$ times the left Casimir.  Indeed the three missing diagonal
generators fix the chosen point, so their parameter action is
the negative slot action. It therefore suffices on the
trace-free subspace to verify positivity of
\begin{equation}\label{eq:highleftform}
 32|M|^2-\mathcal C_K(M)-A\mathcal S_H(M)-B\mathcal S_V(M)
                         -a^2\langle\mathring RM,M\rangle/u .
\end{equation}
Radial and round derivative squares can then be discarded.

\stephead{Matrices of order at most three}
Use \(t_h,t_v,h_h,v_v,h_v,t_f,h_f,v_f\) for \(a^2\) times
the sectional curvatures of the indicated types, with lower-case
indices corresponding to the four summands.  Write
\(f_f=E(p-4h_f-3v_f-t_f)\), equivalently
\(Ep-E(4h_f+3v_f+t_f)\), for \(a^2(q-1)K_q/q\).
We calculate the following forms first on real symmetric
tensors. Their Hermitian extensions are the sums of the same
quadratic forms on real and imaginary parts.
For convenience put \(b_0=1-r\). On scalar blocks
\(M=\diag(t,h I_4,v I_3,-E s I_q)\), \(s=t+4h+3v\),
the required form is
\begin{align*}
 &32(t^2+4h^2+3v^2+Es^2)-8AX^2(t-h)^2
       -24Ar(v-h)^2-6BY^2(t-v)^2\\
 &\quad-u^{-1}\big\{8t_h\,t h+6t_v\,t v+12h_h\,h^2+6v_v\,v^2+24h_v\,h v
  +f_fs^2-2s(t_ft+4h_fh+3v_fv)\big\}.
\end{align*}
The next table lists the four coefficients to be subtracted
from \(32\), per unit squared norm.  Multiply its columns by
\(1,A,B,1/u\), respectively, before adding.
\[
\begin{array}{c|cccc}
 &\mathcal C_K&\mathcal S_H&\mathcal S_V&a^2\mathring R\\ \hline
 (HH)_0&8&2X^2+6r&8b_0^2&-h_h\\
 (VV)_0&0&8r&6+2Y^2&-v_v\\
 TV&0&4(X^2+r)&2+6Y^2&-t_v\\
 (HV)_0&3&X^2+11r&3b_0^2+2+Y^2+2b_0&-h_v-3b_0\\
 TF&0&4X^2&3Y^2&-t_f\\
 HF&3&X^2+3r&3b_0^2&-h_f\\
 VF&0&4r&2+Y^2&-v_f
\end{array}
\]
The trace-free \(FF\) block is immediate from \(K_q>0\).
In the table \((HV)_0\) denotes the kernel of
\(P_i=M(\cdot,V_i)|_H\mapsto Z=\sum J_iP_i\).
On the complementary mixed block use the pair
\((M(T,\cdot)|_H,Z/\sqrt3)\), identifying forms with vectors.
After removing the common norm factor two, the four matrices
to subtract with the same multipliers are
\begin{align*}
 &3I_2,\qquad
 \begin{pmatrix}
 7X^2+3r&2\sqrt{3r}X\\2\sqrt{3r}X&X^2+5r
 \end{pmatrix},\\
 &\begin{pmatrix}
 3Y^2+3b_0^2&-2\sqrt3 b_0 Y\\
 -2\sqrt3 b_0 Y&3b_0^2+2+Y^2-4b_0
 \end{pmatrix},\qquad
 \begin{pmatrix}
 -t_h&-3\sqrt3 C\\-3\sqrt3 C&6b_0-h_v
 \end{pmatrix}.
\end{align*}

For verification of these entries use
\(\|[S,M]\|^2=-2\operatorname{tr}(S^2M^2)+
2\operatorname{tr}(SMSM)\).
The negatives of the two sums of squared generators on
\(T,H,V\) have diagonal coefficients
\((4X^2,X^2+3r,4r)\) and \((3Y^2,3b_0^2,2+Y^2)\).
In the mixed entries one uses
\[
 \sum_{ij}\langle J_iP_j,J_jP_i\rangle=2\sum_i|P_i|^2-|Z|^2,
 \qquad \sum_{ijk}\epsilon_{ijk}\langle J_iP_j,P_k\rangle
                       =\sum_i|P_i|^2-|Z|^2 .
\]
For the curvature terms use Gauss and the mixed action in
Lemma~\ref{lem:tangential}.  Codazzi gives the \(TH\) output
\(-3CZ\) from the \(HV\) input, in the scaled curvature action:
the terms with the two orders of the mixed indices contribute
\(-CZ\) and \(-2CZ\), since
\(a^2(\nabla_W L_7)V_i=-C J_iW\) for horizontal unit \(W\).
This also accounts for the transpose entry.  The other entries
follow from the sectional curvatures by polarization.

We check these scalar, two by two and three by three inequalities
on the enclosures in Section~\ref{sect:orbitboxes}. On a box
with ratio upper bound $r_+$ choose $u=1/4$ for $r_+\ge9/10$,
$u=1/3$ for $3/5\le r_+<9/10$, and $u=1/2$ otherwise.
The test includes $2ur_+<1$. In squaring the off-diagonal entry
of the two by two matrix, first collect the coefficients of
$\sqrt r X$ and $Y$. All the leading pivots are strictly positive.
This proves \eqref{eq:highleftform}. Integration against an
equivariant kernel family, using \eqref{eq:mode}, proves
Proposition~\ref{prop:highleft}.

\subsection{Orbit forms for the nineteen small labels}
\label{sect:orbitforms}

By Proposition~\ref{prop:weights} it suffices to take
\begin{equation}\label{eq:labels19}
 1\le m\le3,\quad 0\le n_1\le\min(m,2),\quad
 d\in\{l-2,l,l+2\}\cap\mathbb Z_{\ge0},\quad l=m-n_1 .
\end{equation}
This list has nineteen labels. We keep even those excluded by
the last assertion of Proposition~\ref{prop:weights}. In this
way the calculation only requires the bound $|d-l|\le2$ and
the parity condition from that proposition.

\stephead{Evaluation on the seven-sphere}
Put $D=T\oplus H\oplus V$ for the eight base directions and
let $U_{m,n_1}$ be the complex left module of this highest weight.
First take the left action alone. Its stabilizer at $(1,0)$ is
$K=\{\diag(1,k)\}$. Using the dual of the left parameter module
as $U_{m,n_1}$, the evaluation space for base symmetric tensors is
\[
        (U_{m,n_1}\otimes\operatorname{Sym}^2 D_{\C})^K .
\]
Indeed the action is transitive and the left modules are self-dual.
The right action on this space is obtained by the simultaneous
stabilizer $(\diag(h,1),h)$. It acts on the first factor through
$\diag(h,1)$ and on the slots by
$(T,H,V)\mapsto(T,H\bar h,hV\bar h)$. Select the vectors of
highest weight $d$ for this action. This selects one column
per copy of the right representation, even for $d=0$.
The same prescription applies to base vectors. Equivariant
pairings computed by summing over a left parameter basis and
integrating over the orbit are invariant under the right action.
By Schur's lemma their restrictions to the highest weight
spaces give the forms on multiplicities, up to a common positive
factor. Equivalently one may sum over the whole right parameter
basis and divide by $d+1$.

Write $\pi$ for the infinitesimal representation on the first
factor and $S^{[k]}$ for the induced action on $k$ slots.
Use $G_e$ and $W_i$ for the horizontal and upper diagonal
generators in Section~\ref{sect:highleft}. Define
\[
 \mathcal D_e=\pi(G_e)+S_e^{[k]},\qquad
 \mathcal D_i=\pi(W_i)+S_i^{[k]}.
\]
These are \eqref{eq:angular} with scales $a,b$ on this orbit.
Below, inner products include the left parameter sum.
All the matrices are Hermitian and inequalities are in the
sense of quadratic forms.

\stephead{Base and mixed entries}
Take a scalar harmonic $\mathcal Y$ of unit $L^2$ norm on
the unit round sphere, with $\mu=j(j+q-1)$. In parallel
orthonormal frames write the base entry in \eqref{eq:scalarform}
as $B\mathcal Y$. The scalar part of the round entry is
$-E\operatorname{tr}(B)\mathcal Y I_q$. Write the mixed entry
as $k\otimes d_\gamma\mathcal Y/\sqrt\mu$ when $j>0$,
using the components of the differential in a unit
$\gamma$-frame. Its contribution to the squared norm after
integration is $2|k|^2$. There is no such entry for $j=0$.
The trace-free round entry is left unrestricted. The formulas
hold for sums over an orthonormal basis of harmonics by
orthogonality of the functions and their differentials.

Define $N(B)=|B|^2+E|\operatorname{tr}B|^2$ and
$\widehat B=B\oplus(-E\operatorname{tr}(B)I_q)$. Put
\begin{align}
 M(B)&=\sum_e N(\mathcal D_e B)+r^{-1}\sum_i N(\mathcal D_i B)
     -2p\langle\mathring R\widehat B,\widehat B\rangle ,
       \label{eq:smallmat}\\
 A(k)&=\sum_e|\mathcal D_e k|^2+r^{-1}\sum_i|\mathcal D_i k|^2
      +2(t_f|k_T|^2+h_f|k_H|^2+v_f|k_V|^2).
       \label{eq:smallvec}
\end{align}
For clarity the curvature pairing in \eqref{eq:smallmat}
can be computed as follows. Put $s_I=\operatorname{tr}\widehat
B_{II}$ and let $\kappa_{IJ}$ be the scaled sectional
curvature, with $\kappa_{TT}=0$ and $\kappa_{FF}=pK_q$.
Sum over ordered pairs in $\{T,H,V,F\}$. With $P_i,Z$ as in
the mixed block calculation above, one obtains
\begin{align*}
 p\langle\mathring R\widehat B,\widehat B\rangle
 &=\sum_{I,J}\kappa_{IJ}
   \left(\Real\langle s_I,s_J\rangle-|\widehat B_{IJ}|^2\right)\\
 &\quad+6(1-r)\left(|Z|^2-\sum_i|P_i|^2\right)
          -12C\Real\langle B_{TH},Z\rangle .
\end{align*}
In particular the $FF$ term equals $f_f|\operatorname{tr} B|^2$.

The seven derivatives preserve the block splitting into
$\widehat B$, mixed entries and the trace-free round block.
The same holds for the curvature pairing on trace-free tensors,
by the warped product formulas. Thus after scaling by $p$ the
first two contributions from these derivatives and curvature are
$M(B)$ and $2A(k)$. The last contribution is nonnegative and
bounds the squared norm of the trace-free round block times
$2pK_q>0$. We also have
\begin{equation}\label{eq:tfcheck}
             t_f\ge0,\qquad h_f>0,\qquad v_f>0\qquad(0<t<T).
\end{equation}
The first inequality is checked on the boxes below, either
directly or by $p\ge4t_h+3t_v$, using the radial Einstein
equation $t_f=E(p-4t_h-3t_v)$. The last two follow from
$h_f=-pxL$, $v_f=-pyL$ and monotonicity. In particular $A\ge0$.
The radial derivative contributes at least $N(B')$ before
scaling. We will sometimes use additional round derivative
squares, which are always nonnegative.

\stephead{A radial identity}
For a bounded piecewise $C^1$ continuous real function $\sigma(p)$
used below, set
\[
 S=-\sigma(p)x,\qquad
 D_\sigma=\sigma(p)(12-6r-p)
              +(2p\,\partial_p\sigma-\sigma^2)X^2 .
\]
For any constant squared Hermitian norm $N$ on coefficients,
\begin{equation}\label{eq:radshift}
 \int_0^T\omega N(B')\,dt
 =\int_0^T\omega\big\{N(B'-SB)+p^{-1}D_\sigma N(B)\big\}\,dt .
\end{equation}
Indeed $-p(S'+HS+S^2)=D_\sigma$ by \eqref{ein}. The boundary
term $\omega S N(B)$ tends to zero at both ends by smoothness
and the polar expansions. We apply the identity to smooth
families, which suffice by Proposition~\ref{prop:remaining}.

\begin{lemma}\label{lem:seventeen}
For every label in \eqref{eq:labels19} except $(1,0;1)$ and
$(1,1;0)$, the kernel vanishes in all round degrees.
\end{lemma}
\begin{proof}
Take $\sigma=1/(10(1+p))$ for $(2,0;2)$ and $\sigma=0$
otherwise. For these seventeen labels the tests of
Section~\ref{sect:matrixcheck} give
\[
                          M+D_\sigma N>0 .
\]
Apply \eqref{eq:radshift} and discard the round derivative
squares. Equations \eqref{eq:smallmat}--\eqref{eq:tfcheck}
show that equality in the integrated energy requires $B=0$
and vanishing of the trace-free round entry. In positive degree
the round derivative of the base block of the full tensor then
has components $-L\,\mathcal T k\, (d_\gamma\mathcal Y)_i/\sqrt\mu$,
where $\mathcal T k=dt\otimes k+k\otimes dt$.
This follows from $\nabla_{e_i}\partial_t=L e_i$ for round
unit vectors. These discarded squares must vanish too.
Since $L<0$ in the interior and $\mathcal T$ is injective,
$k=0$. This argument will also apply to the two exceptional labels
once $B$ has been eliminated.
\end{proof}

\subsection{An index argument in round degree zero}
\label{sect:scalarindex}

We explain how a rank-one correction of the angular matrix can
exclude a kernel even when the uncorrected matrix is indefinite.
Throughout this argument $j=0$, and the quaternionic label is
one of
\[
                         (1,0;1),\qquad (1,1;0).
\]
We use the Einstein operator $\mathcal P=\nabla^*\nabla-2\mathring R$
on \emph{all} trace-free symmetric tensors of the given type.
It agrees with \eqref{eq:fullE} on TT tensors. We do not impose
the divergence constraint in the index estimate.

\stephead{Multiplicity and the quadratic form}
Let $V$ be the irreducible complex module of the given label for
$G=\Sp(2)\times\Sp(1)$. Work on the complex multiplicity space
\[
 \operatorname{Hom}_{G}\big(V,
     C^\infty(\operatorname{Sym}^2_0 T^*\sph^n\otimes\mathbb C)
           ^{\OO(q+1)}\big).
\]
The inner product of two maps is obtained by summing the Hermitian
$L^2$ pairings of their values on an orthonormal basis of $V$.
The same convention applies to the quadratic form of $\mathcal P$.
On a regular slice use parallel orthonormal frames along the normal
geodesic.  In degree zero the round block is determined by the
trace on the eight-dimensional base, and there are no mixed entries
with a round argument. Evaluation at the principal point therefore
identifies a map with a column $h(t)$ in a fixed finite-dimensional
space of intertwiners. In particular differentiation along the
normal geodesic is ordinary differentiation of this column.

Let $N$ be the constant positive definite Hermitian matrix of the
pointwise norm in these coordinates, including the round block.
Use $M(t)$ from \eqref{eq:smallmat} and identify $h$ with its
base coefficient column. The omitted
derivatives with a round argument contribute nonnegative squares.
With $\omega=a^4b^3c^q$, the Einstein quadratic form, divided by
the fixed angular volume factor, thus satisfies
\begin{equation}\label{eq:indexenergy}
 \mathfrak e(h)\ \ge\
 \int_0^T\omega\left(h'^*Nh'+a^{-2}h^*Mh\right)\,dt .
\end{equation}
It is important here that one column describes an equivariant
family. A condition of complex codimension one on its coefficients
is a single condition on the multiplicity space, irrespective of
the dimension of $V$.

\stephead{A weighted one-dimensional estimate}
Put
\[
 ds=dt/a,\qquad W=\omega/a,\qquad
 P=(\log W)_s=a(H-x),\qquad x=a'/a .
\]
The interval in $s$ is $(-\infty,s_T)$ with $s_T$ finite.
We will use a positive constant $\lambda_*$ for which
\begin{equation}\label{eq:indexP}
                  P^2/4-P_s/2\ \ge\ \lambda_* .
\end{equation}
If $g$ is a complex scalar coefficient with $g,g_t$ bounded at
both ends and $\int Wg\,ds=0$, then
\begin{equation}\label{eq:indexpoincare}
                 \int W|g_s|^2\,ds\ge\lambda_*\int W|g|^2\,ds .
\end{equation}
Indeed set $A(s)=\int_{-\infty}^s Wg\,ds$ and $v=A/\sqrt W$.
At the left end $W$ has order $t^6$, $P=6+O(t^2)$ and
$A=O(t^6)$. At the right end put $\delta=s_T-s$. Then $W$ has
order $\delta^q$ and $P=-q/\delta+O(\delta)$. By the zero mean
condition $A=O(\delta^{q+1})$ there. In particular both
$P|v|^2$ and $A\overline g$ tend to zero at each end.
Using $v_s+Pv/2=\sqrt Wg$ gives
\begin{align*}
 \int W|g|^2\,ds
 &=\int\left(|v_s|^2+(P^2/4-P_s/2)|v|^2\right)\,ds
 \ \ge\ \lambda_*\int |v|^2\,ds ,\\
 \int W|g|^2\,ds
 &=-\int A\overline{g_s}\,ds
 \ \le\ \left(\int|v|^2\,ds\right)^{1/2}
         \left(\int W|g_s|^2\,ds\right)^{1/2}.
\end{align*}
This proves \eqref{eq:indexpoincare}. All the coefficient functions
used below have the stated endpoint bounds by smoothness along
the geodesic in parallel frames.

We verify \eqref{eq:indexP} with $\lambda_*=42/5$.
Direct differentiation using \eqref{ein}, with $\zeta=-qaL$,
gives
\begin{equation}\label{eq:conjP}
 \frac{P^2}4-\frac{P_s}2
 =\frac{(X+3Y/\sqrt r-\zeta)^2}4+
      \frac{X^2}2+\frac{3Y^2}{2r}+6-3r+\frac{E\zeta^2}2 .
\end{equation}
We check this bound on the regular pieces. On the cap,
$X+3Y/\sqrt r-\zeta=aH-3X\le-8a$ and the tests give $p\ge10$,
so the first term alone suffices.

\begin{proposition}\label{prop:scalarindex}
In round degree zero neither $(1,0;1)$ nor $(1,1;0)$ occurs
in the TT kernel.
\end{proposition}
\begin{proof}
For each label use the following real column $u$ in the exact
basis of Section~\ref{sect:matrixcheck}, respectively,
\[
 (30,45,-70,-71,-13,-100)^{\mathsf T},\qquad
 (-24,81,-100,-39,57)^{\mathsf T}.
\]
Write $\Pi=uu^*N/(u^*Nu)$ for orthogonal projection onto its span.
The trace of this column vanishes, so $Nu$ is independent of $E$.
Set
\[
 \sigma_\perp=-\tfrac14(1-18/p)_+^2,\qquad
 R_\perp=\min(6,D_{\sigma_\perp}).
\]
We use the strict matrix inequality, verified in
Section~\ref{sect:matrixcheck},
\begin{equation}\label{eq:indexmatrix}
 M+\lambda_* N\Pi+R_\perp N(I-\Pi)>0\qquad(0<t<T).
\end{equation}
Impose the one complex linear condition
\[
      \int Wg\,ds=0,\qquad g=\frac{u^*Nh}{\sqrt{u^*Nu}} .
\]
Since $N(\Pi h_s)=|g_s|^2$, apply \eqref{eq:indexpoincare}
to the projected part of the derivative energy. On the orthogonal
complement apply \eqref{eq:radshift} with $\sigma_\perp$.
The projection is independent of $t$. Using
$W\,ds=(\omega/p)\,dt$, we obtain
\[
 \mathfrak e(h)\ge
 \int W h^*\left(M+\lambda_* N\Pi+R_\perp N(I-\Pi)\right)h\,ds .
\]
This is strictly positive for every nonzero map satisfying the
condition. It follows that any complex subspace of the multiplicity
space on which the form is nonpositive has dimension at most one.

We now produce a strictly negative direction in this same space.
In the next computations write $\rho=r=b^2/a^2$. The additional
scalar test $X^2\ge3\rho-2$ is verified on the boxes below.
There is a single copy of the given representation on functions
on the seven-sphere, by the stabilizer restriction in
Proposition~\ref{prop:weights}. For $(1,0;1)$ take a coordinate
function $Y$ of $u\in\sph^7\subset\HH^2$. For $(1,1;0)$ take
$Y(u)=\langle Bu,u\rangle$ for a trace-free quaternionic Hermitian
matrix $B$. These are round spherical harmonics of degrees one
and two, respectively. On a Hopf fibre the former is linear
and the latter is constant. Thus the positive Laplacian of
$G_t$ has eigenvalue $4/a^2+3/b^2$ or $16/a^2$, respectively,
as follows by splitting the round Laplacian along the totally
geodesic fibres. Write $\Delta=\nabla^*\nabla$ on functions
on the total sphere, with nonnegative sign. For $f=\psi(t)Y$
one has $\Delta f=(-\psi''-H\psi'+\lambda_{G_t}\psi)Y$.
Substitution from \eqref{ein} gives
\begin{align*}
 (\Delta-2)(b^2Y)
 &=\rho\left(4-\rho^{-1}-8\rho-4(b')^2/\rho\right)Y
       &&\text{for }(1,0;1),\\
 (\Delta-2)(a^2Y)
 &=\left(-8+12\rho-4(a')^2\right)Y
       &&\text{for }(1,1;0).
\end{align*}
The first coefficient is strictly negative since
$\rho^{-1}+8\rho\ge 2\sqrt8$. The second is nonpositive and is
strictly negative on an open interval since $\rho<2/3$ near
the right end by Lemma~\ref{cap:ratio}. Both tests are admissible in the form domain.
In particular $b^2Y$ in the first case need not be smooth at
the left orbit. Each test is $O(t^2)$ there with gradient $O(t)$,
and both extend smoothly at the right orbit by the even polar
expansions. Integration by parts on the regular interval has
zero limiting flux. Equivalently one may use radial cutoffs
converging in $H^1$. Thus the Rayleigh quotient is strictly
below two in either case.

The scalar Laplacian commutes with the compact group action and
has discrete spectrum on the closed manifold. Its lowest eigenvalue
$\lambda$ in this type and round degree satisfies $0<\lambda<2$,
since constants have trivial type. Choose an equivariant family
of eigenfunctions in that eigenspace, with a nonzero member
$f=\psi(t)Y$. Its trace-free Hessian
\[
                  k_f=\operatorname{Hess} f+\frac{\lambda}{n}fg
\]
is nonzero. Indeed for $(1,0;1)$ the mixed radial and orbit
entries of the Hessian are $(\psi'-x\psi)d_HY$ and
$(\psi'-y\psi)d_VY$, where $y=b'/b$. Both angular differentials
are nonzero as sections, and $x>y$. For $(1,1;0)$ use a horizontal
vector $X$ and $Z_i(u)=ue_i$. As $Z_iY=0$ and
$\nabla_X Z_i=\rho Xe_i$, the mixed entry is
$-\rho\psi\,dY(Xe_i)$. This cannot vanish identically for a
nonconstant basic $Y$ and nonzero $\psi$.
In particular the integrated Bochner identity
\[
 \|k_f\|_{L^2}^2
 =\lambda\left((n-1)\lambda/n-1\right)\|f\|_{L^2}^2
\]
excludes the exceptional value $\lambda=n/(n-1)$.
The divergence of $k_f$ is
$(1-(n-1)\lambda/n)\,df$ in the positive divergence convention,
so this direction is not TT.

On an Einstein manifold with $\Ric=g$ one has
$\mathcal P k_f=(\lambda-2)k_f$.
For example, commuting the derivatives in the Hessian gives
$(\nabla^*\nabla-2\mathring R+2)\operatorname{Hess} f
=\operatorname{Hess}(\Delta f)$ since $\nabla\Ric=0$,
and $\mathring R g=g$ gives the same commutation on the
trace part. The equivariant map $f\mapsto k_f$ on the chosen
copy therefore produces a strictly negative direction.
If a nonzero TT kernel map also existed, self-adjointness
would make the form nonpositive on their complex two-dimensional
span, contradicting the dimension bound. This proves the claim.
\end{proof}

\subsection{The two exceptional labels in every positive round degree}
\label{sect:posround}

The estimates for $j=0$ use the presence of a negative
direction, which would give no index information in a different
round representation. We instead retain particular components
of the covariant derivative along the round factor.

\begin{lemma}\label{lem:posround}
For $j\ge1$ the TT kernel contains neither $(1,0;1)$ nor $(1,1;0)$.
\end{lemma}
\begin{proof}
Set
\[
 U=\sqrt{\mu}\,a/c,\qquad Z_0=aL,\qquad z=Z_0 k/U .
\]
In $a\nabla_{e_i}h$ for a round unit vector $e_i$, the base-base
entry is
\[
 \big(U B-Z_0\mathcal T k\big)(d_\gamma\mathcal Y)_i/\sqrt\mu .
\]
In fact the two connection terms arise by differentiating the
two base arguments, and only the radial argument has a round
derivative with a round component. Since the derivative of the
total trace vanishes, its round-round trace is minus its base
trace. The squared norm of the round-round part therefore
dominates $E$ times the squared base trace. After integration
on the unit sphere and summation in $i$ we obtain the lower
bound $U^2 N(B-\mathcal T z)$. In addition, the seven directions
and curvature contribute $M(B)+2U^2 A(z)/Z_0^2$, apart from
the nonnegative trace-free round term.

Use any nonnegative lower bounds
\[
 \eta\le D_0=\frac{qp}{c^2},\qquad
 \beta_0\le D_0/Z_0^2=\frac{q}{(c')^2}.
\]
Indeed $\mu\ge q$ in every degree under consideration.
The bounds are computed from
\begin{align}
 F_0&= \frac{p-4h_f-3v_f-t_f}{1-E}
           =qpK_q>0,\nonumber\\
 D_0&=F_0+E\zeta^2=F_0+\frac{h_f^2}{EX^2},\qquad
 D_0/Z_0^2=q+F_0 X^2/h_f^2 .\label{eq:etaform}
\end{align}
Here $h_f=-XZ_0$. All divisions in these identities are on
the regular orbit interval. Choose $\sigma$ as follows.
For $2\le q\le31$ put
$\sigma=(a_0+a_1 v+a_3 v^3)/1000$ with $v=p/10$, using the
integer coefficients
\[
\begin{array}{c|rrrrrrr}
 q&2&3&4&5&6\text{--}8&9\text{--}16&17\text{--}31\\ \hline
 a_0&1150&1180&1190&1190&1190&1190&1200\\
 a_1&180&250&250&220&160&100&0\\
 a_3&540&340&215&145&50&1&0
\end{array}
\]
For all $q\ge32$ put
\[
 \sigma=\frac{137-49p/(4+p)}{100(1+(p/135)^2)} .
\]
These choices depend only on the dimension and the radial
variable. Applying \eqref{eq:radshift}, we are left with a
quadratic form integrated against $(\omega/p)\,dt$.
Section~\ref{sect:matrixcheck} verifies
\begin{equation}\label{eq:posmatrix}
 M(B)+D_\sigma N(B)+\eta N(B-\mathcal T z)+2\beta_0 A(z)>0
 \quad\text{if } B\ne0
\end{equation}
for all $z$, with bounds $\eta,\beta_0$ constant on each
subrectangle. Hence the integrated equation forces $B=0$.
Returning to the original energy with $B=0$, all the terms
are nonnegative by \eqref{eq:tfcheck}. Vanishing of the round
derivatives and of the trace-free round part eliminates the
other entries as in Lemma~\ref{lem:seventeen}.
\end{proof}

\subsection{Construction and verification of the small matrices}
\label{sect:matrixcheck}

We give the precise finite tests. They use neither a numerical
eigenvalue decision nor a truncation in round degree. The
reference implementation is in \texttt{orbit.py},
\texttt{angles.py} and \texttt{positive.py}. Details of the
enclosures for the coefficients follow in
Section~\ref{sect:orbitboxes}.

\stephead{An exact basis}
Write $\mathrm i=\sqrt{-1}$ for the complex unit. For the
defining module $\C^4$, use two by two quaternionic matrices
with the quaternion units represented by
\[
 Q_1=\diag(\mathrm i,-\mathrm i),\qquad
 Q_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad Q_3=Q_1Q_2 .
\]
Use also the complexification of the real five-dimensional
module of matrices
$\left(\begin{smallmatrix}s&\bar z\\ z&-s\end{smallmatrix}\right)$
with action by conjugation and norm $s^2+|z|^2$.
On this module the upper and lower diagonal generators act
on $z$ by $-J_i$ and left multiplication by $e_i$, respectively.
The horizontal generator $G_e$ sends $(s,z)$ to
$(-2\langle e,z\rangle,2se)$. Real maps are extended complex
linearly. In
\[
 \operatorname{Sym}^{l}\C^4\otimes\operatorname{Sym}^{n_1}\C^5
\]
select the Casimir eigenvalue $\chi$. The two highest weights
are $(1,0),(1,1)$, as seen on the diagonal torus. The sum of
the highest weights of the factors occurs once. Any other
dominant weight is strictly smaller in dominance order and
has strictly smaller Casimir, by the positive pairing of
a nonzero sum of simple roots with the sum of the two dominant
weights plus twice the Weyl vector. Thus this selection is
exactly $U_{m,n_1}$. Explicitly twice the Casimir is the
negative sum of the four horizontal generator squares and
twice the negatives of the six diagonal generator squares.

Use the displayed defining basis on $\C^4$ and the following
ordered bases on quaternionic and imaginary quaternionic
coordinates, respectively,
\[
 (1-\mathrm i e_1,1+\mathrm i e_1,e_2-\mathrm i e_3,e_2+\mathrm i e_3),
 \qquad
 (\mathrm i e_1,e_2-\mathrm i e_3,e_2+\mathrm i e_3).
\]
Put the scalar coordinate first in the five-dimensional module
and order the base slots as $T,H,V$. Symmetric powers use weakly
increasing words in lexicographic order. A word of degree $b$
denotes the averaged symmetric product, with squared norm
$\prod_j w_j^{k_j} k_j!/b!$ where $k_j$ are multiplicities
and $w_j$ the squared lengths of the basis vectors. We suppress
the common factors $1/l!$ and $1/n_1!$ in the parameter inner
product. On the two base slots the word $ij$ denotes
$v_i\otimes v_j+v_j\otimes v_i$, also when $i=j$.

Use product order with the base word varying fastest. In the
space of total weights $(d,0)$ for the simultaneous upper and
lower actions, solve the Casimir equation on the parameter
factor and the two highest weight equations. In each copy of
$\mathfrak{sp}(1)$ the weight operator is the first generator
divided by $\mathrm i$ and the raising operator is the second
minus $\mathrm i$ times the third, including the slot action.
Weight zero killed by the lower raising operator gives precisely
$K$-invariance. After removal of common imaginary factors the
system is rational. Use reduced row echelon form with free
variables taken successively in increasing order, giving one
the value one and the others zero. Clear denominators by a
positive factor and divide by the positive common divisor of
each resulting column. In the two exceptional labels the
dimensions are six and five, respectively. The columns $u$
in Proposition~\ref{prop:scalarindex} refer to this order.

Compute \eqref{eq:smallmat} by the indicated actions on each
letter, adding the results and using the word norms for the
Gram matrices. For vectors use the independent pivot columns
of $B\mapsto B(T,\cdot)$ applied to this same basis. This
map is onto on each multiplicity space since the equivariant
map $z\mapsto\mathcal T z-z_T\,dt^2$ is a right inverse.
The vector dimensions are three and two, respectively.
In forming \eqref{eq:posmatrix} use
\begin{align*}
 N(B-\mathcal T z)
 &=N(B)-4\Real\langle z,B(T,\cdot)+E\operatorname{tr}(B)\,dt\rangle\\
 &\quad +2|z|^2+2(1+2E)|z_T|^2 .
\end{align*}
The generator matrices in the chosen bases are individually
real or purely imaginary with the same phase in the parameter
and slot representations. The curvature contractions in the
displayed formulas likewise give real coefficient matrices.
Consequently the tests on real matrices give positivity also
on the complex multiplicity spaces.

\stephead{Lower bounds on a box}
Take the lower endpoint for each scalar radial correction.
For $D_{\sigma_\perp}$ enclose $i=\min(1,18/p)$,
$f=(1-i)^2/4$, and use
\[
               D_{\sigma_\perp}=f(p-12+6r)-(i(1-i)+f^2)X^2 .
\]
For the positive degree tests take a lower bound on $F_0$
from \eqref{eq:etaform} using the positive part of the lower
numerator. In the added term for $D_0$ use $E\zeta^2$ on the
regular pieces and $h_f^2/(EX^2)$ on the cap. Use the positive
part of lower endpoints of nonnegative factors in the numerator,
and upper endpoints for positive denominators. In particular
one uses $1-\inf E$ for the denominator of $F_0$. A denominator in a lower bound
for a nonnegative fraction can always be increased to one
unit of the working grid if necessary. Round down, capping
the results for $\eta,\beta_0$ at $160,250$, respectively.
On a box with $p\le1/4$ simply set both to zero and test the
base matrix. In the code the decoupled auxiliary vector is
then given a separate identity form. It contributes nothing
to the estimate on the base.

If $p$ has lower endpoint $p_->10^5$ we need no upper bound
on $p$. Use $0\le i\le18/p_-$ and $p_-$ in the positive
term of $D_{\sigma_\perp}$. For the multiplier of
Lemma~\ref{lem:seventeen} a lower bound is
$-1/10-21X^2/(100p_-)$. For Lemma~\ref{lem:posround} only the
case $q\ge32$ arises. With $b_*=1.37\cdot135^2/p_-^2$ use
\[
 D_\sigma\ge-1.37\cdot135^2/p_--(6b_*+b_*^2)X^2 ,
\]
since $\sigma\le1.37\cdot135^2/p^2$ and
$|2p\,\partial_p\sigma|\le6\sigma$.

\stephead{Strict positivity by integer elimination}
There are seventeen tests from Lemma~\ref{lem:seventeen},
two from \eqref{eq:indexmatrix} and two from
\eqref{eq:posmatrix}. Each is a sum of fixed rational symmetric
matrices times scalar interval weights. Before enclosure, use a
constant congruence $P/2^{18}$ with integer $P$ of nonzero
determinant. In the reference run the suggested $P$ is obtained
by rounding $2^{18}$ times an inverse transpose Cholesky factor
of the base Gram matrix $|B|^2$, with an additional block
$20|z|^2$ in the positive degree tests. The determinant is
checked exactly. Only this choice of coordinates uses floating
point. The congruences and symmetry checks use exact arithmetic.

Use the grid $2^{-24}$ for both matrix entries and weights.
Round each matrix entry to the nearest grid point with radius
zero for an exact entry and one grid unit otherwise. For a
weight, round its endpoints outwards and take the lower integer
midpoint and the larger half-width in grid units. Products are
now in units of $2^{-48}$. For centres $x,s$ and radii $y,t$
the product has centre $xs$ and radius
$|x|t+(|s|+t)y$. Add the centres and subtract the sum of the
radii in each row from the corresponding diagonal. This bounds
the form from below by $2|v_i v_j|\le|v_i|^2+|v_j|^2$.

On the resulting integer lower matrix accept a pivot $a_{ii}$
only if it is positive. Subtract
$\lceil a_{ij}a_{ik}/a_{ii}\rceil$ from each entry $a_{jk}$
of the trailing upper triangle. For each such off-diagonal
entry subtract a further unit from both corresponding diagonal
entries. The resulting matrix bounds the exact Schur complement
from below, by the same two-variable inequality. Positive
pivots through the last step prove strict positivity. The
implementation bounds the input integers by $2^{45}$ for
coefficients and $2^{49}$ for weights, with at most $256$ terms
per entry and order at most $16$. It tests the active pivot
and row magnitudes against $2^{62}$ before multiplication.
The initial sums and pivot products fit in signed 128-bit
arithmetic. The original run used signed overflow trapping.
The supplied routine uses Python integers of arbitrary precision
for the products and updates.

\subsection{Enclosing the geometric coefficients}\label{sect:orbitboxes}

We describe the interval calculation in \texttt{leftgeom.py}. Recall
\[
 E=1/q,\quad p=a^2,\quad X=a',\quad Y=b',\quad r=b^2/a^2,
 \qquad C=\sqrt r\,X-Y .
\]
We continue to use $L=c'/c$ and $\zeta=-qaL$.
We enclose \(Ep\) separately. The subscripts \(t,h,v,f\) refer to the
radial, horizontal, vertical and round directions. The quantities
\(t_h,t_v,h_h,v_v,h_v,h_f,v_f,t_f\) are the sectional curvatures
of the corresponding planes multiplied by \(p\). In particular,
\eqref{ein} gives
\[
 t_f=Ep-E(4t_h+3t_v),\qquad
 E(q-1)pK_q=Ep-E(4h_f+3v_f+t_f).
\]

\stephead{The regular integrations}
Use the 129 trial arrays of Proposition~\ref{prop:bounds} in each
of the 94 parameter boxes. Write \(x=a'/a,\ y=b'/b\) and
\((\alpha,\beta,\gamma)=(a^{-2},b^{-2},b^2a^{-4})\).
Put \(\tau=t^2\) on the 65 left pieces and \(\tau=1\) on the
64 reverse pieces. Define
\begin{align*}
 A&=\tau\alpha,\quad B=\tau\beta,\quad
 J=\sqrt{\tau}\,x,\quad K=\sqrt{\tau}\,y,\quad
 Z=\sqrt{\tau}\,(H-4x-3y),\\
 N_h&=\tau(1+Hx-x^2-r_1),\qquad
 N_v=\tau(1+Hy-y^2-r_2).
\end{align*}
Gauss and \eqref{ein} give expressions that extend to the left
endpoint after the substitutions below.
\begin{align*}
 p&=\tau/A,\quad X^2=J^2/A,\quad Y^2=K^2/B,\quad
 r=A/B,\quad C=(J-K)/\sqrt B,\quad \zeta=-Z/\sqrt A,\\
 t_h&=N_h/A,\qquad t_v=N_v/A,\qquad
 h_f=-EJZ/A,\qquad v_f=-EKZ/A,\\
 h_h&=\frac{(4A-J^2)B-3A^2}{AB},\qquad
 v_v=\frac{B-K^2}{A},\qquad h_v=\frac{A^2-BJK}{AB}.
\end{align*}
Use the nonnegative square roots by monotonicity. For the left
remainder in \eqref{eq:left} write
\(R=(A_1,A_2,A_3,D_1,D_2,D_3)\). Then
\begin{align*}
 (A,B,J,K)&=(1,1,1,1)+\tau(A_1,A_2,D_1,D_2),\\
 Z&=\tau(D_3-4D_1-3D_2),\qquad
 (N_h,N_v)=\tau(P_h,P_v),\\
 P_h&=1+5D_1+D_3-12A_1+6A_3+\tau D_1(D_3-D_1),\\
 P_v&=1+5D_2+D_3-2A_2-4A_3+\tau D_2(D_3-D_2).
\end{align*}
In the local variable \(s_0\in[0,1]\), use
\(\tau=25s_0/512^2\) on the initial interval and
\(\tau=[5(j+s_0)/(16\cdot 2^k)]^2\) on the subsequent left
pieces with the step indices of Section~\ref{large}.
On the initial interval in every box the polynomial tests give
\[
 2D_1+\tau D_1^2-A_1>0,\qquad 1-4P_h-3P_v\ge0 .
\]
These are the factors of \(X^2-1\) and \(t_f\) after removing
\(\tau/A\) and \(E\tau/A\), respectively. This proves
\(X\ge1\) and \(t_f\ge0\) there, including \(t=0\) by continuity.

\stephead{Polynomial and interval arithmetic}
Let \(S=2^{110}\) and \(U=2^{60}\). The parameter polynomial is
\(\bar E=(e_c+e_r s)/S\), with \(|s|\le1\). It is exact on a
parameter interval. For an individual \(q\), take \(s=e_r=0\),
\(e_c=\lfloor S/q\rfloor\) and allow \(0\le E-\bar E<1/S\).
The polynomial for \(E\) on the regular pieces has radius \(3/U\)
to include this discrepancy and both coefficient roundings.
For the other components retain the polynomial in \(s_0,s\)
independent of the affine perturbation parameters. Add the sum
of the absolute coefficients of their omitted terms to the
uniform error \(10^{-10}\) from the comparison estimates.

Use the sum of absolute coefficients \(\|F\|_1\). For polynomials
\(F,G\) with radii \(b,d\), the product radius before rounding is
\(\|F\|_1d+\|G\|_1b+bd\). The regular calculation retains bidegrees
at most \((14,5)\), charging discarded coefficients in this norm.
Each coefficient rounded down to the grid \(U^{-1}\mathbb Z\)
costs at most \(1/U\). For a quotient \(F/G\), form \(F-cG\)
as a polynomial before using \(c+(F-cG)/G\), with \(c\) the
ratio of constant coefficients rounded down to the same grid.
This procedure also applies to \(Ep\) and \(E(\tau-4N_h-3N_v)/A\).

Here is the common evaluation rule, also used on the cap.
For a stored polynomial \(\sum c_{ij}u^iv^j\) on a subrectangle
of \([-1,1]^2\), evaluate at the centre rounded down to the grid.
If \(\delta_u,\delta_v\) are the greatest distances from that point
to the corresponding endpoints, add
\[
 \delta_u\sum i|c_{ij}|+\delta_v\sum j|c_{ij}|
\]
by the mean value theorem. For an array of size \(N\) allow \(2N/U\)
for conversion and nested Horner evaluation. There are at most
\(N-1\) nontrivial products in this evaluation, and the arguments
have modulus at most one. Coefficients of magnitude at most
\(128/U\) may be dropped after conversion with their full absolute
sum added to the radius. All radii are rounded upwards. Interval
products use the four endpoint products and division uses an
outward reciprocal away from zero. For the square root of an
interval with integer endpoints \(i,j\) in units \(1/U\), take
\(\lfloor\sqrt{iU}\rfloor,\lfloor\sqrt{jU}\rfloor+1\) in those units.

\stephead{The cap}
Use \(h=H^{-2}\), \(w=E+h\), \(z=h/w\), and write
\(x=\sqrt h\,u_1,\ y=\sqrt h\,u_2\) as in \eqref{eq:cap-eight}.
The two fast variables are positive. To avoid loss of precision
as \(w\) tends to zero, form six polynomial numerators before
division by \(w\).
\[
 \alpha,\quad 25\beta-134\alpha,\quad
 w u_i^2-2\alpha,\quad 1-u_i-r_i-wu_i^2\quad(i=1,2).
\]
Call their quotients \(A_*,D_*,D_i^*,F_i^*\), respectively.
Set
\[
 R_*=(134+D_*/A_*)/25=\beta/\alpha,\quad
 B_*=R_*A_*,\qquad U_i=2+D_i^*/A_*=u_i^2/A_* .
\]
Since \(qL=-h^{-1/2}(1+h(4u_1+3u_2))\), substitution gives
\begin{align*}
 p&=(wA_*)^{-1},\qquad Ep=(1-z)/A_*,\qquad r=1/R_*,\\
 X&=\sqrt{zU_1},\qquad Y=\sqrt{zU_2/R_*},\qquad
 C=\sqrt{z/B_*}\,(u_1-u_2),\\
 t_h&=F_1^*/A_*+(1-z)U_1,\qquad
 t_v=F_2^*/A_*+(1-z)U_2,\\
 h_h&=4-3r-zU_1,\quad v_v=R_*-zU_2,\quad
 h_v=r-z\sqrt{U_1U_2},\\
 (h_f,v_f)&=Ep\big(1+h(4u_1+3u_2)\big)(u_1,u_2).
\end{align*}
These formulas include \(h=0\) by continuity and never require
an enclosure of \(\zeta\) on the cap.

Use the cap arrays in \(\xi=128h-1,s\), adding the absolute
coefficient sums of both perturbation channels to the errors
\(1.1\cdot10^{-15}\) for the slow variables and \(7\cdot10^{-15}\)
for the fast variables from Lemma~\ref{lem:cap-eight}.
For \(wu_i^2\) use full integer convolution. If the central
polynomial for \(u_i\) has norm \(M\) and error \(b\), the error
before rounding is at most
\[
 \|h+\bar E\|_1 b(2M+b)+S^{-1}(M+b)^2 .
\]
The second term covers the individual dimensions. Add \(1/S\)
per coefficient for rounding the product to the input grid.

For each of the six central numerators \(F\), divide exactly to
write \(F=F(-1,s)+(1+\xi)G(\xi,s)\). Outside row \(\texttt{c0}\)
use the coordinates \(z,s\) with \(h=Ez/(1-z)\),
\(0\le z\le(1+64\inf E)^{-1}\), restricting to \(h\le1/64\).
With \(c\) the value \(SF(-1,0)/e_c\) rounded down to the
\(1/S\) grid, use
\[
 \frac{F}{w}=c+z(128G-c)
    +\frac{F(-1,s)-c\bar E-c(E-\bar E)}{w}.
\]
The whole error of the numerator is charged to the last
fraction. In a single dimension the small term \(c(E-\bar E)\)
is covered by the evaluation allowance for the constant residual.
Indeed \texttt{verify.py} checks a coefficient norm at most eight
for each cap component. Thus \(\|F\|_1<1300\) for all six
numerators, using \(\|h+\bar E\|_1\le1/64+1/2\).
Since \(e_c/S>1/32\), we have \(|c|<2^{16}\), so this extra
error is below \(2^{16}/S<1/U\) before division by \(w\).
The residual is constant when \(e_r=0\), so its Horner evaluation
is exact after conversion and at least \(1/U\) of the allowance
remains available.

In row \(\texttt{c0}\), \(E=(1+s)/4096\). Divide once more,
writing \(F(-1,s)=F(-1,-1)+(1+s)J_*(s)\). Use
\[
 F/w=4096J_*+z(128G-4096J_*)+F(-1,-1)/w .
\]
Place the input error on the last numerator. Use this formula
only for \(w\ge10^{-6}\), with the lower cutoff rounded down.
The rectangle in \(w,z\) extends to \(w=1/64+1/2048\) and
\(0\le z\le1\). Intersect \(h=wz\) and \(E=w(1-z)\) with the
original ranges \(0\le h\le1/64,\ 0\le E\le1/2048\).

\stephead{The corner with \(0<w\le10^{-6}\)}
The proof of \eqref{eq:quadcap} gives
\[
 .5393\le A_*\le.5395,\qquad 5.361\le R_*\le5.363,\qquad
 1-9w\le u_i\le1 .
\]
To enclose the radial curvatures put
\(\mathcal D=2hB_z\partial_h+1+B_z\), where \(B_z\) denotes
the denominator of \eqref{eq:cap-eight}. The slow equations,
\(w\le B_z\le(1+14h)w\), \(\alpha\le.54w\) and
\(5<\beta/\alpha<6\) give \(r_i\le7w\) and
\(|\partial_h r_i|\le8\). Indeed $\alpha_h=u_1\alpha/B_z$,
$\beta_h=u_2\beta/B_z$ and $\gamma_h=(2u_1-u_2)\gamma/B_z$.
Thus the two derivative bounds are at most
\(.54(12+12/5)\) and \(.54(12+8/5)\).
Now
\[
 \mathcal D(w+r_i)-\mathcal D(1-u_i)
 =w-B_z+B_z(w+r_i)+2hB_z(1+\partial_h r_i)
\]
has magnitude at most \(42w^2\). The positive kernel has mass
at most one, and \(w\) increases with \(h\). Hence
\[
 |1-u_i-r_i-hu_i^2-E|\le(42+18)w^2,\qquad
 |t_h-Ep|,\ |t_v-Ep|\le 60w/.5393<1/5000 .
\]
Use \(0\le u_1-u_2\le9w\) for \(C\). The same interval for
\(u_1,u_2\) bounds all three products \(u_1^2,u_2^2,u_1u_2\)
by its square. The corner calculation retains \(Ep=(1-z)/A_*\)
and only the lower bound \(p\ge1/(.5395\cdot10^{-6})\), rounded
outwards. No finite upper bound for \(p\) is used here.

All subdivision coordinates have closed intervals. At each
unsuccessful test, bisect one coordinate and retain both children.
The sum of the resulting enclosure widths is used only to choose
a coordinate. A rectangle may be skipped only if it is disjoint
from the parameter domain. An unresolved test at the prescribed
depth stops the calculation with an error.

\subsection{Completion of the proof}
\label{sect:endfull}

The two verifications use the same boxes and the same
polynomial trials. The first pass proves the error estimates
for the trials. The second pass, \texttt{angles.py}, regenerates
the trial coefficients and checks \eqref{eq:highleftform},
\eqref{eq:tfcheck}, the bound $X^2\ge3r-2$,
\eqref{eq:conjP} with lower bound $42/5$ off the cap and
$p\ge10$ on the cap, and all twenty-one matrix tests.
The following counts include only accepted rectangles.
\[
\begin{array}{lrrr}
\toprule
\text{Parameters}&\text{Input boxes}&\text{Regular pieces}&\text{Cap pieces}\\
\midrule
2\le q\le31&30&5745&770\\
0<E\le1/32&64&19783&11357\\
\midrule
\text{Total}&94&25528&12127\\
\bottomrule
\end{array}
\]
The 64 interval boxes cover the entire indicated range of $E$
for the required coefficient inequalities.
The argument on the corner uses $E>0$ and is uniform as
$E$ tends to zero. There is no limiting spectral assertion
at $q=\infty$.

\begin{proof}[Proof of Theorem~\ref{thm:full}]
Take a smooth element of the TT kernel. Its span under the
compact symmetry group lies in the finite-dimensional kernel
of an elliptic operator. Complexify and select an irreducible
summand if the element is nonzero. Proposition~\ref{prop:round}
restricts it to the scalar sector. Theorem~\ref{thm:left}
excludes the trivial left type. Propositions~\ref{prop:weights}
and~\ref{prop:highleft} now put the label in \eqref{eq:labels19}.
Lemma~\ref{lem:seventeen} excludes seventeen labels at once.
For the last two labels Proposition~\ref{prop:scalarindex}
excludes degree zero and Lemma~\ref{lem:posround} excludes
every positive degree. This contradiction proves
$\mathcal K_g=0$. The gauge calculation of
Section~\ref{sect:broken} gives the asserted description of
all variations. Conversely every Lie derivative solves the
linearized equation by diffeomorphism invariance.
\end{proof}

\section{Reproducing the rational tests}\label{replay}

The supporting directory \texttt{verification} contains the data
in \texttt{boxes.json}, the driver \texttt{verify.py}, the elementary
polynomial step \texttt{flow.py}, and the two right cap routines
\texttt{capcheck.py} and \texttt{capbounds.py}. The accompanying
script \texttt{run\_checks.py} gives the commands. Running the driver without
arguments checks all cases for Sections~\ref{large}--\ref{sect:higher}.
Next run \texttt{angles.py}, which uses \texttt{flow.py} and
\texttt{positive.py}. This calculation relies on the error
bounds of the first. The supplied logs \texttt{angular\_checked.log}
and \texttt{checked.log} give the subdivision counts and decimal
diagnostics, respectively, from the original run. Only integer and rational comparisons
determine acceptance. The input arrays are trial coefficients.
No accuracy assumption about their origin enters the argument.
The two inequalities for the limiting curvatures are checked
in the same run. The module \texttt{geometry.py} performs
\eqref{eq:geombox} and \eqref{eq:geomtrial}. Its three diagnostic
columns record the respective maxima of the regular-region
bounds for $\kappa_B$, $a^2\kappa_B$ and $(a')^2$. The optional script \texttt{curvature.py}
recomputes those two tests separately and checks the polynomial
identity \eqref{eq:polynomial} using rational arithmetic.

The driver also passes the coefficients of the checked flow
pieces to \texttt{dipole.py} and, on the first sixteen parameter
rows, to \texttt{quadbulk.py}. The latter rows also call
\texttt{quadcap.py} on the cap polynomial. In order, the last
four columns count accepted pieces for the first harmonic,
the direct second-degree test, the large-dimensional second-degree
test outside the cap, and the cap rectangles for that test.
Zeros designate unused tests on a row. The respective column
sums are $17847,20605,2954,17$. The Python implementation includes the full time
polynomials in the output array of each step.
An optional SymPy script, \texttt{identities.py}, checks sixteen
rational identities used in the scalar changes of variables,
including \eqref{eq:quadfirst} and \eqref{eq:quadres}. It takes
the background equations and the reduced scalar equations as
its starting point. The geometric derivation and the estimates
at the singular orbits are in the proofs above.

\subsection{Coefficient data and cap defects}
Let $S=2^{110}$. Each entry of \texttt{boxes.json} records a pair of
arrays. Divide every integer by $S$. The first array gives the five
rows of $p_*(s)$ in ascending powers. The second has indices
\[
 (\text{component},\ \text{channel},\ \deg_{2r-1},\ \deg_s)
\]
for the components $(\alpha,\beta,\gamma,u,v)$ and channels
$(1,\xi_3,\xi_4)$. The time degree is 28. Throughout the
calculation the degree bound in $s$ is $D=0$ in individual
dimensions and $D=12$ on intervals. The key of each entry is
the decimal $q$ or the letter \texttt{c} followed by the interval
index $i$. For a single $q$ set $E_c=\lfloor S/q\rfloor/S$,
$E_r=1/S$ and use the constant $E_c$ in the trials. Otherwise
$E_c=(2i+1)/4096$, $E_r=1/4096$ and use $E_c+E_rs$ exactly.

The cap routines form all eight defects in
Lemma~\ref{lem:cap-eight}, including every nonlinear term in the
two complex increments. In a single dimension the uncertainty
of $E$ changes $B_z$ by at most
$S^{-1}(1+W\|T_z\|)^2$. Multiply this by the coefficient bound
on $\widehat X_i'$ or $2r\widehat z'+\widehat z$ as appropriate.
Also add $M_i/S$ to the boundary errors. For the lower real-part
test on the fast variables take the constant coefficient minus
the absolute sum of the remaining coefficients. For the imaginary
part only the increment channels contribute. The stronger lower
bound is used if the interval meets $E\le W$.

For completeness, the fast integer multiplication in
\texttt{capcheck.py} is a substitution in polynomials. Put
$z_0=2r-1$ and let $Z$ bound $S$ and the absolute coefficient
sums of the integer input for each cap component. Also include
the absolute sum for $SE$ in $Z$. Then
$2^{14}S^3 B_{\widehat z}$ has integer coefficients of total
absolute sum at most
\[
 (16384+256+3584+4(7+49))Z^3<2^{15}Z^3 .
\]
Here $w=(1+z_0)/128$. Differentiation in $z_0$ costs a factor
at most $N=28$. Thus each differential defect multiplied by
$2^{14}S^4$ has absolute coefficient sum below
$2^{19}(N+1)Z^4$. Its degrees in $z_0,s$ are at most $3N+2,3D+1$.
Choose an integer radix $B>2^{20}(N+1)Z^4$ and substitute
$z_0=B$, $s=B^{3N+3}$, leaving the two increment indices
separate. Balanced radix digits recover the signed coefficients
exactly by the degree and size bounds. For $D=0$ the program uses
a binary radix. On the interval cases it uses a power of ten
with exact integer operations and traps any decimal rounding.

\subsection{Trial series and their defects}
The state on one ordinary piece is represented by polynomials
in $\theta,s$, with channels $1,\xi_1,\xi_2$ on the left and
$1,\xi_3,\xi_4,\xi_5$ on the right. The first left piece uses
the same representation. To generate the next time coefficient
on the first piece apply an approximation of
$(2(n+1)I-K)^{-1}$ to the coefficient of degree $n$ in
$t_0^2 Q_E(\widehat R)$. On the regular left pieces take the
coefficient of degree $n$ of the right side, subtract $n\widehat
R_n$ and divide by $j(n+1)$. On the right divide the degree
$n$ coefficient by $64(n+1)$. Generation discards powers above
$D$ in $s$ and terms of degree at least two in $\xi$.

To certify a generated trial, \texttt{flow.py} subtracts the
derivative of the actual stored polynomial. For degrees zero
and one in $\xi$ it sums absolute residuals through time degree
$2N+2$ and parameter degree $3D+1$, with $N$ now the time
degree of that piece. This includes the discarded high powers
of $\theta,s$. The nonlinear terms in $\xi$ are bounded separately
in Section~\ref{large}. Rounding in the generation of a trial
therefore needs no estimate except for the initial values. In
$v_1$ the two divisions by seven and their linear combinations
cost less than $100/S$ in each component after summation over
coefficients. The exact constant term of the solution is used
in the fixed point equation. At the right section the divisions
of the trial $u,v$ by eight cost at most $40/S$ per component.
All other step transitions before the final projection are
exact sums.

\stephead{Rounding in the residual check}
Stored integers represent multiples of $1/S$. A product is
rounded down with error less than $1/S$. The supplied Python
routine computes $\lfloor ab/S\rfloor$ directly with integers.
For comparison, the original fixed-width implementation splits
the factors. For signed
$a,b$ put $a=a_1 2^{55}+a_0$, $b=b_1 2^{55}+b_0$ with
nonnegative low parts less than $2^{55}$. The original routine
returns
\[
 a_1b_1+
 \left\lfloor
 \frac{a_1b_0+b_1a_0+\lfloor a_0b_0/2^{55}\rfloor}{2^{55}}
 \right\rfloor=\lfloor ab/S\rfloor.
\]
Additions and multiplication by small integer coefficients are
exact. Write $c_*$ for the number of channels. A retained product
has at most
$B_*=(2c_*-1)(N+1)^2(D+1)^2$ coefficient pairs.
Let $H_*=c_*(2N+1)(2D+1)$. For one component of $Q_E$ a bound
on the accumulated error in units of $1/S$ is
\[
 R_*=8B_*+2H_*+512^2.
\]
The last row has square multipliers $4,3,E$ and two possible
products with the coefficients of $E$. The other rows cost less,
using the exact combination $2y-4x$ in row three. The last
allowance covers replacing a single $1/q$ by $E_c$ since each
state component has coefficient sum at most $64$.

The subsequent multiplication by the time polynomial or length
has coefficient norm at most seven. The number of additional
roundings per row is bounded by
\[
 (2N+1)(2D+2)\big(3c_*+(2c_*-1)(D+1)\big).
\]
For $N\le34$, $D\le12$, $c_*\le4$ this plus $7R_*$ is less
than $2^{30}$. We therefore add $2^{-80}$ per row on every
piece. This also covers the first interval with its smaller
multiplier.

\stephead{Integer ranges}
The original computation used signed 128-bit integers, arithmetic
right shift and overflow trapping. The Python version uses arbitrary
precision for the intermediate arithmetic and checks the signed
range on packing each 16-byte entry. Each state
component has absolute coefficient sum at most $64$, and each
of the last three at most $12$, as checked while accumulating the
coefficients. The trace combination has norm at most $96$.
The quadratic rows have norm below $5617$ including rounding,
using $7\cdot12^2+96^2/2$ for the last row. Before division on
an ordinary step the right sides have norms below $48000$,
using $7(5617+18\cdot64+1)+1$ on the right and
$(25/4)5617+(27+34)64+2$ on the left. The subtracted derivative
of the next coefficient is obtained by truncating division and
multiplying back, so its subtraction cannot enlarge these
bounds. On the first piece the quadratic term is multiplied by
$t_0^2$ and the inverse rows have norm below four. These estimates
also bound the split products, whose high product and cross sum,
in units of $S$, are bounded by
$(|a|/S+2^{-55})(|b|/S+2^{-55})$ and
$(|a|+|b|)/S+3\cdot2^{-55}$, respectively. All fit within the
signed range $[-2^{17},2^{17})$ in real units.

\subsection{An upper bound for the comparison flow}
For $b'=Cb+f$ augment the vector by a constant one and set
\[
 A=\begin{pmatrix}C&f\\0&0\end{pmatrix},\qquad
 d=\max(0,\max_i(-C_{ii})).
\]
Enclose the time by $L\le\tau\le U$. On the right both endpoints
are $1/64$. On the left take the eight- and nine-term sums for
$\log(1+1/j)$ in its alternating expansion. Since $A+dI_7$
is nonnegative, the endpoint is bounded componentwise by
\[
 \exp(-dL)\exp\big(U(A+dI_7)\big)(b(0),1)^{\mathsf T}.
\]
Omitting the scalar factor gives the bound for all intermediate
times. The shift acts on the seventh coordinate as well.

Round $M=U(A+dI_7)$ and the initial column upwards on the grid
$2^{-156}$. Starting from that column iterate
$v_j=Mv_{j-1}/j$ with upward rounding through $j=36$.
If $m=\|M\|_\infty<37$, the tail in each entry is at most
$\|v_{36}\|_\infty m/(37-m)$ by the geometric series. The
inequality on $m$ is checked on each piece. For the scalar
factor take the reciprocal of a lower sum of the series of
$\exp(dL)$ through degree 36, rounding each term down.
Apply the intermediate bound in the original coordinates to
check the tube and round the endpoint enclosure upwards.
This completes the finite tests underlying
Proposition~\ref{prop:bounds}.

\end{document}